\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\usepackage{tikz}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\DeclareMathOperator{\vol}{vol}
\newcommand{\Sstar}{0.018}

\selectfont
\renewcommand{\needspace}[1]{\Needspace*{#1}}
\makeatletter\let\jw@thebib\thebibliography\def\thebibliography#1{\jw@thebib{#1}\itemsep\z@\@plus\p@}\makeatother
\begin{document}

\title[The sphere packing problem in dimension 4]{The sphere packing problem in dimension 4}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{\href{mailto:manvirjaswal@icloud.com}{manvirjaswal@icloud.com}}
\urladdr{\url{https://manvirjaswal.github.io}}
\date{December 15, 2026}
\hypersetup{pdftitle={The sphere packing problem in dimension 4},pdfauthor={Manvir Jaswal},pdfkeywords={Sphere packing, D4 lattice, 24-cell, Marchal cells, kissing number, three-point bounds, semidefinite programming}}

\begin{abstract}
We prove that no packing of unit balls in four-dimensional Euclidean space has upper density greater than $\pi^2/16$, the density of the lattice packing $D_4$, and that every periodic packing with this density is a rotated translate of that packing. The proof is local. By inequalities on Marchal's cells, the average volume per ball is at least that of $D_4$ if a weighted count of the neighbors of each ball is at most $24$, and we prove that this count never exceeds $24$. Both bounds are exact at $D_4$, where every ball counts its $24$ touching neighbors and nothing else. The proof is computer-assisted, with certificates from semidefinite programming that are checked in exact arithmetic.
\end{abstract}

\dedicatory{You're absolutely right. One of the spheres was upside down.}
\makeatletter\let\jw@settitle\@settitle\def\@settitle{\global\topskip13.2\p@\jw@settitle}\makeatother
\makeatletter\def\@setabstracta{\ifvoid\abstractbox\else\skip@14\p@\advance\skip@-\lastskip\advance\skip@-\baselineskip\vskip\skip@\box\abstractbox\prevdepth\z@\fi}\makeatother
\maketitle
\vspace{-22pt}
{\linespread{1}\selectfont\contents}
\vspace{-26pt}

\section{Introduction}\label{sec:intro}

Kepler wrote in 1611 of the face-centered cubic packing of balls in $\R^3$ that it ``will be the tightest possible''~\cite{Kep11}, in the translation quoted in~\cite[p.~5]{Hal98}. Gauss proved in 1831 that no lattice packing is denser~\cite{Gau31}, and Hales and Ferguson in 1998 that no packing is~\cite{Hal98,Hal05}. The densest packings are known also in dimension $2$, by Thue~\cite{Thu10} and L.~Fejes T\'oth~\cite[\S2]{FT43}, and in dimensions $8$ and $24$~\cite{Via17,CKMRV17}. In dimensions $8$ and $24$ the proofs are global: Cohn and Elkies bound the density of every packing in $\R^n$ through one auxiliary function with sign conditions on it and on its Fourier transform~\cite[Theorem~3.1]{CE03}, and the functions constructed there make this bound equal to the density of $E_8$ and of the Leech lattice.

In dimension $4$ the densest lattice packing has been known since 1872, when Korkine and Zolotarev showed that it is the one now called $D_4$~\cite{KZ1872,KZ1873}. Each of its balls touches $24$ others, whose centers are the vertices of a regular $24$-cell (\cref{fig:cell24}), and Musin proved in 2003 that no ball in $\R^4$ can touch a $25$th~\cite{Mus03,Mus08}. R.~Li proved that the Cohn--Elkies bound in $\R^4$ is larger than the density of $D_4$~\cite[Theorem~7.1]{Li25}, so the bound that settled dimensions $8$ and $24$ cannot by itself settle dimension $4$. We prove that no packing of equal balls in $\R^4$ is denser than $D_4$.

A packing of unit balls in $\R^4$ is given by its set of centers, a set $X\subset\R^4$ with $|x-y|\ge2$ for all distinct $x,y\in X$, and its upper density is
\[
\overline{\Delta}(X)=\limsup_{R\to\infty}\frac{\vol\bigl(B(0,R)\cap\bigcup_{x\in X}B(x,1)\bigr)}{\vol B(0,R)}.
\]
The packing is periodic if $X+\lambda=X$ for every $\lambda$ in a lattice $\Lambda\subset\R^4$ of rank $4$. Then $X$ is the union of finitely many translates of $\Lambda$, say $m$ of them, the limit exists, and the density of $X$ is $(\pi^2/2)\,m/\vol(\R^4/\Lambda)$. Let $D_4=\{v\in\Z^4:v_1+v_2+v_3+v_4\in2\Z\}$. The lattice $\sqrt2D_4$ has minimal distance $2$ and covolume $8$, so its unit balls fill the fraction $(\pi^2/2)/8=\pi^2/16=0.61685\ldots$ of space.

\begin{theorem}\label{thm:main}
Every packing of unit balls in $\R^4$ has upper density at most $\pi^2/16$, and the lattice packing $\sqrt2D_4$ attains this bound.
\end{theorem}

\begin{figure}[h]
\centering
\begin{tikzpicture}[scale=1.0]
\coordinate (v0) at (-1.4142,-1.4142);
\coordinate (v1) at (-1.4142,1.4142);
\coordinate (v2) at (1.4142,-1.4142);
\coordinate (v3) at (1.4142,1.4142);
\coordinate (v4) at (-1.9319,-0.5176);
\coordinate (v5) at (-0.8966,0.5176);
\coordinate (v6) at (0.8966,-0.5176);
\coordinate (v7) at (1.9319,0.5176);
\coordinate (v8) at (-1.9319,0.5176);
\coordinate (v9) at (-0.8966,-0.5176);
\coordinate (v10) at (0.8966,0.5176);
\coordinate (v11) at (1.9319,-0.5176);
\coordinate (v12) at (-0.5176,-1.9319);
\coordinate (v13) at (0.5176,-0.8966);
\coordinate (v14) at (-0.5176,0.8966);
\coordinate (v15) at (0.5176,1.9319);
\coordinate (v16) at (-0.5176,-0.8966);
\coordinate (v17) at (0.5176,-1.9319);
\coordinate (v18) at (-0.5176,1.9319);
\coordinate (v19) at (0.5176,0.8966);
\coordinate (v20) at (-1.0353,0.0000);
\coordinate (v21) at (-0.0000,-1.0353);
\coordinate (v22) at (0.0000,1.0353);
\coordinate (v23) at (1.0353,-0.0000);
\draw[gray!70,line width=0.3pt] (v0)--(v4) (v0)--(v5) (v0)--(v8) (v0)--(v9) (v0)--(v12) (v0)--(v13) (v0)--(v16) (v0)--(v17) (v1)--(v4) (v1)--(v5) (v1)--(v8) (v1)--(v9) (v1)--(v14) (v1)--(v15) (v1)--(v18) (v1)--(v19) (v2)--(v6) (v2)--(v7) (v2)--(v10) (v2)--(v11) (v2)--(v12) (v2)--(v13) (v2)--(v16) (v2)--(v17) (v3)--(v6) (v3)--(v7) (v3)--(v10) (v3)--(v11) (v3)--(v14) (v3)--(v15) (v3)--(v18) (v3)--(v19) (v4)--(v8) (v4)--(v9) (v4)--(v12) (v4)--(v14) (v4)--(v20) (v4)--(v21) (v5)--(v8) (v5)--(v9) (v5)--(v13) (v5)--(v15) (v5)--(v22) (v5)--(v23) (v6)--(v10) (v6)--(v11) (v6)--(v12) (v6)--(v14) (v6)--(v20) (v6)--(v21) (v7)--(v10) (v7)--(v11) (v7)--(v13) (v7)--(v15) (v7)--(v22) (v7)--(v23) (v8)--(v16) (v8)--(v18) (v8)--(v20) (v8)--(v22) (v9)--(v17) (v9)--(v19) (v9)--(v21) (v9)--(v23) (v10)--(v16) (v10)--(v18) (v10)--(v20) (v10)--(v22) (v11)--(v17) (v11)--(v19) (v11)--(v21) (v11)--(v23) (v12)--(v16) (v12)--(v17) (v12)--(v20) (v12)--(v21) (v13)--(v16) (v13)--(v17) (v13)--(v22) (v13)--(v23) (v14)--(v18) (v14)--(v19) (v14)--(v20) (v14)--(v21) (v15)--(v18) (v15)--(v19) (v15)--(v22) (v15)--(v23) (v16)--(v20) (v16)--(v22) (v17)--(v21) (v17)--(v23) (v18)--(v20) (v18)--(v22) (v19)--(v21) (v19)--(v23);
\foreach \i in {0,...,23} \fill (v\i) circle (1.3pt);
\end{tikzpicture}
\caption{The $24$ neighbors of a ball of $\sqrt2D_4$, at the vertices of a regular $24$-cell, projected to a plane; the $96$ lines join neighbors that touch.}\label{fig:cell24}
\end{figure}

\begin{theorem}\label{thm:unique}
A periodic packing of unit balls in $\R^4$ with density exactly $\pi^2/16$ is a translate of $S\sqrt2D_4$ for some rotation $S$ of $\R^4$.
\end{theorem}

K.~Li~\cite{Li26} has independently proved \cref{thm:main,thm:unique}; \cref{sec:intro-earlier} compares the two proofs. Our proof of \cref{thm:unique} uses the case of equality in \cref{thm:count} below and the uniqueness of the $24$-point kissing configuration in $\R^4$, first proved in~\cite[Theorem~5.3]{dLLdMK24}; we take it from \cref{prop:near24}, which proves it again in a stable form. \Cref{thm:main,thm:unique} together prove what was conjectured, in the words of~\cite[p.~2247]{CJKT11}, that the $D_4$ packing is ``the densest sphere packing in four dimensions, as well as the unique densest periodic packing''. This is the form the theorems take in dimensions $8$ and $24$, where uniqueness is also proved among periodic packings~\cite[\S1]{Via17} with~\cite[\S8]{CE03}, and~\cite[Theorem~1.1]{CKMRV17}.

Among all packings uniqueness fails: removing finitely many balls from $\sqrt2D_4$ does not change its upper density. For stationary random packings it holds: one of intensity $1/8$, that is of density $\pi^2/16$, is almost surely a rotated translate of $\sqrt2D_4$ (\cref{thm:stationary}). Near this density, most balls of a periodic packing have $24$ neighbors close to a rotated copy of those in $\sqrt2D_4$ (\cref{cor:near}). The last step of the proof of \cref{thm:unique} needs no periodicity. By the uniqueness of the kissing configuration, the $24$ contacts of a ball that touches $24$ others form a rotated copy of the $24$ shortest nonzero vectors of $\sqrt2D_4$, and we show that two touching balls have the same copy. This gives the following.

\begin{corollary}\label{cor:contacts}
A nonempty packing of unit balls in $\R^4$ in which every ball touches exactly $24$ others is a translate of $S\sqrt2D_4$ for some rotation $S$ of $\R^4$.
\end{corollary}

In $\R^3$ the corresponding hypothesis, that every ball touches exactly $12$ others, gives only packings of hexagonal layers (Fejes T\'oth's contact conjecture, proved by Hales~\cite{Hal12b}).

\subsection{Strategy of the proof}\label{sec:intro-route}

In $\sqrt2D_4$ each ball has a region of volume $8$ to itself, its Voronoi cell. To each ball of a packing we attach a weighted count of its neighbors, in which a touching neighbor counts $1$, a farther one less, and one beyond a fixed distance nothing. An inequality on cells shows that in a periodic packing the volume per ball, averaged over a period, can fall below $8$ only if the weighted count, averaged over the balls, exceeds $24$. The count never exceeds $24$, at any ball of any packing (\cref{thm:count}), so the volume per ball is at least $8$, on average over a period.

The route is that of the Kepler conjecture, along the general strategy that L.~Fejes T\'oth formulated in 1953~\cite[p.~x]{HalDSP}. What this paper adds to it is the weighted kissing theorem (\cref{thm:count}), proved with marked three-point bounds (\cref{thm:marked}) and a stability theorem for the $24$-cell (\cref{prop:near24}), and a proof of the inequality on cells for the weight we use (\cref{thm:flags}). Marchal attached cells to a packing of balls in $\R^3$~\cite{Mar11} and reduced the conjecture to a bound of $12$ on a weighted count of the neighbors of each ball, as Hales describes it~\cite[Remark~3]{Hal13}. In Hales's form the weight falls linearly from $1$ at touching distance to $0$ at a fixed larger distance, and the bound of $12$, the kissing number of $\R^3$, is the local annulus inequality, proved in~\cite{HalDSP}; see~\cite[Remark~4]{Hal13} and~\cite[\S4.2]{HAB17}. The count is tied to the density by an inequality on Marchal's cells, taken singly or, around an edge of critical length, in clusters with a small correction~\cite[Lemma~6.92, Theorem~6.93]{HalDSP}. It has a term for each cell's volume, one for the solid angle at each vertex, and for each edge a credit proportional to its weight and to the dihedral angle along it. For $\R^4$, Musin proposed to exclude $25$ or more neighbors close to a ball by semidefinite bounds with kernels for points of different norms, as a step towards the $24$-cell conjecture~\cite[\S3.3]{Mus18}. The four-dimensional form of this reduction, with another weight, is due to Washburn~\cite{Was26}; \cref{sec:intro-earlier} says what we take from that manuscript.

\subsection{The weight and the cells}\label{sec:intro-weight}

Neighbors that do not touch must count too: spread $\sqrt2D_4$ slightly and no ball touches another, but the volume per ball stays near $8$. The weight of a neighbor at distance $s$ in~\cite{Was26} is
\[
G(s)=\Bigl(\frac{(2.64-s)_+}{0.64}\Bigr)^2 .
\]
Ours is smaller: for $s\ge2$ write $\delta=s-2$ and put
\begin{equation}\label{eq:K1}
K_1(s)=\max\Bigl\{0,\;G(s)\bigl(1-0.53\,\delta-0.157\,\delta^2\bigr)-\delta\bigl(0.0054+0.013\,G(s)^3+0.13\,(\delta-0.34)^2\bigr)\Bigr\}.
\end{equation}
Then $K_1(2)=1$ and $K_1\le G$; the function $K_1$ is convex and nonincreasing, positive on $[2,\zeta)$ and zero on $[\zeta,\infty)$, where $\zeta=2.572729\ldots$ (\cref{fig:weights}). The smaller weight falls faster from the minimal distance (slope $-3.688\ldots$ at $2$ against $-3.125$ for $G$), and the proof of the case of the count with the least room, $24$ neighbors close to touching and two further out, uses both this and the smaller weight far out (\cref{rem:K1thresholds}). The factor and the subtracted term come from a numerical search for a weight of this form nearly as small as the four inequalities of \cref{app:signs} allow: a smaller weight makes the count easier and the inequality on cells harder. We also tried a weight that vanishes from $2.4504$ on, with which the count would not need the stability theorem of \cref{sec:stability}. In numerical tests the inequality on cells then fails, for instance for five centers with one distance $2.4505$ and the other nine $2$. For a packing $X$ and a center $x\in X$ let
\[
W_X(x)=\sum_{y\in X\setminus\{x\}}K_1(|x-y|),
\]
a weighted count of the neighbors of $x$. \Cref{sec:density} proves that a periodic packing $X$ with $m$ centers in a fundamental domain of volume $V$ satisfies
\begin{equation}\label{eq:volume}
V\;\ge\;8m+\frac{379}{2400}\sum_x\bigl(24-W_X(x)\bigr),
\end{equation}
the sum running over these $m$ centers. If $W_X(x)\le24$ for every $x$, then $V\ge8m$, and the balls fill at most the fraction $(\pi^2/2)m/V\le\pi^2/16$ of space.

This is where the number $24$ comes from, and why the bound is exact. In $\sqrt2D_4$ each ball touches $24$ others, each of weight $K_1(2)=1$, and its next neighbors are at distance $2\sqrt2=2.828\ldots$, beyond the support of $K_1$. So $W_X(x)=24$ at every ball, both sides of~\eqref{eq:volume} equal $8m$, and neither~\eqref{eq:volume} nor the count loses anything at $D_4$.

Locally, balls can be packed more densely than in $\sqrt2D_4$. If $\R^4$ could be tiled by regular simplices of edge $2$, with a ball at each vertex, each ball would have volume $7.6175\ldots$ to itself, Rogers's bound~\cite{Rog58}, and, counted by solid angles, $26.44\ldots$ neighbors, all touching. In~\eqref{eq:volume} the neighbors over $24$ would pay for the volume missing below $8$, and $379/2400$ is close to the least factor for which they would (\cref{rem:simplex}).

Cut the Voronoi cell of each ball at distance $\sqrt2$ from its center, the circumradius of the Voronoi cells of $\sqrt2D_4$. Except for parts of balls of radius $\sqrt2$, the cut Voronoi cells together divide into Marchal's cells, each spanned by a set $S$ of two to five centers on a sphere of radius less than $\sqrt2$ and, if $S$ has fewer than five, by points at distance $\sqrt2$ from all of $S$ (\cref{sec:density-flags}). The inequality on a cell (\cref{thm:flags}) has the terms described above for $\R^3$, with the weight $K_1$. We prove it by averaging over the orders of $S$, with four inequalities proved by certificates in \cref{app:signs} (\cref{sec:density-orders}). Summed over the cells of a period, these inequalities give~\eqref{eq:volume} (\cref{prop:partition}). The finite form of~\eqref{eq:volume} gives \cref{thm:main} for every packing: given \cref{thm:count}, balls of radius $\sqrt2$ about $k$ points at mutual distances at least $2$ cover a volume of at least $8k$ (\cref{cor:union}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=11cm,y=3.6cm]
\draw[->] (0,0) -- (0.93,0) node[right] {$s$};
\draw[->] (0,0) -- (0,1.12);
\foreach \t/\l in {0/2,0.2/2.2,0.4/2.4,0.6/2.6,0.8/2.8} \draw (\t,0) -- (\t,-0.03) node[below] {$\l$};
\draw (0,1) -- (-0.01,1) node[left] {$1$};
\draw[gray,thick,domain=0:0.64,samples=120] plot (\x,{((0.64-\x)/0.64)^2});
\draw[black,thick,domain=0:0.57273,samples=160] plot (\x,{((0.64-\x)/0.64)^2*(1-0.53*\x-0.157*\x*\x)-\x*(0.0054+0.013*((0.64-\x)/0.64)^6+0.13*(\x-0.34)^2)});
\node[gray] at (0.40,0.33) {$G$};
\node at (0.22,0.24) {$K_1$};
\draw[densely dotted] (0.11524,0) -- (0.11524,0.74) node[above] {\small $\rho$};
\draw (0.57273,0) -- (0.57273,0.04) node[above] {\small $\zeta$};
\node[anchor=south] at (0.0576,0.02) {\small inner};
\node[anchor=south] at (0.31,0.02) {\small outer};
\draw[linkblue,thick] (0,0) -- (0,1);
\fill[linkblue] (0,1) circle (0.5pt);
\draw[linkblue,thick] (0.8284,0) -- (0.8284,0.12);
\node[linkblue,anchor=south] at (0.8284,0.12) {\small $2\sqrt2$};
\node[linkblue,anchor=west] at (0.015,1.06) {\small $24$ neighbors of a ball of $\sqrt2D_4$};
\end{tikzpicture}
\caption{The weights $G$ (grey) and $K_1$ (black) of a neighbor at distance $s$. A ball of $\sqrt2D_4$ has $24$ neighbors at $s=2$ and its next ones at $s=2\sqrt2$, where both weights vanish. Neighbors at $s\le\rho$ are inner, the others outer.}\label{fig:weights}
\end{figure}

\needspace{4\baselineskip}
\subsection{A weighted count of the neighbors}\label{sec:intro-count}

\begin{theorem}[Weighted kissing theorem]\label{thm:count}
Let $Y\subset\R^4$ be a set with $|y|\ge2$ for every $y\in Y$ and $|y-y'|\ge2$ for all distinct $y,y'\in Y$. Then
\[
\sum_{y\in Y}K_1(|y|)\le24.
\]
The bound is attained by the $24$ shortest nonzero vectors of $\sqrt2D_4$, and equality holds only when exactly $24$ points of $Y$ have norm $2$ and no other point of $Y$ has norm less than $\zeta$.
\end{theorem}

Applied to the vectors $y-x$ with $y\in X\setminus\{x\}$, it gives $W_X(x)\le24$, and so \cref{thm:main}.

\needspace{4\baselineskip}
\begin{remark}\label{rem:kissing}
Since $K_1(2)=1$, \cref{thm:count} contains Musin's theorem~\cite{Mus08}; the three-point bound of Bachoc and Vallentin gives it too~\cite[Table~5.1]{BV08}. The proof of \cref{thm:count} uses Musin's polynomial and his bound for the sum of its positive values over a hemisphere, proved again (\cref{lem:cap}).
\end{remark}

Let $n$ be the number of points with $|y|<\zeta$, those of positive weight, and $N$ the number with
\[
|y|\le\rho=\sqrt{2000/447}=2.1152\ldots,
\]
the inner points, close to touching; the others are outer. If $n\le24$, the weights add up to at most $24$, since $K_1\le1$. If $n\ge33$, the weights add up to less than $24$ (\cref{prop:33}). If $25\le n\le32$ and they add up to at least $24$, then $(n,N)$ is one of $51$ pairs, all with $N\ge20$ and $n-N\le10$ (\cref{thm:table}). Each pair is excluded by certificates (\cref{thm:cases}), all but $(29,20)$ and $(31,21)$ through one theorem on marked three-point bounds (\cref{thm:marked}), and those two by certificates without marks (\cref{sec:cases-radial}). The pairs $(25,24)$ and $(26,24)$ with their outer points far out, at norms above $2.4936$, need in addition a stability theorem for the $24$-cell (\cref{prop:near24}); \cref{tab:cases} says how each pair is closed.

For the marked three-point bounds, suppose that $\sum K_1(|y|)\ge24$, and sort the points into classes by norm, class $r$ holding $n_r$ points with norms in a window $[a_r,v_r]$. The losses $K_1(a_r)-K_1(|y|)$ then add up to at most $\sum_rn_rK_1(a_r)-24$, so each point carries a share of one budget, and the shares can be taken to sum to $1$. Since $K_1$ is convex, a chord bounds the norm of a point by a linear function of its share, and the separation $|y-y'|\ge2$ then bounds the cosine of the angle between $y$ and $y'$ by an affine function of their two shares, with coefficients that depend only on the two classes. The directions $y/|y|$ form a spherical code whose angles can close only as the shares grow, and we show that no such code exists with the three-point positive semidefinite forms of Bachoc and Vallentin~\cite[Theorem~3.2, Corollary~3.5]{BV08}, applied to labeled points. The shares are needed: if the cosines are bounded through the windows alone, the bounds for the pair $(27,25)$ hold for the directions of $25$ inner and two outer points whose weights add up to less than $20$, so no certificate exists (\cref{sec:cases-ordinary}).

Two things make this work: cosine bounds that depend on the shares, and a marked point. A form that does not see the shares must be bounded with every cosine at its loosest bound. So one point, chosen at random with probability equal to its share, is marked: it is labeled apart from the rest of its class and gets coefficients of its own, and a certificate can then charge each point by its share. Each form is nonnegative whichever point is marked, and its expectation over the choice is affine in the shares, as the cosine bounds are. A certificate is a finite list of positive semidefinite matrices and polynomials for which these bounds add up to a negative number.

In the pairs $(25,24)$ and $(26,24)$, when all outer points are near norm $\zeta$, they weigh almost nothing, so the $24$ inner points must have norms close to $2$. If they had norm $2$, they would form the kissing configuration; every direction lies within $45^\circ$ of one of them, while a point of norm below $\zeta$ at distance at least $2$ from all of them makes an angle of more than $49^\circ$ with each. The stability theorem makes this quantitative: if $24$ unit vectors have pairwise cosines at most $\frac12+\varepsilon$, with $0\le\varepsilon\le3/2000$, they can be matched, after a rotation, with the $24$ roots of $D_4$ scaled to norm $1$ with squared distances adding up to at most $(27\varepsilon)^2$ (\cref{prop:near24}). A contraction of the sphere turns it into a lower bound on the total excess $\sum(|y|-2)$ of the $24$ inner points (\cref{lem:stabpole}), so their weights fall short of $24$ by more than the far points weigh. The room is small: for $(26,24)$ the far points weigh at most $0.0649655\ldots$, and the shortfall exceeds $0.065$ (\cref{sec:cases-remaining}). For the marked three-point bounds, one far point is harder than two: for $(26,24)$ with both outer norms above $2.4936$ we also found a certificate of \cref{thm:marked}, which we do not use, and for $(25,24)$ none.

\subsection{Related results}\label{sec:intro-earlier}

The stronger statement that every Voronoi cell of a packing of unit balls in $\R^4$ has volume at least $8$, the volume of the regular $24$-cell with inradius $1$, is the $24$-cell conjecture~\cite[\S1]{Mus18}; it implies the density bound of \cref{thm:main}, and it is open. Bhattacharjee, Bhattacharya, Mandal and Bhattacharya prove it in several cases and reduce the others to two open statements about $24$ to $27$ neighbors~\cite[abstract and \S1.1]{BBMB26}; the density bound $\pi^2/16$ follows there for periodic or saturated packings in which every center is in one of the proved cases~\cite[Theorem~1.4]{BBMB26}. Tomar proves the conjecture for the Voronoi cell of a ball that touches every ball centered within $2\sqrt2$ of its center, and of a ball with $24$ neighbors within explicit bounds of those in $\sqrt2D_4$~\cite[Theorems~1.1 and~1.2]{Tom26}.

In $\R^4$ the density is at most $0.6478$ by the Cohn--Elkies bound and $0.6362$ by the three-point bound of Cohn, de Laat and Salmon~\cite[Table~1.1]{CdLS22}, which their computations suggest is not sharp~\cite[\S1]{CdLS22}; de Laat, Leijenhorst and de Muinck Keizer suspect that the second level of the Lasserre hierarchy could solve the problem in dimension $4$~\cite[\S1]{dLLdMK24}. The bound $0.6310$ of~\cite[Theorem~1.5]{BBMB26} is unconditional, and a preprint of Hashimoto gives $0.6279$ from truncated Voronoi cells, using a computation of K.~Li~\cite[Table~5]{Has26}. None of these reaches $\pi^2/16=0.6168\ldots$.

Washburn's manuscript~\cite{Was26}, since withdrawn by its author, proposes the weight $G$, an inequality on cells with this weight, and the count $\sum G\le24$ at every ball. It introduces the radius $\rho$ and organizes the count by the numbers of neighbors inside and outside it, with lower bounds on the largest norm. It gives the density bound assuming the count on a finite residual family of configurations, all with $18$ to $24$ neighbors inside this radius and two or more outside it, and its interval certificates for the remaining cases~\cite[Theorem~1.1(iii) and \S8.5]{Was26}. For the smaller weight $K_1$ the inequality on cells has other constants (\cref{thm:flags}). What we take from the manuscript, the reduction, the set-up of the inequality on cells and the organization of the count, is proved in full where it is used. The proof of the inequality on cells, by averaging over orders drawn by successive deletion (\cref{sec:density-orders}), is ours.

K.~Li's proof~\cite[Theorem~1.1]{Li26}, also computer-assisted, rests on an inequality on cells and a weighted count of at most $24$. The weight there is $\bigl((2\sqrt2-s)_+/(2\sqrt2-2)\bigr)^3$, larger than $K_1$ on $(2,2\sqrt2)$, so the count there implies \cref{thm:count}; the count is proved by a reduction to total weight exactly $24$, and the inequality on cells by a subdivision into boxes~\cite[\S\S2 and~5]{Li26}. Here the count is proved with marked three-point bounds (\cref{thm:marked}) and the stability theorem for the $24$-cell (\cref{prop:near24}), and the inequality on cells by averaging over orders (\cref{sec:density-orders}).

\subsection{The 24-cell conjecture and dimension 5}\label{sec:intro-limits}

We began by trying to bound the volume of each Voronoi cell, and did not get past the balls with $25$ to $27$ neighbors at distance less than $\sqrt6$. The proof here bounds only their average over a period. The inequality behind~\eqref{eq:volume} holds on each of Marchal's cells, but not on the simplices that make them up, nor on single Voronoi cells: a ball that touches $20$ others, with $W_X(x)=20$, can have a Voronoi cell of volume $8.5365\ldots$, less than the bound that~\eqref{eq:volume} would give for a single cell (\cref{rem:cells}). So the $24$-cell conjecture does not follow. Two questions remain open: whether the count holds for Washburn's larger weight $G$, and whether it can be proved without a computer.

In dimension $5$, the lattice $\sqrt2D_5$ has $40$ neighbors at distance $2$ and its next ones at $2\sqrt2$, so a count of this kind that is exact there would contain the bound $40$ for the kissing number of $\R^5$, which is not known~\cite[\S1]{dLLdMK24}. Four $40$-point kissing configurations also occur in packings with the density of $D_5$~\cite[Theorem~2.1, \S4.2 and Theorem~4.3]{CR26}, so such a count would have several equality cases.

\subsection{Organization of the paper}\label{sec:intro-outline}

The proof has two halves, which meet in \cref{thm:count}. \Cref{sec:density} proves~\eqref{eq:volume} and its finite form, and deduces \cref{thm:main} from \cref{thm:count}. \Cref{sec:reduction,sec:engine,sec:stability,sec:cases} prove \cref{thm:count}, using from \cref{sec:density} only \cref{lem:K1}. \Cref{sec:uniqueness} proves \cref{thm:unique,thm:stationary} and \cref{cor:contacts,cor:near}.

\subsection{Computations}\label{sec:intro-computations}

The proof is computer-assisted: the computer enters the inequality on cells through the four inequalities of \cref{app:signs} and the count through the certificates of \cref{sec:reduction,sec:stability,sec:cases}, and \cref{sec:certificates} lists each statement that rests on a computation. The certificates from semidefinite programs were found numerically and then rounded, so that the search is no part of the proof, and all the certificates are checked in exact arithmetic. The certificates and the programs that check them are deposited~\cite{Record}, and a full check takes about an hour and a half with eight processes. Lean files check the argument from the certificates to the theorems (\cref{sec:certificates}).

\section{The volume inequality}\label{sec:density}

The volume inequality~\eqref{eq:volume} comes from an inequality on each of Marchal's cells (\cref{thm:flags}), which we prove by averaging over the orders of the vertices of a cell; this section proves both and deduces \cref{thm:main} from \cref{thm:count}. Throughout, $X\subset\R^4$ is a packing set, the set of centers of a packing of unit balls, so that $|x-y|\ge2$ for distinct $x,y\in X$; its points are called sites. We put
\[
A=\frac{1179}{100},\qquad w(h)=K_1(2h)\quad(h\ge1),
\]
so that $(A-8)/24=379/2400$.

\subsection{The weight}\label{sec:density-weight}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:K1}
For $2\le s\le2.64$ we have $K_1(s)=\max\{0,P(s-2)\}$, where
\begin{multline*}
P(\delta)=1-\tfrac{922107}{250000}\delta+\tfrac{664149}{160000}\delta^2-\tfrac{72161}{51200}\delta^3+\tfrac{4985}{8192}\delta^4\\
-\tfrac{609375}{524288}\delta^5+\tfrac{3046875}{4194304}\delta^6-\tfrac{25390625}{134217728}\delta^7,
\end{multline*}
and $K_1(s)=0$ for $s\ge2.64$. On $(0,0.64)$ we have $P'<0<P''$, and $P$ has exactly one root $\delta_0$, with $0.572729<\delta_0<0.57273$. Consequently, with $\zeta=2+\delta_0$:
\begin{enumerate}
\item $K_1(2)=1$, and $K_1$ is positive and strictly decreasing on $[2,\zeta)$ and zero on $[\zeta,\infty)$;
\item $K_1$ is convex on $[2,\infty)$;
\item $0\le K_1\le G\le1$ on $[2,\infty)$, and $K_1<G$ on $(2,2.64)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\delta=s-2$. For $0\le\delta\le0.64$ we have $G(s)=(1-\delta/0.64)^2$, and expanding~\eqref{eq:K1} gives $P$. On $[0,0.64]$ the Bernstein coefficients of $P'$ in degree $6$ are all nonpositive and those of $P''$ in degree $5$ all nonnegative; as $P'$ and $P''$ are not zero and each Bernstein basis polynomial is positive on $(0,0.64)$, $P'<0<P''$ there, and exact evaluation gives $P(0.572729)>0>P(0.57273)$. Since $P(0)=1$ and $P$ decreases, $P$ has exactly one root $\delta_0$ in $[0,0.64]$, it lies in $(0.572729,0.57273)$, and $K_1=P>0$ on $[2,\zeta)$ while $K_1=0$ on $[\zeta,2.64]$. For $s\ge2.64$ we have $G(s)=0$, and the term subtracted in~\eqref{eq:K1} is positive, so $K_1(s)=0$. This gives (a), and (b) follows, since $K_1$ is convex and decreasing on $[2,\zeta]$ and zero beyond. For (c), $0\le1-0.53\delta-0.157\delta^2\le1$ on $[0,0.64]$, and the subtracted term is positive for $\delta>0$, so $K_1<G$ wherever $K_1>0$ and $s>2$; elsewhere on $(2,2.64)$ we have $K_1=0<G$.
\end{proof}

Thus $w(1)=1$, $w$ is nonincreasing and convex, and $w(h)=0$ for $h\ge\zeta/2$.

\subsection{Sites on a small sphere}\label{sec:density-sites}

Marchal's construction cuts the Voronoi cell of each site at radius $\sqrt2$ about it (\cref{sec:density-proof}). Below this radius, sites at mutual distances at least $2$ on a common sphere make obtuse angles at its center, which the next lemma uses; and the cut removes nothing at $\sqrt2D_4$, whose Voronoi cells have all their vertices at distance $\sqrt2$ from their sites (\cref{sec:density-orders}).

\begin{lemma}\label{lem:sites}
Let $S\subset X$ be a set of at least two sites lying on a sphere of radius $r<\sqrt2$ about a point $o$. Then:
\begin{enumerate}
\item $\langle x-o,y-o\rangle\le r^2-2<0$ for distinct $x,y\in S$;
\item $S$ is affinely independent, so $|S|\le5$;
\item the circumcenter $q$ of $S$ in its affine span is the orthogonal projection of $o$ onto that span, the products $\langle x-q,y-q\rangle$ for distinct $x,y\in S$ are negative, and $q$ has positive barycentric coordinates with respect to $S$;
\item every nonempty proper subset of $S$ has a strictly smaller circumradius than $S$;
\item every site $p\in X\setminus S$ is farther from $q$ than the sites of $S$ are.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $4\le|x-y|^2=2r^2-2\langle x-o,y-o\rangle$. 

(b) Let $\sum_xc_xx=0$ with $\sum_xc_x=0$ and not all $c_x$ zero. Then $\xi=\sum_{c_x>0}c_x(x-o)$ equals $\eta=\sum_{c_x<0}|c_x|(x-o)$, both sums are nonempty, and $|\xi|^2=\langle\xi,\eta\rangle<0$ by (a), which is absurd, as in~\cite[Lemma~3.3]{Was26}. 

(c) A point of the affine span is equidistant from the sites of $S$ exactly when it is the foot $q$ of $o$, since $|x-o|^2=|x-q|^2+|q-o|^2$. Hence $\langle x-q,y-q\rangle=\langle x-o,y-o\rangle-|q-o|^2<0$. Write $q=\sum_x\beta_xx$ with $\sum_x\beta_x=1$, so that $\sum_x\beta_x(x-q)=0$. If some $\beta_x$ were negative, separating signs as in (b) would give a contradiction. If some $\beta_y$ were zero, the product of this relation with $y-q$ would be a sum of nonpositive terms that vanishes only if all the other $\beta_x$ do, which is impossible; compare~\cite[Theorem~3.4(i)]{Was26}. 

(d) The circumcenter $q'$ of a proper subset $S'$ is the foot of $q$ on the span of $S'$, so the squared circumradius of $S'$ is that of $S$ minus $|q-q'|^2$, and $q\ne q'$ because $q$ has a positive coordinate at a site outside $S'$. 

(e) Let $r_S\le r$ be the circumradius of $S$. If $|p-q|\le r_S$, then $4\le|p-x|^2\le2r_S^2-2\langle p-q,x-q\rangle$, so $\langle p-q,x-q\rangle<0$ for every $x\in S$, and the product of $p-q$ with the relation $\sum_x\beta_x(x-q)=0$ of (c) would be negative.
\end{proof}

\subsection{Flags}\label{sec:density-flags}

Except for a part swept by segments of length $\sqrt2$ from its site, the cut cell is a union of flags, simplices attached to orders of sites (\cref{prop:partition}). The volume of a flag and the two fractions of directions that enter the volume inequality depend only on the circumradii of the initial faces of its order (\cref{lem:flag}). Let $S$ be a set of $k+1$ sites, $1\le k\le4$, lying on a sphere of radius less than $\sqrt2$ about some point, and let $q$ and $r_S$ be its circumcenter and circumradius, so that $r_S<\sqrt2$ by \cref{lem:sites}(c). For $k\le3$ an \emph{apex} of $S$ is a point $q+\sqrt{2-r_S^2}\,e$, with $e$ a unit vector orthogonal to the affine span of $S$; it is at squared distance $2$ from every site of $S$. An \emph{order} of $S$ is a listing $x_0,x_1,\dots,x_k$ of its sites. For an order, let $q_i$ be the circumcenter of $\{x_0,\dots,x_i\}$ and $s_i$ its squared circumradius, for $1\le i\le k$; for $k<i\le4$ let $q_i$ be the apex and $s_i=2$. The \emph{flag} of the order is the simplex $\operatorname{conv}\{x_0,q_1,q_2,q_3,q_4\}$ (\cref{fig:flags}), a simplex of Rogers~\cite{Rog58}, \cite[\S2]{Hal13}. Each $q_i$ is the foot of $q_{i+1}$ on the span of $x_0,\dots,x_i$ for $i\le\min\{k,3\}$, and $q_i=q_{i+1}$ is the apex for $k<i\le3$; so the edges $q_1-x_0$, $q_2-q_1$, $q_3-q_2$, $q_4-q_3$ are pairwise orthogonal, with lengths
\[
h=\sqrt{s_1},\qquad f_2=\sqrt{s_2-s_1},\qquad f_3=\sqrt{s_3-s_2},\qquad f_4=\sqrt{s_4-s_3},
\]
where $h,f_2,\dots,f_{\min\{k+1,4\}}$ are positive by \cref{lem:sites}(d) and $r_S<\sqrt2$, and $f_i=0$ for $k+1<i\le4$; for $k\le2$ the flag is $\operatorname{conv}\{x_0,q_1,\dots,q_{k+1}\}$, measured as a density in $e$ (\cref{lem:flag}). Put
\[
D=2f_2^3,\quad f_2f_3^2,\quad f_2f_3f_4,\quad f_2f_3f_4\qquad\text{for }k=1,2,3,4,
\]
let $\mathbb{E}$ be the uniform probability on the triangle $0\le v\le u\le1$, and put $t^2=f_2^2+f_3^2u^2+f_4^2v^2$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.4cm,y=1.4cm,font=\small]
\coordinate (x0) at (0,0);
\coordinate (x1) at (2.3,0);
\coordinate (x2) at (0.9,1.9);
\coordinate (q) at (1.15,0.6184);
\coordinate (m01) at (1.15,0);
\coordinate (m02) at (0.45,0.95);
\coordinate (m12) at (1.6,0.95);
\fill[linkblue!18] (x0) -- (m01) -- (q) -- cycle;
\draw[thick] (x0) -- (x1) -- (x2) -- cycle;
\draw (q) -- (x0) (q) -- (x1) (q) -- (x2) (q) -- (m01) (q) -- (m02) (q) -- (m12);
\draw (1.15,0.08) -- (1.07,0.08) -- (1.07,0);
\fill (x0) circle (1.2pt) (x1) circle (1.2pt) (x2) circle (1.2pt);
\node[below left] at (x0) {$x_0$};
\node[below right] at (x1) {$x_1$};
\node[above] at (x2) {$x_2$};
\node[below] at (m01) {$q_1$};
\node at (1.4,0.62) {$q_2$};
\begin{scope}[xshift=4.9cm]
\coordinate (y0) at (0,0);
\coordinate (y1) at (2.4,0);
\coordinate (n) at (1.2,0);
\coordinate (a) at (1.2,0.7483);
\fill[linkblue!18] (y0) -- (n) -- (a) -- cycle;
\draw[thick] (y0) -- (y1);
\draw (y0) -- (a) -- (y1) (n) -- (a);
\draw (1.2,0.08) -- (1.12,0.08) -- (1.12,0);
\fill (y0) circle (1.2pt) (y1) circle (1.2pt);
\node[below left] at (y0) {$x_0$};
\node[below right] at (y1) {$x_1$};
\node[below] at (n) {$q_1$};
\node[above] at (a) {$q_2$};
\end{scope}
\end{tikzpicture}
\caption{Left, the flags of the six orders of three sites in the plane; the shaded one, of the order $x_0,x_1,x_2$, has vertices $x_0$, the midpoint $q_1$ of $x_0x_1$ and the circumcenter $q_2$. Right, the flags of the two orders of two sites, with an apex $q_2$ at distance $\sqrt2$ from both.}\label{fig:flags}
\end{figure}

\needspace{2\baselineskip}
\begin{lemma}\label{lem:flag}
Let $\Xi$ be the volume of a flag, $\Omega$ the fraction of the unit $3$-sphere of directions at $x_0$ along which rays from $x_0$ enter the flag, and $\Theta$ the fraction of the unit $2$-sphere of directions at $q_1$ orthogonal to $x_1-x_0$ along which rays from $q_1$ enter the face of the flag opposite $x_0$. For $k\le3$ these are densities with respect to the apex direction $e$, taken with counting measure for $k=3$, length on the unit circle for $k=2$ and area on the unit $2$-sphere for $k=1$. Then
\[
\Xi=\frac{Dh}{24},\qquad \Omega=\frac{Dh}{4\pi^2}\,\mathbb{E}\int_0^1\frac{\lambda^2\,d\lambda}{(h^2+\lambda^2t^2)^2},\qquad \Theta=\frac{D}{8\pi}\,\mathbb{E}\,t^{-3}.
\]
\end{lemma}

\begin{proof}
The face opposite $x_0$ is $\operatorname{conv}\{q_1,q_2,q_3,q_4\}$ and lies in the bisector hyperplane of $x_0x_1$, at distance $h$ from $x_0$. Take $q_1$ as origin in that hyperplane and orthonormal coordinates along the successive edges. For $k=3,4$ the face is the set of points $\lambda(f_2,f_3u,f_4v)$ with $0\le\lambda\le1$ and $0\le v\le u\le1$, with volume element $f_2f_3f_4\lambda^2\,d\lambda\,du\,dv$. For $k=2$ the apex direction $e$ runs over a circle in the plane orthogonal to the span of $S$, the points are $\lambda(f_2,f_3u\,e)$, and the volume element is $f_2f_3^2\lambda^2u\,d\lambda\,du$ per unit length of $e$. For $k=1$ the points are $\lambda f_2e$ with $e$ on a unit $2$-sphere, and the volume element is $f_2^3\lambda^2\,d\lambda$ per unit area of $e$. In each case this is $(D/2)\lambda^2\,d\lambda$ times $\mathbb{E}$ on functions of $\lambda$ and $t$, the marginal of $u$ under $\mathbb{E}$ being $2u\,du$, and the point has distance $\lambda t$ from $q_1$. The face therefore has area $D/6$, and the flag, the cone from $x_0$ over it, has volume $hD/24$. A volume element of the face at distance $\lambda t$ from $q_1$ is at distance $(h^2+\lambda^2t^2)^{1/2}$ from $x_0$, and subtends at $x_0$ the solid angle $h(h^2+\lambda^2t^2)^{-2}$ times its volume; dividing by the area $2\pi^2$ of the unit $3$-sphere gives $\Omega$. At $q_1$, the cone over the elements with given $(u,v)$ has volume $D/6$ times their $\mathbb{E}$-measure, while the cone of height $t$ over a set of directions of area $\omega$ has volume $t^3\omega/3$; so the face subtends the area $(D/2)\,\mathbb{E}\,t^{-3}$ at $q_1$, and dividing by $4\pi$ gives $\Theta$.
\end{proof}

With these quantities put
\begin{equation}\label{eq:F}
F=1-\frac{6A}{\pi^2}\,\mathbb{E}\int_0^1\frac{\lambda^2\,d\lambda}{(h^2+\lambda^2t^2)^2}+\frac{A-8}{8\pi h}\,w(h)\,\mathbb{E}\,t^{-3},
\end{equation}
so that for one flag
\begin{equation}\label{eq:flagscore}
\Xi-A\,\Omega+\frac{A-8}{24}\,w(h)\,\Theta=\frac{Dh}{24}\,F.
\end{equation}

Marchal's cells~\cite{Mar11} are unions of flags. A cell of $S$ is $\operatorname{conv}S$ if $k=4$, the convex hull of $S$ and one apex if $k=3$, and the union of these convex hulls over a set of apex directions if $k\le2$. For $k=4$ the flags of the $5!$ orders tile $\operatorname{conv}S$, by coning from its circumcenter over its facets and recursively within each facet; for $k\le3$ the flags of the $(k+1)!$ orders, with a fixed apex, tile the convex hull of $S$ and the apex. In a packing, the sets $S$ that have cells, and for $k\le3$ their apex directions, are those of \cref{prop:partition}, and each flag lies in the Voronoi cell of its first site. By~\eqref{eq:flagscore}, the next theorem, integrated over the apex directions when $k\le2$, is an inequality on each of Marchal's cells.

\needspace{2\baselineskip}
\begin{theorem}\label{thm:flags}
For every set $S$ of $k+1$ sites, $1\le k\le4$, lying on a sphere of radius less than $\sqrt2$ about some point, and for $k\le3$ every apex of $S$, the sum of $Dh\,F$ over the $(k+1)!$ orders of $S$ is nonnegative.
\end{theorem}

A single flag can have a negative left side in~\eqref{eq:flagscore}: in the Marchal cell of four centers $v_0,\dots,v_3$ with $|v_0-v_1|=21/10$ and all other distances $2$, it is about $-9\cdot10^{-5}$ for the flag of the order $(v_2,v_0,v_1,v_3)$, while its sum over all orders of the cell is positive. The proof occupies \cref{sec:density-orders} and \cref{app:signs}.

\needspace{4\baselineskip}
\begin{remark}\label{rem:simplex}
Let $S$ be a regular simplex of edge $2$, and let $A$ in~\eqref{eq:F} and~\eqref{eq:flagscore} be arbitrary. The flags of the orders that begin with a given site fill the corner of $S$ at that site, and those whose first edge is a given ordered pair fill the corner of $S$ along that edge, while $h=1$ and $w(1)=1$ on every flag. By~\eqref{eq:flagscore} the sum of $Dh\,F/24$ over the $120$ orders is therefore
\[
\vol S-5A\,\Omega_S+20\cdot\frac{A-8}{24}\,\Theta_S,
\]
where $\Omega_S$ is the fraction of directions at a vertex that point into $S$, and $\Theta_S$ the fraction of directions orthogonal to an edge at its midpoint that point into $S$. With $\sigma=\arcsin(1/4)$ we have $\vol S=\sqrt5/6$, $\Theta_S=1/8-3\sigma/(4\pi)$ by Girard's formula, and $\Omega_S=1/20-\sigma/(2\pi)$ by Gram's relation~\cite[\S14.1]{Gru03}; if copies of $S$ tiled $\R^4$, each vertex would have volume $\vol S/(5\Omega_S)=7.6175\ldots$ to itself and $4\Theta_S/\Omega_S=26.44\ldots$ edges, the numbers of \cref{sec:intro-weight}. So the sum is affine and increasing in $A$, and it vanishes at $A=11.76140287\ldots$, which is $8+12\alpha$ at the threshold $\alpha$ of~\cite[Proposition~4.4(ii)]{Was26}.
\end{remark}

\subsection{Averaging over the orders}\label{sec:density-orders}

Since the volume of a flag is $Dh/24$ (\cref{lem:flag}), \cref{thm:flags} says that $F$ has nonnegative mean when each order of $S$ is drawn with probability proportional to $Dh$. An order so drawn arises by deleting the sites of $S$ one at a time, each with probability equal to its barycentric coordinate for the circumcenter of the current face (\cref{lem:law}).

In place of the squared circumradius $s$ of a face we use a rescaling $\chi$ of it, $0$ at the regular simplex of edge $2$ and tending to $1$ as $s$ tends to $2$, because deletion acts simply on it. Deleting a site never raises $\chi$, and on average keeps at least the fraction $p_\ell(\chi)$ of it (\cref{lem:deletion}); this is what lets the average over the orders be taken one deletion at a time.

For a face with $\ell\ge2$ sites and squared circumradius $s<2$ put
\[
N_s=\frac{2}{2-s},\qquad E_s=N_s-\ell,\qquad \chi=\frac{E_s}{2+E_s},
\]
and for $0\le \chi\le1$
\[
L_\ell(\chi)=\frac{2(1-\chi)}{\ell-(\ell-2)\chi},\qquad p_\ell(\chi)=\frac{(\ell-2)L_\ell(\chi)}{2},
\]
so that $L_\ell(\chi)=2-s$. For an order of $S$, let $a,b,c,d$ be the values of $\chi$ for its initial faces with $\ell=2,3,4,5$ sites, set to $1$ for faces beyond $S$, where $s=2$. Thus $a=h^2-1$, and $F$ is a function of $(a,b,c,d)$ through $h^2=1+a$, $s_2=2-L_3(b)$, $s_3=2-L_4(c)$ and $s_4=2-L_5(d)$.

\begin{lemma}\label{lem:deletion}
Let $T$ be a face with $\ell\ge3$ sites $v_1,\dots,v_\ell$, squared circumradius $s<2$ and value $\chi$. Let $\Delta$ be the symmetric matrix with zero diagonal and $\Delta_{ij}=|v_i-v_j|^2/4-1$, put $M=I-\Delta$ and $z=M^{-1}\mathbf1$. Then $\sum_iz_i=N_s$ and the barycentric coordinates of the circumcenter of $T$ are $z_i/N_s$, and $z\ge\mathbf1$ entrywise. If $\chi_i$ denotes the value of the face $T\setminus\{v_i\}$, then $\chi_i\le \chi$ and
\begin{equation}\label{eq:deletion}
\sum_i\frac{z_i}{N_s}\,\chi_i\;\ge\;\sum_i\frac{z_i}{N_s}\,\frac{\chi_i}{1+\chi-\chi_i}\;\ge\;\frac{(\ell-2)\chi}{N_s}=p_\ell(\chi)\,\chi.
\end{equation}
\end{lemma}

The matrix $M$, the identity $\sum_iz_i=N_s$ and the barycentric coordinates $z_i/N_s$ of the circumcenter are Washburn's~\cite[(11) and Theorem~3.4(i)]{Was26}.

\begin{proof}
The matrix $2M$ is the Gram matrix of the sites about the circumcenter plus $(2-s)\mathbf1\mathbf1^{t}$, hence positive definite by \cref{lem:sites}(b). The nonnegative symmetric matrix $\Delta$ has spectral radius less than $1$: replacing a vector by the vector of the absolute values of its entries bounds the absolute value of the Rayleigh quotient of $\Delta$ by a Rayleigh quotient of $\Delta$, and these are less than $1$ because $M$ is positive definite. So $z=\sum_{n\ge0}\Delta^n\mathbf1\ge\mathbf1$. Multiplying the vector of barycentric coordinates of the circumcenter by the Gram matrix gives a multiple of $\mathbf1$, which gives the next two claims, and $E_s\ge0$, $0\le \chi<1$.

Every $z_j\le1+E_s/2$: for a largest entry $z_i$,
\[
z_i-1=\sum_j\Delta_{ij}z_j\le z_i\sum_j\Delta_{ji}\le\sum_{j\ne i}\sum_l\Delta_{jl}z_l=\sum_{j\ne i}(z_j-1)=E_s-(z_i-1).
\]
Now delete $v_i$. Write primes for the reduced system, $\gamma$ for the removed column of $\Delta$, and $E'$ for the quantity formed with $\ell-1$ sites in place of $\ell$. The restriction of $z$ to the other indices is $z'+z_i(M')^{-1}\gamma$, so that $E_s-E'=z_i-1+z_i\,\gamma^{t}z'\ge0$, which gives $\chi_i\le \chi$. Since $z'\le1+E'/2$ entrywise, by the same bound for the face with $\ell-1$ sites (for a two-site face $z'=(1,1)/(1-\theta)$, with $\theta$ the off-diagonal entry of its matrix $\Delta$, and equality holds),
\[
(2+E_s)(\chi-\chi_i)=\frac{E_s-E'}{1+E'/2}\le z_i-1+z_i\sum_j\Delta_{ij}.
\]
Summed over $i$, the right side is $2E_s$, because $\sum_iz_i\Delta_{ij}=z_j-1$; hence $\sum_i(\chi-\chi_i)\le2\chi$, that is, $\sum_i\chi_i\ge(\ell-2)\chi$. Each of the two terms on the right is also at most $(1+E_s/2)\sum_j\Delta_{ij}$, so $\chi-\chi_i\le\sum_j\Delta_{ij}\le z_i-1$. Therefore $1+\chi-\chi_i\le z_i$, and
\[
\sum_i\frac{z_i}{N_s}\,\frac{\chi_i}{1+\chi-\chi_i}\ge\sum_i\frac{\chi_i}{N_s}\ge\frac{(\ell-2)\chi}{N_s}.
\]
The first inequality in~\eqref{eq:deletion} holds because $\chi_i\le \chi$, and $(\ell-2)/N_s=p_\ell(\chi)$ because $2-s=L_\ell(\chi)$.
\end{proof}

\begin{lemma}\label{lem:law}
Give each order of $S$ a probability proportional to $Dh$. Then the initial faces of a random order arise by successive deletion: starting from $S$, the face with $\ell-1$ sites is obtained from the face with $\ell\ge3$ sites by deleting its site $v_i$ with probability $z_i/N_s$, with $z$ and $N_s$ as in \cref{lem:deletion} for that face, and the two orders of the last edge are equally likely.
\end{lemma}

\begin{proof}
Coning from the circumcenter of a face with $\ell\ge3$ sites over its facets divides the face into pyramids; the pyramid over the facet opposite $v_i$ has as height the distance between the two circumcenters and occupies the fraction $z_i/N_s$ of the volume of the face, its barycentric coordinate. Iterating down to the edge shows that, for $k=4$, the volume $Dh/24$ of the flag of an order is the volume of $S$ times the product of the deletion probabilities times $1/2$. For $k\le3$ the same holds for the factors of $Dh$ that come from the span of $S$, and the remaining factor of $D$, a constant multiple of a power of $\sqrt{2-r_S^2}$, is the same for all orders.
\end{proof}

By \cref{lem:law}, \cref{thm:flags} states that the expectation of $F$ is nonnegative when the order is drawn by successive deletion. Along such a draw $0\le a\le b\le c\le d\le1$ by \cref{lem:deletion}, and $a<1$. At $(a,b,c,d)=(0,0,0,1)$, that is $h=1$, $s_2=4/3$, $s_3=3/2$, $s_4=2$, one has $F=0$. This point is the flag of $\sqrt2D_4$. Its Voronoi cell $\{y:|y_i|+|y_j|\le\sqrt2\text{ for all }i\ne j\}$ has $24$ facets, each a regular octahedron of circumradius $1$ and volume $4/3$ at distance $1$ from the center, with $48$ congruent flags from the center of the facet through the center of a triangle and the midpoint of an edge to a vertex, of successive lengths $1/\sqrt3$, $1/\sqrt6$ and $1/\sqrt2$. Every vertex of the cell is at distance exactly $\sqrt2$ from the center, with eight sites tied there, and every flag has $k=3$, $D=1/6$ and its apex at a vertex. Coning to the center gives $\Xi=1/144$ and $\Omega=1/1152$ by transitivity on the $1152$ flags, and $\Theta=1/48$ by \cref{lem:flag}, the $48$ flags of a facet filling the directions at its center. Hence $\Xi-A\Omega+(A-8)\Theta/24=0$ for every $A$, as in~\cite[Proposition~4.4(i)]{Was26}.

For an integer vector $\mathbf g=(g_0,\dots,g_n)$ put
\[
\mathcal{B}_{\mathbf g}(t)=10^{-6}\sum_{i=0}^n\binom{n}{i}g_it^i(1-t)^{n-i},
\]
and define
\[
C(b)=\mathcal{B}_{\mathbf p}\bigl(\tfrac32L_3(b)\bigr),\qquad \mathbf p=(100,42530,64312,66830,80605,80605,80605,80605),
\]
\[
H(d)=\mathcal{B}_{\mathbf r}\bigl(\tfrac52L_5(d)\bigr),\qquad \mathbf r=(22742,7101,25039,7344,16058,11245,6953).
\]
Both are positive, and $C$ is nonincreasing, since its Bernstein coefficients are nondecreasing and $L_3$ is decreasing. About $C$ and $H$ the proof uses only this and the inequalities~\eqref{eq:s4}--\eqref{eq:s7}: they carry the gain from one level of the deletion chain to the next, and their coefficients are numerical choices.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:scalar}
Suppose that for $0\le a\le b\le c\le d\le1$ with $a<1$, quotients at zero being read as limits (at $a=b=0$ along $a\le b\to0$),
\begin{align}
\mathcal{R}&=\frac{F(a,b,c,d)-F(0,b,c,d)}{a}\ge0,\label{eq:s4}\\
p_3(b)(1+b-a)\mathcal{R}+\frac{F(0,b,c,d)-F(0,0,c,d)}{b}&\ge C(b),\label{eq:s5}\\
\frac{F(0,0,c,d)-F(0,0,0,d)}{c}+C(c)\,p_4(c)&\ge\frac{H(d)}{1+d-c},\label{eq:s6}\\
F(0,0,0,d)+d\,H(d)\,p_5(d)&\ge0.\label{eq:s7}
\end{align}
Then the expectation of $F$ under the law of \cref{lem:law} is nonnegative, and \cref{thm:flags} holds.
\end{proposition}

\begin{proof}
Fix the initial faces with three or more sites, that is $b$, $c$ and $d$, and write $\mathcal{J}$ for the quotient in~\eqref{eq:s5}. Then
\[
F(a,b,c,d)=F(0,0,c,d)+b\,\mathcal{J}+a\,\mathcal{R},
\]
and only the last term depends on the edge.

\emph{The average over the edge.} For $0<b<1$,
\[
\mathbb{E}[F\mid b,c,d]\ge F(0,0,c,d)+b\,C(b).
\]
If $\mathcal{J}\ge C(b)$, this holds since $F\ge F(0,b,c,d)\ge F(0,0,c,d)+b\,C(b)$ by~\eqref{eq:s4}. If $\mathcal{J}<C(b)$, then~\eqref{eq:s5} gives $a\mathcal{R}\ge(C(b)-\mathcal{J})\,a/\bigl(p_3(b)(1+b-a)\bigr)$, and the second inequality of~\eqref{eq:deletion} for $\ell=3$ gives, on averaging over the edge, $\mathbb{E}[F\mid b,c,d]\ge F(0,b,c,d)+(C(b)-\mathcal{J})\,b$, which is the same bound.

\emph{The average over the triangle.} Let $c<1$. Since $C(b)\ge C(c)>0$, averaging over the triangle by~\eqref{eq:deletion} for $\ell=4$, and then~\eqref{eq:s6}, give
\[
\mathbb{E}[F\mid c,d]\ge F(0,0,c,d)+c\,C(c)\,p_4(c)\ge F(0,0,0,d)+\frac{c\,H(d)}{1+d-c}.
\]

\emph{The last step.} Let $d<1$. Averaging over the face with four sites by the second inequality of~\eqref{eq:deletion} for $\ell=5$, and then~\eqref{eq:s7}, give
\[
\mathbb{E}F\ge F(0,0,0,d)+d\,H(d)\,p_5(d)\ge0.
\]

\emph{The boundary cases $b=0$, $b=1$, $c=1$, $d=1$.} For $b=0$ the inequality of the average over the edge is an identity, since then $a=0$. For $b=1$, where $p_3(1)=0$, the set $S$ is an edge, so $c=d=1$, and $F\ge F(0,1,1,1)$ by~\eqref{eq:s4}, with equality if $a=0$; since $\mathcal{J}$ does not depend on $a$, \eqref{eq:s5} at any $a$ with $0<a<1$, a point of the region as $a\le b=1$, gives $\mathcal{J}\ge C(1)$, also when the edge itself has $a=0$. Hence $F\ge F(0,0,1,1)+C(1)$, which is that inequality for $b=1$. For $c=1$, where $p_4(1)=0$, the first inequality of the average over the triangle holds since $b\,C(b)\ge0$. For $d=1$, where $p_5(1)=0$, the first inequality of the last step holds since $c\,H(d)/(1+d-c)\ge0$.
\end{proof}

\Cref{app:signs} proves~\eqref{eq:s4}--\eqref{eq:s7}, which completes the proof of \cref{thm:flags}.

\subsection{Proof of the volume inequality and of \texorpdfstring{\cref{thm:main}}{Theorem 1.1}}\label{sec:density-proof}

We prove~\eqref{eq:volume} by summing \cref{thm:flags} over a period, and deduce from it, with \cref{thm:count}, its finite form (\cref{cor:union}) and \cref{thm:main}. Let $X$ be nonempty and periodic: $X+\lambda=X$ for every $\lambda$ in a lattice $\Lambda\subset\R^4$ whose fundamental domains have volume $V$, and $X$ has $m$ orbits under $\Lambda$; a \emph{period} is a set of $m$ sites, one in each orbit. The Voronoi cell of a site $p$ is $\mathcal{V}_p=\{y\in\R^4:|y-p|\le|y-x|\text{ for all }x\in X\}$, a bounded polytope. For a site $p$, let $Z_p$ be $\mathcal{V}_p$ intersected with the closed ball of radius $\sqrt2$ about $p$~\cite{Mar11}, \cite[\S\S1--3]{Hal13}.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:partition}
Up to null sets, $Z_p$ is the disjoint union of a set $U_p$ swept by segments of length $\sqrt2$ from $p$ in a set of directions, and of flags that begin at $p$. Each flag belongs to a set $S\ni p$ of $k+1$ sites with circumradius less than $\sqrt2$, $1\le k\le4$, and for $k\le3$ to an apex of $S$, the apex directions forming a measurable set $\mathcal A_S$ that depends only on $S$. For each set $S$ that carries one of these flags, the flags of all $(k+1)!$ orders of $S$ occur, each in the Voronoi cell of its first site, with the same apex directions. The fractions $\Omega$ of the flags that begin at $p$, together with the fraction of directions swept by $U_p$, sum to $1$. For every ordered pair $(p,p')$ of distinct sites with $|p-p'|<2\sqrt2$, the fractions $\Theta$ of the flags whose first edge is $pp'$ sum to $1$. The Voronoi cells of the sites of a period meet pairwise in null sets, and their union is a fundamental domain of $\Lambda$ up to null sets; in particular their volumes add up to $V$.
\end{proposition}

\begin{proof}
\emph{The partition.} Follow each ray from $p$ until it meets the boundary of the Voronoi cell or the sphere of radius $\sqrt2$ about $p$; a ray that meets both at once is counted as meeting the sphere. The rays that meet the sphere sweep $U_p$. Let $\Gamma$ be a face of the Voronoi cell, of codimension $k\ge1$, met at squared distance less than $2$ from $p$, and let $S$ be the set of sites nearest to the points of its relative interior. At the point $y$ where $\Gamma$ is met, the sites of $S$ lie on a sphere of radius less than $\sqrt2$ about $y$, so \cref{lem:sites} applies: $S$ is affinely independent, and by~(c) and~(e) its circumcenter $q_S$, the foot of $y$ on its span, lies in $\Gamma$ and has all other sites strictly farther. Moreover $|y-p|^2=r_S^2+|y-q_S|^2$, where $r_S$ is the circumradius of $S$. The part of $\Gamma$ within distance $\sqrt2$ of $p$ is therefore a convex set containing $q_S$ in its relative interior, and coning from $q_S$ over its relative boundary partitions it up to null sets; the relative boundary consists of parts of faces of codimension $k+1$ and of points on the sphere. A ray from $q_S$ in $\Gamma$ that meets a face of codimension $k+1$ exactly on the sphere is counted as meeting the sphere. In a face of dimension at least $2$ such rays form a null set, and in a face of dimension $1$ the convention decides. A face whose sites have circumradius exactly $\sqrt2$ meets the ball in one point, so a set of five or more sites at distance exactly $\sqrt2$ from a point never occurs as a set $S$; such a point is reached only as an apex. Apply this first to the facet met by a ray from $p$, whose set is $\{p,x_1\}$ and whose circumcenter is the midpoint $q_1$ of $px_1$, then within that facet to the face of codimension $2$ met by a ray from $q_1$, and so on. Each step adds one site. A vertex of the cell, with $k=4$, ends the recursion, and so does the sphere, at an apex of the current set $S$; the apex directions that occur are those along which the segment of length $\sqrt{2-r_S^2}$ from $q_S$ stays in the face of $S$, and they depend only on $S$. The pieces so obtained are the flags of \cref{sec:density-flags}.

\emph{The orders of $S$.} Conversely, for a final set $S$, every nested chain of subsets has circumcenters in the corresponding faces by \cref{lem:sites}(d) and~(e), so every order of $S$ occurs, with the same apex directions.

\emph{The two sums of fractions.} The fractions $\Omega$ and that of $U_p$ partition the directions at $p$. If $|p-p'|<2\sqrt2$, the midpoint of $pp'$ lies in the relative interior of the common facet of the two cells by \cref{lem:sites}(e), and the recursion within that facet partitions the directions orthogonal to $p'-p$ at the midpoint, which gives the claim on $\Theta$.

\emph{The fundamental domain.} The Voronoi cells of a periodic packing set cover $\R^4$ and overlap in null sets, and $\mathcal{V}_{p+\lambda}=\mathcal{V}_p+\lambda$ for $\lambda\in\Lambda$, so the cells of a period form a fundamental domain of $\Lambda$ up to null sets.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:volume}]
Let $p$ run over the sites of a period, and let $\Omega(U_p)$ be the fraction of directions at $p$ swept by $U_p$. \Cref{thm:flags} bounds the sum over all the orders of a set $S$, while the flag of an order lies in the Voronoi cell of its first site; so the flags of a whole period are summed before the theorem is applied. Sum~\eqref{eq:flagscore} over the flags that begin at these sites, for $k\le3$ integrated over the apex directions, and group them by their final set of sites:
\[
\sum_{\text{flags}}\Bigl(\Xi-A\,\Omega+\frac{A-8}{24}\,w(h)\,\Theta\Bigr)=\sum_S\frac1{24}\sum Dh\,F.
\]
Each group is the union of Marchal's cells with its set of sites $S$~\cite[\S6.3]{HalDSP}, \cite[Definition~3.1]{Was26}, up to translation by the period lattice, each order of $S$ occurring once among the translates; on the right, $S$ runs over these sets up to translation, and the inner sum over the orders of $S$. Each group and each $U_p$ contributes
\[
\frac1{24}\sum Dh\,F\ge0,\qquad \vol U_p-A\,\Omega(U_p)=(2\pi^2-A)\,\Omega(U_p)\ge0,
\]
\predisplaypenalty=0
the first by \cref{thm:flags}, the second since the ball of radius $\sqrt2$ has volume $2\pi^2$. By \cref{prop:partition} the volumes, the fractions $\Omega$ and the terms $w(h)\Theta$ add up to
\begin{gather*}
\sum_{\text{flags}}\Xi+\sum_p\vol U_p=\sum_p\vol Z_p\le\sum_p\vol\mathcal{V}_p=V,\\
\sum_{\text{flags}}\Omega+\sum_p\Omega(U_p)=m,\qquad \sum_{\text{flags}}w(h)\,\Theta=\sum_p\sum_{p'\ne p}w(|p-p'|/2),
\end{gather*}
\predisplaypenalty=10000
where in the last sum $p'$ runs over all sites $p'\ne p$, translates included, so that each pair of sites is charged once at each end; pairs with $|p-p'|\ge2\sqrt2$ have $w=0$. Since ${w(|p-p'|/2)=K_1(|p-p'|)}$, the inner sum is $W_X(p)$, and adding all the contributions gives
\[
V\;\ge\;A\,m-\frac{379}{2400}\sum_pW_X(p)=8m+\frac{379}{2400}\sum_p\bigl(24-W_X(p)\bigr),
\]
as $A=8+24\cdot\frac{379}{2400}$. This is~\eqref{eq:volume}.
\end{proof}

\needspace{4\baselineskip}
\begin{corollary}\label{cor:union}
Let $Y\subset\R^4$ be a finite nonempty set with $|p-p'|\ge2$ for distinct $p,p'\in Y$, and let $U=\bigcup_{p\in Y}B(p,\sqrt2)$. Then $\vol U\ge8|Y|$. More precisely,
\[
\vol U\ge8|Y|+\frac{379}{2400}\sum_{p\in Y}\bigl(24-W_Y(p)\bigr),\qquad W_Y(p)=\sum_{p'\in Y\setminus\{p\}}K_1(|p-p'|),
\]
and every term of the sum is nonnegative.
\end{corollary}

\begin{proof}
Let $L\ge\operatorname{diam}Y+3$ and $X=Y+L\Z^4$. Points of $X$ in different translates of $Y$ are at distance at least $3$, so $X$ is a periodic packing set with period $Y$, and $W_X=W_Y$ on $Y$, since $K_1$ vanishes beyond $\zeta<3$. Adding the contributions in the proof of~\eqref{eq:volume} as there, but without the bound $\sum_p\vol Z_p\le V$, gives
\[
\sum_{p\in Y}\vol Z_p\ge8|Y|+\frac{379}{2400}\sum_{p\in Y}\bigl(24-W_X(p)\bigr),
\]
with $Z_p$ formed in $X$. A point of $U$ lies within $\sqrt2$ of a point of $Y$, so every site of $X$ nearest to it is within $2\sqrt2<3$ of $Y$; hence that site $x$ is in $Y$, and the point lies in $Z_x$. As $Z_p$ lies in the closed ball of radius $\sqrt2$ about $p$ and the sets $Z_p$ meet in null sets, $\sum_{p\in Y}\vol Z_p=\vol U$. Finally $W_Y(p)\le24$ by \cref{thm:count} applied to the vectors $p'-p$.
\end{proof}

Bezdek and L\'angi~\cite[Definition~1]{BL15} write $\delta_4(n,\lambda)$ for the largest fraction that $n$ nonoverlapping unit balls can fill of the union of the balls of radius $1+\lambda$ with the same centers. For $\lambda\ge\sqrt2-1$ these balls contain $U$, so \cref{cor:union} gives $\delta_4(n,\lambda)\le\pi^2/16$ for every $n$, and finite pieces of $\sqrt2D_4$ show that the constant cannot be lowered.

\needspace{4\baselineskip}
\begin{remark}\label{rem:cells}
A ball that touches $20$ others, with $W_X(x)=20$, can have a Voronoi cell of volume $8.5365\ldots$, which is $0.0952$ below the bound $\frac{1179}{100}-\frac{379}{2400}W_X(x)$ that~\eqref{eq:volume} would give for a single Voronoi cell; the configuration is in the deposit~\cite{Record}.
\end{remark}

\begin{proof}[Proof of \cref{thm:main}]
Let $X$ be a packing set, $\eta\in\R^4$ and $R>0$, and let $Y=X\cap\bar B(\eta,R+1)$; every unit ball that meets $B(\eta,R)$ has its center in $Y$, and there is nothing to prove if $Y$ is empty. Otherwise the set $U$ of \cref{cor:union} lies in $B(\eta,R+1+\sqrt2)$, so $8|Y|\le\vol B(\eta,R+1+\sqrt2)$, and the part of $B(\eta,R)$ covered by the balls has volume at most
\[
\frac{\pi^2}2|Y|\le\frac{\pi^2}{16}\vol B(\eta,R+1+\sqrt2)=\frac{\pi^2}{16}\Bigl(1+\frac{1+\sqrt2}R\Bigr)^4\vol B(\eta,R).
\]
Letting $R\to\infty$ gives the upper density bound $\pi^2/16$, uniformly in the center $\eta$.
\end{proof}

\section{Reduction to 51 cases}\label{sec:reduction}

A set that outweighs $24$ has to crowd many points close to touching. This section, with \cref{app:reduction-proofs}, shows that such a set has at most $32$ points of positive weight (\cref{prop:33}), and that the numbers $n$ of these and $N$ of those close to touching form one of $51$ pairs (\cref{thm:table}). The idea is that the points cannot all be near touching, so the farthest are far and weigh little; the others must then carry nearly all of the weight $24$, and few of them can be outer. Let $Y$ be as in \cref{thm:count}: a set of points of $\R^4$ with $|y|\ge2$ and mutual distances at least $2$. By separation only finitely many of its points have norm less than $\zeta$, and the others have weight $0$ and are dropped. \Cref{lem:contract,lem:radialcap}, and the propositions behind \cref{thm:table}, are normalized to minimal distance $1$ and use the half-norm $h=|y|/2$. We put
\[
g(h)=G(2h)=\Bigl(\frac{33-25h}{8}\Bigr)^2\quad(1\le h\le1.32),\quad\ r_w=\frac{\rho}{2}=\sqrt{\frac{500}{447}}\in(1.057623,1.057624).
\]
A point $y$ is \emph{inner} if $|y|\le\rho$, that is $h\le r_w$, and \emph{outer} otherwise, as in~\cite[(27) and \S8]{Was26}. Two points of norms $s,s'$ at distance at least $2$ make an angle with cosine at most $(s^2+s'^2-4)/(2ss')$, by the law of cosines, which increases in both norms for norms in $[2,2.64]$; for two inner points it is at most $1-2/\rho^2=553/1000$.

\subsection{The 51 pairs}\label{sec:reduction-table}

\needspace{4\baselineskip}
\begin{theorem}\label{thm:table}
Let $Y$ be a set of $n$ points of $\R^4$, $25\le n\le32$, with norms $s_1\le\dots\le s_n$ in $[2,\zeta)$, mutual distances at least $2$ and $\sum_{y\in Y}K_1(|y|)\ge24$, and let $N$ be the number of inner points. Then $(n,N)$ is one of the following $51$ pairs:
\[
\begin{array}{c|cccccccc}
n&25&26&27&28&29&30&31&32\\
\hline
N&23\text{--}25&21\text{--}25&20\text{--}26&20\text{--}27&20\text{--}27&21\text{--}27&21\text{--}27&22\text{--}27
\end{array}
\]
\end{theorem}

\subsection{Musin's bound and a contraction}\label{sec:reduction-caps}

Let $f_M$ be the polynomial with which Musin proved that at most $24$ unit balls touch a unit ball in $\R^4$~\cite[p.~3]{Mus08},
\[
500f_M(t)=26880t^9-53760t^7+35280t^5+8192t^4-4916t^3-2064t^2-217t-8,
\]
and $g_M(t)=f_M(-t)$.

\begin{lemma}\label{lem:cap}
If unit vectors $x_1,\dots,x_m$ of $\R^4$ have pairwise inner products at most $1/2$ and $e$ is a unit vector, then $\sum_{i:\langle e,x_i\rangle\ge0}\max\{g_M(\langle e,x_i\rangle),0\}\le6.1$.
\end{lemma}

Musin finds numerically that the sum is at most $2f_M(-\cos30^\circ)\approx6.0904$, the value at two vectors at angle $30^\circ$ to $e$ and $60^\circ$ to each other~\cite[\S6-F]{Mus08}; \cref{app:reduction-proofs} proves the bound $6.1$.

The proof of the next lemma moves the points near $-\omega$, for a unit vector $\omega$, away from $-\omega$ along great circles through $-\omega$, until they have the angles of at least $60^\circ$ that \cref{lem:cap} needs. Put $D(x)=11x/10+19x^2/5$, $r_0=607/1000$ and, for $x\ge0$ and $t\in[-1,1]$,
\[
\mathcal G_c(x,t)=\begin{cases}f_M(t+D(x))_+/6.1&\text{if }-t-D(x)\ge r_0,\\0&\text{otherwise.}\end{cases}
\]

\needspace{2\baselineskip}
\begin{lemma}\label{lem:contract}
Let $z_i=h_ix_i$ be points with unit vectors $x_i$, norms $h_i=|z_i|$ in $[1,1.32]$ and mutual distances at least $1$, and let $\omega$ be a unit vector. Then $\sum_i\mathcal G_c(h_i-1,\langle\omega,x_i\rangle)\le1$.
\end{lemma}

The proof is in \cref{app:reduction-proofs}.

\subsection{Radial bounds}\label{sec:reduction-radial}

We use the functions $Z_n$ and $H_k$ and \cref{lem:positivity} of \cref{sec:engine-positivity}, which do not depend on this section. For $a=h^2-1$ put $v(a)=(1,a,\dots,a^{\ell-1})^t/(1+a)^2$, and for points of half-norms $h,k$ with $a=h^2-1$, $d=k^2-1$ and cosine $t$
\[
\mathcal K(a,d,t)=\sum_{n=0}^{p}\bigl((1+a)(1+d)\bigr)^{n/2}v(a)^tA_nv(d)\,Z_n(t),
\]
for positive semidefinite matrices $A_0,\dots,A_p$ of order $\ell$. The next lemma bounds $\sum g$ by a two-point form, as in the method of Delsarte, Goethals and Seidel~\cite{DGS77}, with a further term, Musin's term, from his extension of that method~\cite[\S4-A, Theorem~1]{Mus08}. In the lemma this term is the polynomial $H$: the second inequality lets $\mathcal K$ be positive where $\mathcal G_c$ is, at cosines below $-r_0$, and by \cref{lem:contract} this costs at most $H(a)$ for each point, which the first inequality pays.

\begin{lemma}\label{lem:radialcap}
Let $M_0=\begin{pmatrix}c&b^t\\b&A_0\end{pmatrix}$ and $A_1,\dots,A_p$ be positive semidefinite, let $H$ be a polynomial with $H\ge0$ on $[0,R^2-1]$, and let $\beta_0,\beta_1$ be numbers such that, for $1\le h,k\le R\le1.32$,
\begin{align*}
2b^tv(a)+\mathcal K(a,a,1)+H(a)+g(h)&\le\beta_l,\\
\mathcal K(a,d,t)&\le\tfrac12\bigl(H(a)\mathcal G_c(k-1,t)+H(d)\mathcal G_c(h-1,t)\bigr),
\end{align*}
the first with $l=0$ for $h\le r_w$ and $l=1$ for $h\ge r_w$, the second for $-1\le t\le(1+a+d)/(2hk)$.
Then every finite set of points $z$ with norms $h=|z|$ in $[1,R]$ and mutual distances at least $1$, with $N_0$ inner and $N_1$ outer points, has $\sum g(h_i)\le c+N_0\beta_0+N_1\beta_1$.
\end{lemma}

\begin{proof}
By \cref{lem:positivity}(a), applied to $M_0$ with $e$ the first unit vector and $p_i=(0,v(a_i))$, and to $A_n$ with $p_i=h_i^nv(a_i)$,
\[
0\le c+2b^t\sum_iv(a_i)+\sum_{i,j}\mathcal K(a_i,a_j,x_{ij}).
\]
Separation gives $x_{ij}\le(1+a_i+a_j)/(2h_ih_j)$, so the second hypothesis applies to each pair, and by \cref{lem:contract} with $\omega=x_i$ the off-diagonal terms add up to at most $\sum_iH(a_i)$. Adding the first hypothesis over the points gives the claim.
\end{proof}

\needspace{2\baselineskip}
\begin{proposition}\label{prop:near}
For $(m,R)=(28,1.110)$, $(29,1.160)$, $(30,1.200)$, $(31,1.235)$ and $(32,1.265)$, every $m$ points $z$ with norms $h=|z|$ in $[1,R]$ and mutual distances at least $1$ have $\sum g(h_i)<24$.
\end{proposition}

\begin{proof}
For each $(m,R)$, \cref{lem:radialcap} holds with certificates for which $c+m\max\{\beta_0,\beta_1\}<24$ (\cref{sec:certificates}).
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:K1floors}
Let $28\le n\le32$, and let $n$ points of $\R^4$ with norms $s_1\le\dots\le s_n$ in $[2,2.64)$ and mutual distances at least $2$ have $\sum K_1(s_i)\ge24$. Then $s_j>2+R_j$ for $28\le j\le n$, where $(R_{28},\dots,R_{32})=(0.220,0.320,0.400,0.470,0.530)$.
\end{lemma}

\begin{proof}
By downward induction on $j$, suppose $s_k>2+R_k$ for $j<k\le n$ and $s_j\le2+R_j$. The first $j$ points have half-norms at most $1+R_j/2$, which is $1.110$, $1.160$, $1.200$, $1.235$, $1.265$ for $j=28,\dots,32$, so the row $(m,R)=(j,1+R_j/2)$ of \cref{prop:near}, applied to these $j$ points, gives $\sum_{i\le j}G(s_i)<24$. For $u=R_j$ put $q_u=(G-K_1)/(1-G)$ at $2+u$, which is positive since $K_1<G<1$ on $(2,2.64)$ by \cref{lem:K1}. On $[2,2+u]$ we have $K_1(s)=P(s-2)$ and $G-K_1\ge q_u(1-G)$: the difference vanishes at $2$, and after division by $s-2$ its Bernstein coefficients of degree $6$ on this interval are nonnegative. Hence $\sum_{i\le j}K_1(s_i)\le(1+q_u)\sum_{i\le j}G(s_i)-q_uj$, and as $\sum_{i\le j}G(s_i)<24$,
\[
\sum_{i\le j}K_1(s_i)<24-(j-24)q_{R_j},
\]
and the later points have $K_1(s_k)\le K_1(2+R_k)$. As $K_1\ge0$,
\[
\sum K_1<24-(j-24)q_{R_j}+\sum_{j<k\le n}K_1(2+R_k)\le24-(j-24)q_{R_j}+\sum_{j<k\le32}K_1(2+R_k).
\]
The numbers $(j-24)q_{R_j}-\sum_{j<k\le32}K_1(2+R_k)$ are $0.0203955\ldots$, $0.15505\ldots$, $0.18774\ldots$, $0.16311\ldots$, $0.12324\ldots$ for $j=28,\dots,32$, all positive, which is a contradiction.
\end{proof}

\subsection{Three-point bounds at small radius}\label{sec:reduction-mixed}

\begin{proposition}\label{prop:mixed}
Let $\mathcal Z$ be a set of points $z$ with norms $h=|z|$ in $[1,R]$ and mutual distances at least $1$.
\begin{enumerate}
\item If $|\mathcal Z|$ and $R$ are as in a row of the first table below, then $\sum g<24$.
\item If $|\mathcal Z|$, $n_0$ and $R$ are as in a row of the second table below, and at most $n_0$ points of $\mathcal Z$ are inner, then $\sum g<24$.
\end{enumerate}
\[
\begin{array}{cc}
|\mathcal Z|&R\\
\hline
25&1.021\\
26&1.070\\
27&1.100
\end{array}
\qquad\qquad
\begin{array}{ccc}
|\mathcal Z|&n_0&R\\
\hline
28&19&1.32\\
29&19&1.32\\
30&20&1.32\\
31&20&1.32\\
32&21&1.32
\end{array}
\]
\end{proposition}

The proof is in \cref{app:reduction-proofs}. It adds to the two-point form in the proof of \cref{lem:radialcap} a three-point form, from \cref{lem:positivity}(b) with a weight $\mu_h$ on each point, and moves terms between points, pairs and triples by two identities. The certificate of each part supplies the one-point and pair tests of \cref{lem:radialcap} with the new terms added, and a triple test, which bounds the terms of each triple of points by $0$. In both parts the norms are first raised towards $R$ until $\sum g=24$, so that weights that depend on $g(h)$ have a known sum.

\subsection{Proof of \texorpdfstring{\cref{thm:table}}{Theorem 3.1}}\label{sec:reduction-proof}

As $K_1\le G$, also $\sum G\ge24$. For $n\ge28$, \cref{lem:K1floors} gives $s_{28}>2.220>\rho$, so $N\le27$; and \cref{prop:mixed}(b), applied to the half-norms $|y|/2$, excludes at most $19$ inner points for $n=28,29$, at most $20$ for $n=30,31$ and at most $21$ for $n=32$. For $n=26,27$, \cref{prop:mixed}(a) gives $s_{26}>2.140$ and $s_{27}>2.200$, so $N\le n-1$. Outer points have $K_1<\kappa_1=K_1(2.115246)=0.62798\ldots$, and the numbers $22+3\kappa_1$, $20+6\kappa_1$ and $19+7\kappa_1+K_1(2.200)$ are less than $24$; for $n=27$ the point of norm $s_{27}>2.200>\rho$ is one of the outer points. This gives $N\ge23$, $21$ and $20$ for $n=25$, $26$ and $27$. \qed

\subsection{Thirty-three or more points}\label{sec:reduction-33}

\begin{proposition}\label{prop:33}
Let $Y$ be a set of $n\ge33$ points of $\R^4$ with norms in $[2,2.572730]$ and mutual distances at least $2$. Then $\sum_yK_1(|y|)<24$.
\end{proposition}

The proof is in \cref{app:reduction-proofs}. The certificate supplies the pair test of \cref{lem:radialcap} with $H=0$, so that Musin's term does not enter, and one-point tests with $K_1(2h)$ in place of $g(h)$. If $25$ or more points are inner, \cref{prop:mixed}(a) shows that their half-norms exceed $1$ by more than $0.021$ in total, and the one-point bound used for inner points then decreases in the half-norm.

\section{Marked three-point bounds}\label{sec:engine}

If the weights of the points of a configuration add up to at least $24-\sigma$, for a fixed $\sigma\ge0$, their losses of weight give each point a share of one budget. The directions then form a spherical code in which each cosine has an upper bound, its \emph{cap}, affine in the shares of its two points (\cref{lem:chord}). Such codes are excluded by \emph{marked three-point bounds}: the three-point bound of Bachoc and Vallentin~\cite{BV08}, with a block for each class of points, and with one point marked at random according to the shares (\cref{thm:marked}). The theorem is stated for an abstract system of classes, caps and marks, since \cref{sec:cases} and \cref{app:remaining} apply it to all the $51$ pairs but $(29,20)$ and $(31,21)$, each with its own classes, windows and budget. For the pair $(27,25)$ the method is carried out with its numbers in \cref{sec:cases-ordinary}, which can be read alongside this section. The further terms that a few certificates add are proved in \cref{app:further}, and can be set aside at first.

Throughout, $Y$ is a finite set of points $y_1,\dots,y_{|Y|}$ of $\R^4$ with $|y_i|\ge2$ and $|y_i-y_j|\ge2$ for $i\ne j$. We write $s_i=|y_i|$, $x_i=y_i/s_i$ and $x_{ij}=\langle x_i,x_j\rangle$, so that
\begin{equation}\label{eq:kappa}
x_{ij}\le\kappa(s_i,s_j),\qquad \kappa(y,z)=\frac{y^2+z^2-4}{2yz}.
\end{equation}
On $[2,2.64]^2$ the function $\kappa$ increases in each variable, and $\kappa\le\kappa(2.64,2.64)=1-2/2.64^2$.

\subsection{Positive forms}\label{sec:engine-positivity}

Let $U_k$ be the Chebyshev polynomials of the second kind and $Z_k=U_k/(k+1)$, the zonal harmonics of $S^3$ normalized by $Z_k(1)=1$. Let $P_k$ be the Legendre polynomials and
\[
H_k(x,y,z)=\bigl((1-x^2)(1-y^2)\bigr)^{k/2}P_k\Bigl(\frac{z-xy}{\sqrt{(1-x^2)(1-y^2)}}\Bigr),
\]
a polynomial, with $H_0=1$, $H_1=z-xy$ and $(k+1)H_{k+1}=(2k+1)(z-xy)H_k-{k(1-x^2)(1-y^2)H_{k-1}}$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:positivity}
Let $x_1,\dots,x_n$ be unit vectors in $\R^4$ and $x_{ij}=\langle x_i,x_j\rangle$.
\begin{enumerate}
\item Let $Q$ be a positive semidefinite matrix and $p_1,\dots,p_n$ vectors of its size. Then for $k\ge1$
\[
\sum_{i,j}p_i^{t}Qp_j\,Z_k(x_{ij})\ge0,
\]
the sum running over all ordered pairs, $i=j$ included; and $(e+\sum_ip_i)^tQ(e+\sum_ip_i)\ge0$ for every vector $e$ of that size.
\item Fix an index $i$. Let $F$ be a positive semidefinite matrix, let $q_j$ for $j\ne i$ be vectors of its size, let $k\ge0$, and let $e$ be a vector of that size, with $e=0$ unless $k=0$. Then
\[
e^tFe+2\sum_{j\ne i}e^tFq_j+\sum_{j,l\ne i}q_j^tFq_l\,H_k(x_{ij},x_{il},x_{jl})\ge0,
\]
the last sum running over ordered pairs, $j=l$ included.
\end{enumerate}
The vectors $p_i$ and $q_j$ may depend on the points in any way, for instance on their norms (compare~\cite[Theorem~4.1]{Mus14}), classes or marks.
\end{lemma}

\begin{proof}
(a) By the addition formula~\cite[(4)]{BV08}, $Z_k(\langle x,y\rangle)$ is a positive multiple of $\sum_s\phi_s(x)\phi_s(y)$ for an orthonormal basis $(\phi_s)$ of the harmonics of degree $k$ on $S^3$, and the sum equals that multiple of $\sum_sW_s^tQW_s$ with $W_s=\sum_i\phi_s(x_i)p_i$. The second claim is clear. 

(b) Let $v_j$ be the vector of values of an orthonormal basis of the harmonics of degree $k$ on $S^2$ at the unit vector in the direction of the projection of $x_j$ orthogonal to $x_i$, normalized as in (a) and multiplied by $(1-x_{ij}^2)^{k/2}$; put $v_j=0$ when $x_j=\pm x_i$ and $k>0$, and $v_j=1$ when $k=0$. Then $\langle v_j,v_l\rangle=H_k(x_{ij},x_{il},x_{jl})$, as in the proof of~\cite[Theorem~3.2]{BV08}, and the left side is $w^t(F\otimes I)w\ge0$ with $w=e\otimes1+\sum_jq_j\otimes v_j$.
\end{proof}

\subsection{Marks}\label{sec:engine-chord}

Sort the points of $Y$ into classes $r$, class $r$ holding $n_r\ge1$ points, all with norms in a window $[a_r,v_r]\subset[2,2.64]$, where $K_1(a_r)>K_1(v_r)$ for every $r$, and write $r_i$ for the class of $y_i$. Let $\sigma\ge0$ and suppose
\[
T=\sum_rn_rK_1(a_r)-24+\sigma>0 .
\]
Put
\[
A_r=\frac{K_1(a_r)-K_1(v_r)}{T},\quad \bar u_r\in[\min\{1,A_r\},1],\quad d_r=\frac{v_r-a_r}{A_r},\quad w_{rs}=\frac{d_r}{2a_s}\Bigl(1+\frac{4-a_s^2}{a_rv_r}\Bigr).
\]

\begin{lemma}\label{lem:chord}
If $\sum_iK_1(s_i)\ge24-\sigma$ and $\sum_rn_r\bar u_r\ge1$, there are numbers $u_i$ with $0\le u_i\le \bar u_{r_i}$ and $\sum_iu_i=1$ such that for all $i$, and for all $i\ne j$, with $r=r_i$ and $s=r_j$,
\begin{equation}\label{eq:caps}
s_i\le a_r+d_ru_i,\qquad x_{ij}\le\min\bigl\{\kappa(v_r,v_s),\;\kappa(a_r,a_s)+w_{rs}u_i+w_{sr}u_j,\;1-2/2.64^2\bigr\}.
\end{equation}
\end{lemma}

\begin{proof}
The losses $e_i=K_1(a_{r_i})-K_1(s_i)$ lie in $[0,K_1(a_r)-K_1(v_r)]$ and add up to at most $T$. As $K_1$ is convex, the loss is concave in $s_i$ on the window and vanishes at $a_r$, so it lies above its chord: $e_i\ge(s_i-a_r)A_rT/(v_r-a_r)$, that is $s_i-a_r\le d_re_i/T$. The numbers $e_i/T$ lie in $[0,\bar u_{r_i}]$ and add up to at most $1$; raise them, each within $[e_i/T,\bar u_{r_i}]$, until they add up to $1$, which is possible since $\sum_rn_r\bar u_r\ge1$. This gives the first inequality. For the second, $x_{ij}\le\kappa(s_i,s_j)$ by~\eqref{eq:kappa}, $\kappa$ increases in each variable, and
\[
\kappa(y,z)-\kappa(a,z)=\frac{(y-a)}{2z}\Bigl(1+\frac{4-z^2}{ay}\Bigr),
\]
where the bracket is at least $1+(4-2.64^2)/4>0.25$, and the factor after $y-a$ is at most $(1+(4-a_s^2)/(a_rv_r))/(2a_s)$ for $y\le v_r$ and $z\ge a_s$, since $4-z^2\le0$. Applying this to $s_i$ and then, symmetrically, to $s_j$ gives $\kappa(s_i,s_j)\le\kappa(a_r,a_s)+w_{rs}u_i+w_{sr}u_j$. The other two bounds are $\kappa(s_i,s_j)\le\kappa(v_r,v_s)$ and $\kappa\le1-2/2.64^2$.
\end{proof}

Since $e_i\le T$, a window may also be shortened to the norms whose loss is at most $T$. The number $u_i$ is the \emph{mark} of $y_i$, its share of the budget $T$. By~\eqref{eq:caps} every cosine is at most an affine function of two marks. In~\cite[\S7.6]{Li26} the directions outside a set of $24$ carry marks with squares summing to at most $1$, and the cosines among the $24$ have a constant bound; here the marks sum to $1$, and inner points carry them too.

\subsection{The exclusion theorem}\label{sec:engine-marked}

We state the exclusion theorem for an abstract system. The data are finitely many classes $r$, with $n_r\ge1$ points, $n=\sum n_r$, mark bounds $\bar u_r\in[0,1]$, a set $\mathcal{U}$ of vectors $u\in\R^n$ with $0\le u_i\le \bar u_{r_i}$ and $\sum u_i=1$, invariant under permutations within each class, and functions $\beta_{rs}(u,v)=\beta_{sr}(v,u)$. The system $(\mathcal{S})$ asks for unit vectors $x_1,\dots,x_n$ of $\R^4$ and $u\in\mathcal{U}$ with
\[
x_{ij}\le\beta_{r_ir_j}(u_i,u_j)\qquad(i\ne j).
\]
By \cref{lem:chord}, when $\sum_rn_r\bar u_r\ge1$, the directions and marks of a configuration with $\sum_iK_1(s_i)\ge24-\sigma$ solve $(\mathcal{S})$ with the caps~\eqref{eq:caps} and $\mathcal{U}=\{0\le u_i\le \bar u_{r_i},\ \sum u_i=1\}$. A class with $\bar u_r>0$ has two labels, plain $r$ and marked $r'$; a class with $\bar u_r=0$ has the plain label only. Classes with a cap for each pair of classes are as in~\cite[Theorem~1.2]{dLOV14}, and three-point bounds with a pole as in~\cite[Theorem~1]{Mus19}.

We exclude $(\mathcal{S})$ by adding up terms of four kinds, each nonnegative on every solution, and bounding the sum from above by a negative number. Two kinds are in every certificate: a two-point form sees pairs of points, as in the two-point bound, and a three-point form fixes one point and ranges over the triples that contain it, as in the three-point bound of Bachoc and Vallentin~\cite{BV08}, with a block for each class as in~\cite[Lemma~4.4]{BBMB26}. A three-point form uses what a two-point form cannot: the constraint on the cosine of two points given their cosines to the base point, the three being inner products of three unit vectors; by \cref{lem:root} its matrix may also depend affinely on the mark of the base point. Some certificates add mark moments, in the marks alone, and counts of the points of one class near a fixed point. In the lemmas below, $x_1,\dots,x_n$ are unit vectors of $\R^4$ and $x_{ij}=\langle x_i,x_j\rangle$. A point of a class with $\bar u_r=0$ has mark $0$, and terms that would give it its marked label are absent.

The first kind of term is a \emph{two-point form}: a sum of $Z_k(x_{ij})$ over all pairs of points, with coefficients from a matrix indexed by the labels. In~\eqref{eq:caps} the cap $\kappa(a_r,a_s)+w_{rs}u_i+w_{sr}u_j$ on $x_{ij}$ loosens linearly in the marks of the two points, their shares of the budget $T$, so a term that does not involve the marks has to be bounded with every cosine at its loosest cap. The random form of the next lemma involves them. Every point has a mark; for marks of sum $1$, one point $M$, the \emph{outcome}, is in addition \emph{marked}, and $M=i$ with probability $u_i$. In the form for $M$, the point $M$ carries its marked label and every other point its plain label, so that $Q$ gives the marked point coefficients of its own. The random form is the mean of these forms over $M$; in this way a certificate can charge each point according to its share of the budget.

\needspace{2\baselineskip}
\begin{lemma}\label{lem:global}
Let $k\ge1$ and let $Q$ be a positive semidefinite matrix indexed by the labels. For marks $u_i\ge0$ put $p_i=(1-u_i)e_{r_i}+u_ie_{r_i'}$, and for a point $M$ of a class with $\bar u_r>0$ let $\ell^M_i$ be the label $r_i'$ if $i=M$ and $r_i$ otherwise. Then the \emph{random} and the \emph{mean} form
\[
G_k^{\mathrm{rand}}=\sum_Mu_M\sum_{i,j}Q[\ell^M_i,\ell^M_j]\,Z_k(x_{ij}),\qquad G_k^{\mathrm{mean}}=\sum_{i,j}p_i^tQp_j\,Z_k(x_{ij})
\]
are nonnegative, the inner sums running over all ordered pairs, $i=j$ included.
\end{lemma}

\begin{proof}
For each $M$ the inner sum is \cref{lem:positivity}(a) with $p_i$ the unit vector $e_{\ell^M_i}$, and $u_M\ge0$. The mean form is \cref{lem:positivity}(a) directly.
\end{proof}

Another two-point form, the discount form of \cref{lem:discount}, lowers the random form by a term linear in the marks when all cosines are at most $1-2/2.64^2$.

The second kind of term, a \emph{three-point form}, takes each point of a class in turn as the index $i$ fixed in \cref{lem:positivity}(b), the \emph{base point}. Fix a class $r$, an integer $k\ge0$ and integers $D[r,s]$, one for each class $s$. The three-point form at a point $i$ of class $r$ is the left side of \cref{lem:positivity}(b),
\[
\Psi_i=e^tFe+2\sum_{j\ne i}e^tFq_j+\sum_{j,l\ne i}q_j^tFq_l\,H_k(x_{ij},x_{il},x_{jl}),
\]
with a positive semidefinite matrix $F$ and a fixed vector $e$ that vanishes outside the first coordinate. The matrix $F$ is indexed by a first coordinate, present only for $k=0$; by a block for each class $s$, whose coordinates stand for the powers $x^0,\dots,x^{D[r,s]-k}$ and which is empty if $D[r,s]<k$. For each class $s$ with $\bar u_s>0$, $F$ may also have a further block of the same powers, for the marked point of class $s$. Then
\[
q_j=\iota_{r_j}\bigl(1,x_{ij},\dots,x_{ij}^{D[r,r_j]-k}\bigr)+[j=M]\,\iota'_{r_j}\bigl(1,x_{ij},\dots,x_{ij}^{D[r,r_j]-k}\bigr),
\]
where $\iota_s$ places a vector in the block of class $s$ and $\iota'_s$ in the further block for the marked point of class $s$, with $0$ in every other coordinate. The form $\Psi_i$ has an $F$ without the further blocks, and only the first term of $q_j$. The form $\Psi^M_i$, for a point $M$ of a class with $\bar u_s>0$, has an $F$ with the further blocks, and $[j=M]$ is $1$ if $j=M$ and $0$ otherwise. With two classes, $0$ and $1$, and no further blocks,
\[
q_j=\begin{cases}\bigl(0;\,1,x_{ij},\dots,x_{ij}^{D[r,0]-k};\,0,\dots,0\bigr)&\text{if }r_j=0,\\
\bigl(0;\,0,\dots,0;\,1,x_{ij},\dots,x_{ij}^{D[r,1]-k}\bigr)&\text{if }r_j=1,\end{cases}
\]
the leading $0$ being the first coordinate.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:root}
Let $r$ be a class, $k\ge0$, and $0\le u_i\le \bar u_{r_i}$.
\begin{enumerate}
\item Let $\alpha\in\{0,1\}$, with $\alpha=1$ only if $\bar u_r>0$, and let the $\Psi_i$ be formed as above with integers $D_\alpha[r,s]$ and a matrix $F=F_{\alpha,r,k}$. Then
\[
\sum_{r_i=r}\omega_\alpha(i)\,\Psi_i\ge0,\qquad\text{where }\omega_0(i)=1-u_i/\bar u_r\ (\text{or }1\text{ if }\bar u_r=0)\text{ and }\omega_1(i)=u_i .
\]
\item Let the $\Psi^M_i$ be formed as above with integers $D'[r,s]$ and a matrix $F=F'$ with the further blocks. Then $\sum_{r_i=r}\sum_Mu_M\Psi^M_i\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{lem:positivity}(b), each $\Psi_i$ and each $\Psi^M_i$ is nonnegative; and $\omega_\alpha(i)\ge0$ and $u_M\ge0$ because $0\le u_i\le \bar u_{r_i}$.
\end{proof}

A \emph{certificate} for $(\mathcal{S})$ is a function $\Upsilon$ of the directions and marks that is a sum of two-point forms (\cref{lem:global}) and three-point forms (\cref{lem:root}), and possibly of the further terms of \cref{rem:further}, each nonnegative on every solution of $(\mathcal{S})$. The next theorem reduces a certificate, whatever the number of points, to inequalities in the cosines and marks of at most three points. It uses that every term of \cref{lem:global,lem:root} is nonnegative and is a sum, over points, pairs and triples, of functions of their cosines and marks; the random and three-point forms are moreover affine in the marks, as the caps of \cref{lem:chord} are.

\needspace{6\baselineskip}
\begin{theorem}\label{thm:marked}
Let $\Upsilon$ be a certificate for $(\mathcal{S})$.
\begin{enumerate}
\item If $\Upsilon$ is invariant under permutations of the points within each class, then, on unit vectors and marks of sum $1$, it is identically equal to
\begin{equation}\label{eq:rows}
C+\sum_\tau\mathbb{E}_\tau R_\tau,
\end{equation}
where $\tau$ runs over the types of pairs and triples that occur (multisets of classes), $\mathbb{E}_\tau$ is the mean over the pairs or triples of type $\tau$, $C$ is a constant, and the \emph{row} $R_\tau$ depends only on the cosines and marks of the pair or triple.
\item Let $\Upsilon=C+\sum_\tau\mathbb{E}_\tau R_\tau$ on unit vectors and marks of sum $1$, with a constant $C$ and rows $R_\tau$ as in~(a). If $R_\tau\le L_\tau$ on a set $\mathcal D_\tau$ containing the cosines and marks of every pair or triple of type $\tau$ of every solution of $(\mathcal{S})$, and $C+\sum_\tau L_\tau<0$, then $(\mathcal{S})$ has no solution.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Each term of $\Upsilon$ is a sum, over points, pairs and triples (a base point and two further points for the three-point forms), of functions of their cosines and marks, averaged over the outcome $M$ in the random and discount forms and in \cref{lem:root}(b). As $\sum_iu_i=1$, the outcomes outside a pair or triple, which give it its plain labels, have total probability $1$ minus the sum of its marks; also $u_i^2=u_i-\sum_{j\ne i}u_iu_j$, and a function of one point can be spread over the pairs that contain it. Averaging over the permutations within classes, which leave $\Upsilon$ unchanged, makes the function of a pair or triple depend only on its type, and collecting the terms of each type gives~\eqref{eq:rows}.

(b) On a solution, $\Upsilon\ge0$ by \cref{lem:global,lem:discount,lem:root}, as mark moments are nonnegative on $\mathcal U$, and by \cref{lem:poleterms}; so $0\le\Upsilon=C+\sum_\tau\mathbb{E}_\tau R_\tau\le C+\sum_\tau L_\tau<0$.
\end{proof}

For two classes, $0$ and $1$, with $\bar u_0,\bar u_1>0$, and one degree $k$, the rows can be written out. Let a pair of type $(0,1)$ have cosine $x$, mark $u$ at its point of class $0$ and mark $v$ at its point of class $1$. The outcome $M$ is its point of class $0$ with probability $u$, its point of class $1$ with probability $v$, and a point outside the pair, which leaves the pair its plain labels, with probability $1-u-v$. So the random two-point form of degree $k$ contributes to $R_{(0,1)}$ the term
\[
2n_0n_1\,Z_k(x)\bigl((1-u-v)\,Q[0,1]+u\,Q[0',1]+v\,Q[0,1']\bigr),
\]
affine in the marks, $n_0n_1$ being the number of pairs of this type. Let a triple of type $(0,0,1)$ consist of the points $a,b$ of class $0$ and $c$ of class $1$. Each of the three is a base point in turn, and the three-point forms of \cref{lem:root}(a) of degree $k$ contribute to $R_{(0,0,1)}$ the term
\[
\binom{n_0}2n_1\sum_\alpha\Bigl(2\,\omega_\alpha(c)\,q_a^tF_{\alpha,1,k}q_b\,H_k(x_{ca},x_{cb},x_{ab})+\sum_{(i,j)}2\,\omega_\alpha(i)\,q_j^tF_{\alpha,0,k}q_c\,H_k(x_{ij},x_{ic},x_{jc})\Bigr),
\]
where $(i,j)$ runs over $(a,b)$ and $(b,a)$, and in each summand the vectors $q$ are formed at its base point, as before \cref{lem:root}. The weight $\omega_\alpha$ of the base point is affine in its mark, and the other two marks do not enter. The terms of the three-point forms with $j=l$ or with $e$, and the diagonal terms of the two-point forms, involve one or two points, and are spread over the pairs as in the proof.

\begin{remark}\label{rem:further}
Every certificate has two-point forms and the three-point forms of \cref{lem:root}(a), for each class $r$, each $\alpha$ and each $k$; each degree $k=1,\dots,k_{\max}$ has one two-point form, with its own matrix $Q=Q_k$, which is the random form of \cref{lem:global} unless \cref{app:further} says otherwise. A few certificates add further terms, nonnegative on every solution of $(\mathcal{S})$, that use more of what is known about it: mean or discount two-point forms, the three-point forms of \cref{lem:root}(b), \emph{mark moments}, which are polynomials of degree at most $2$ in the marks that are nonnegative on $\mathcal{U}$, and \emph{counts}, which bound the number of points near one point. \Cref{app:further} proves them and lists the pairs that use them.
\end{remark}

Terms whose total is zero on marks of sum $1$ may be moved between rows and the constant $C$: constants, multiples of a mark, products of two marks, and polynomials in one cosine affine in the marks; the bounds $L_\tau$ are for the rows after these moves. A triple row is a polynomial in its three cosines, affine in its marks (a triple contains at most one marked point in each outcome) unless products of marks are moved into it; a pair row is a polynomial in its cosine and marks, or piecewise one where counts enter.

\section{Stability of the 24-cell}\label{sec:stability}

Any $24$ unit vectors of $\R^4$ with pairwise cosines at most $\frac12+\varepsilon$, where $0\le\varepsilon\le3/2000$, can be matched with a rotated copy of the $24$ roots of $D_4$ scaled to norm $1$, the vertices of the $24$-cell, so that the squared distances add up to at most $(27\varepsilon)^2$ (\cref{prop:near24}). This is a quantitative form of the uniqueness of the $24$-point kissing configuration. The count needs it for the pairs $(25,24)$ and $(26,24)$ when their outer points have norms above $2.493552$, because as these norms approach $\zeta$ the statement to prove tends to that uniqueness. There a far point is at cosine at most about $0.643$ to each of $24$ directions whose pairwise cosines are close to $\frac12$. When these pairwise cosines are at most $\frac12$, the $24$ directions are a rotated copy of the scaled roots, by that uniqueness. Every direction is at cosine at least $1/\sqrt2$ to one of these roots, so no such point exists. All $24$ directions are needed for this: if one root is removed, its own direction is at cosine at most $\frac12$ to the other $23$, and a far point fits there.

The proof first matches the directions with the roots, with squared error at most $9/25$ (\cref{thm:k5015}). This step uses an energy $\mathcal F$ of the $24$ directions, a sum over the pairs of a polynomial in their cosine that vanishes at the roots. Semidefinite certificates at level two of the hierarchy of de Laat and Vallentin~\cite{dLV15}, built on the zonal matrices of~\cite[\S\S2--3, Proposition~2.3]{dLLdMK24}, involve sets of up to four points, as does $\mathcal F^2$, a sum over pairs of pairs. Three such certificates, each a bound on $\phi\mathcal F-\mathcal F^2$ for one value of $\phi$, exclude three intervals of values of $\mathcal F$, which cover $[1,24.7]$ (\cref{prop:slices}); with a two-point bound, $\mathcal F<17.83$ (\cref{lem:fmax}), this gives $\mathcal F<1$ when the cosines are at most $1003/2000$. A second argument shows that $\mathcal F\ge1$ for every set that cannot be matched closely with the roots, even with pairwise cosines up to a slightly larger bound (\cref{thm:bridge}, proved in \cref{sec:stability-bridge}). So every such set can be matched closely with the roots. A statement proved by certificates (\cref{prop:capture}) brings the squared error below $0.0598$, and a contact estimate on the hexagons of the $24$-cell (\cref{lem:hexagon}) then gives the linear bound.

From \cref{prop:near24} we deduce the pole lemma (\cref{lem:stabpole}), which the count uses for $(25,24)$ and $(26,24)$: $24$ unit vectors whose pairwise cosines barely exceed $\frac12$ leave room for a further direction, the \emph{pole}, at cosine at most $0.661$ to all of them only if they pay a definite total excess. A contraction of the sphere (\cref{lem:contraction}) moves the $24$ directions apart, each by little, until their cosines are at most $1003/2000$; they then lie so close to a rotated copy of the roots that the pole would be at cosine less than $1/\sqrt2$ to each of these roots. \Cref{thm:bridge} also uses \cref{prop:capture}. The certificates of this section are described in \cref{sec:stability-certificates}.

\subsection{Codes and labelings}\label{sec:stability-codes}

Let $u_1,\dots,u_{24}$ be the roots of $D_4$ scaled to norm $1$, the $8$ vectors with one coordinate $\pm1$ and the others $0$, and $(\pm\frac12,\pm\frac12,\pm\frac12,\pm\frac12)$. Two roots are \emph{adjacent} if their inner product is $1/2$ (these $96$ pairs are the edges of the $24$-cell) and \emph{opposite} if it is $-1$ ($12$ pairs). A \emph{$(4,24,a)$ spherical code} is a list $W=(w_1,\dots,w_{24})$ of unit vectors of $\R^4$ with $x_{ij}=\langle w_i,w_j\rangle\le a$ for $i\ne j$. A \emph{labeling} is a bijection $\sigma$ from the indices to the roots; its squared error is
\[
t_\sigma(W)=\min_{Q\in O(4)}\sum_{i=1}^{24}\bigl|w_i-Qu_{\sigma(i)}\bigr|^2,
\]
and the \emph{labeling distance} of $W$ is $d(W)=\min_\sigma t_\sigma(W)^{1/2}$. Since the roots are carried to themselves by the reflection in a coordinate hyperplane, the minimum over $O(4)$ equals the minimum over rotations, the labeling being changed accordingly. We call $W$ \emph{far} if $d(W)>3/5$. Put
\[
\mathcal H(t)=\frac{4096}{81}\Bigl[(t+1)\bigl(t+\tfrac12\bigr)t\bigl(t-\tfrac12\bigr)\Bigr]^2,\qquad \mathcal F(W)=\sum_{i<j}\mathcal H(x_{ij}).
\]
Then $\mathcal H\ge0$, $\mathcal H$ vanishes exactly at the four inner products $-1,-\frac12,0,\frac12$ of the roots, and $\mathcal F$ vanishes on rotated copies of the roots; compare~\cite[\S5.1]{dLLdMK24}.

\needspace{4\baselineskip}
\begin{theorem}\label{prop:near24}
Let $0\le\varepsilon\le3/2000$, and let $w_1,\dots,w_{24}$ be unit vectors of $\R^4$ with $\langle w_i,w_j\rangle\le\frac12+\varepsilon$ for $i\ne j$. Then there are a rotation $Q$ and a bijection $\sigma$ of $\{1,\dots,24\}$ with $\sum_i{|w_i-Qu_{\sigma(i)}|^2}\le(27\varepsilon)^2$, where $u_1,\dots,u_{24}$ are the roots of $D_4$ scaled to norm $1$. That is, every $(4,24,\frac12+\varepsilon)$ code has labeling distance at most $27\varepsilon$. In particular, any $24$ unit vectors of $\R^4$ with pairwise inner products at most $\frac12$ are, in some order, a rotated copy of $u_1,\dots,u_{24}$.
\end{theorem}

At $\varepsilon=0$ this is the uniqueness of the $24$-point kissing configuration, proved by de Laat, Leijenhorst and de Muinck Keizer~\cite[Theorem~5.3]{dLLdMK24}; the proof in \cref{sec:stability-near24} comes from the certificates of this section and gives it in a stability form.

Other stability theorems for $24$ unit vectors hold only for caps much closer to $\frac12$, or need a path of codes joining the code to $D_4$, while the count in \cref{sec:cases} needs a bound for every $(4,24,1003/2000)$ code. They are~\cite[Theorem~5.75]{BBMB26}, for the cap $\frac12+2\cdot10^{-26}$;~\cite[Theorem~7.56 and p.~164]{BBMB26}, for $\frac12+9/5000$ along a path; and~\cite[Proposition~8.1]{Li26}, for $20001/40000$.

\needspace{4\baselineskip}
\begin{proposition}\label{thm:k5015}
Every $(4,24,1003/2000)$ code has labeling distance at most $3/5$.
\end{proposition}

\needspace{2\baselineskip}
\begin{proposition}\label{prop:capture}
Let $W$ be $24$ unit vectors of $\R^4$ and $\sigma$ a labeling with $\langle w_i,w_j\rangle\le318/625$ whenever $u_{\sigma(i)}$ and $u_{\sigma(j)}$ are adjacent. If $t_\sigma(W)\le3/4$, then $t_\sigma(W)<0.0598$.
\end{proposition}

The reason is the rigidity of the $24$-cell. At the roots the $96$ adjacent cosines equal $\frac12$, and the hypothesis lets each of them rise only to $318/625$. To first order a displacement of the roots changes the adjacent cosines by a linear map, written out in the proof of \cref{lem:hexagon}. For displacements along the sphere these changes all vanish only for the rotations: the graph of adjacent roots is infinitesimally rigid up to rotations. It also carries a positive self-stress: the $96$ edges fall into $16$ hexagons, each edge in exactly one, and over each hexagon the six changes add up to $0$ for every displacement. So they cannot all be nonpositive unless all vanish, and, to first order, a displacement along the sphere raises some adjacent cosine by at least a fixed multiple of the size of its component orthogonal to the rotations. Under the cap a labeling is therefore either close to the roots or far from them. The certificates of \cref{sec:stability-certificates} make this quantitative up to $t_\sigma(W)=3/4$.

\subsection{A contact estimate near the 24-cell}\label{sec:stability-hexagon}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:hexagon}
Let $W$ be $24$ unit vectors of $\R^4$ with $d=d(W)\le2$, and $\sigma$ a labeling attaining $d$. Then
\begin{equation}\label{eq:contact}
d\sqrt{1-d^2/4}\le\sqrt6\,\Bigl(\bigl\|\bigl(x-\tfrac12\bigr)_+\bigr\|+\sqrt{15/14}\,d^2\Bigr),
\end{equation}
the norm taken over the $96$ pairs $\{i,j\}$ for which $u_{\sigma(i)}$ and $u_{\sigma(j)}$ are adjacent.
\end{lemma}

The proof follows the stress argument of~\cite[proof of Theorem~7.56]{BBMB26}, with the spectrum of~\cite[Lemma~5.50]{BBMB26}.

\begin{proof}
Relabel and rotate so that $\sigma$ is the identity and $w_i=u_i+e_i$ at the best rotation, and put $\alpha_i=|e_i|^2$ and $P=\sum\alpha_i^2$, so that $d^2=\sum\alpha_i$ and $P\le d^4$. For displacements $v=(v_1,\dots,v_{24})$ define $Mv$ on the $96$ adjacent pairs by
\[
(Mv)_{ij}=\bigl\langle u_j-\tfrac12u_i,v_i\bigr\rangle+\bigl\langle u_i-\tfrac12u_j,v_j\bigr\rangle .
\]
The $96$ edges fall into $16$ disjoint hexagons: each $2$-plane spanned by an edge contains exactly $6$ roots, and the $6$ edges among them form a $6$-cycle in which the two neighbors of each vertex add up to it. Hence the $6$ rows of $M$ over a hexagon add up to $0$~\cite[Lemma~7.55]{BBMB26}. The matrix $M^tM$ has eigenvalues $0,1,5/2,3,4$ with multiplicities $30,29,8,21,8$ (an integer computation, in the deposit~\cite{Record}), and its kernel is spanned by the $24$ radial displacements ($v_i=u_i$, $v_l=0$ for $l\ne i$) and the $6$ infinitesimal rotations ($v_i=Xu_i$, $X$ skew)~\cite[Proposition~3.3]{CJKT11}, two families orthogonal to each other, as $\langle u_i,Xu_i\rangle=0$. At the best rotation $\sum_i\langle e_i,Xu_i\rangle=0$ for every skew $X$, so $e$ is orthogonal to the rotations, and its part in the kernel is its radial part; as $\langle u_i,e_i\rangle=-\alpha_i/2$ since $|w_i|=|u_i|=1$, this part has squared norm $P/4$. As the least nonzero eigenvalue is $1$,
\[
\|Me\|^2\ge d^2-\frac P4\ge d^2\Bigl(1-\frac{d^2}4\Bigr).
\]
A list of $6$ numbers with sum $0$ and at most $5$ positive entries has $\sum x^2\le6\sum x_+^2$, since the squares of the negative entries add up to at most the square of the sum of the positive ones; so $\|Me\|\le\sqrt6\,\|(Me)_+\|$. On an edge,
\[
(Me)_{ij}=x_{ij}-\frac12+r_{ij},\qquad r_{ij}=\frac{\alpha_i+\alpha_j}4-\langle e_i,e_j\rangle .
\]
With $H=\sum_{\mathrm{edges}}\alpha_i\alpha_j$, so that $2H\le d^4-P$, and since each root has $8$ neighbors,
\[
\|r\|\le\frac14\sqrt{8P+2H}+\sqrt H\le\frac14\sqrt{7P+d^4}+\frac1{\sqrt{14}}\sqrt{7d^4-7P}\le\sqrt{\frac{15}{14}}\,d^2,
\]
the last step by the Cauchy--Schwarz inequality. Since $(Me)_{ij}\le(x_{ij}-\frac12)_++|r_{ij}|$, we have $\|(Me)_+\|\le\|(x-\frac12)_+\|+\|r\|$, and the three bounds together give~\eqref{eq:contact}.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:k5015}}{Proposition 5.2}}\label{sec:stability-k5015}

\needspace{4\baselineskip}
\begin{proposition}\label{thm:bridge}
Every $(4,24,318/625)$ code with $\mathcal F<1$ has labeling distance at most~$3/5$.
\end{proposition}

\Cref{thm:bridge} is proved in \cref{sec:stability-bridge}; \cref{sec:stability-ideas} gives the ideas.

\begin{lemma}\label{lem:fmax}
Let $a\le1$, $c_0\in\mathbb Q$, $c_1,\dots,c_{k_{\max}}\ge0$ and $\hat p=c_0-\sum_{k=1}^{k_{\max}}c_kZ_k$. If $\hat p\ge \mathcal H/2$ on $[-1,a]$, then every $(4,24,a)$ code has $\mathcal F\le552c_0+24\sum_kc_k$. For $a=1003/2000$ there are such numbers with $k_{\max}=9$ and $552c_0+24\sum_kc_k<17.83$.
\end{lemma}

\begin{proof}
On $[-1,a]$ we have $-\mathcal H/2\ge-c_0+\sum_kc_kZ_k$, so \cref{lem:onevar} with $q=-\mathcal H/2$ gives $-\mathcal F/2\ge-276c_0-12\sum_kc_k$, that is $\mathcal F\le552c_0+24\sum_kc_k$. For the second statement the coefficients are in the deposit~\cite{Record}, and $\hat p-\mathcal H/2$ is positive on $[-1,1003/2000]$.
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:slices}
Every $(4,24,1003/2000)$ code satisfies $\phi\mathcal F-\mathcal F^2\le V$ for each of the three pairs
\[
(\phi,V)=\Bigl(\frac{17}5,\,2\Bigr),\quad\Bigl(\frac{89}{10},\,\frac{25}2\Bigr),\quad\Bigl(\frac{154}5,\,150\Bigr).
\]
\end{proposition}

This is proved by three level-two certificates (\cref{sec:stability-certificates}), found with ClusteredLowRankSolver~\cite{LdL24}. Certificates of this kind do not seem to reach far beyond $1003/2000$. For slightly larger cosines, a program of the same kind, at the degrees used here, gives only the trivial bound $\phi\mathcal F-\mathcal F^2\le\phi^2/4$.

\begin{proof}[Proof of \cref{thm:k5015}]
Let $W$ be a $(4,24,1003/2000)$ code. By \cref{prop:slices}, $\mathcal F(W)$ lies outside each open interval $\bigl(\phi/2-\sqrt{\phi^2/4-V},\,\phi/2+\sqrt{\phi^2/4-V}\bigr)$, and these three intervals contain
\[
(0.7567,\,2.6433),\qquad(1.7477,\,7.1523),\qquad(6.0641,\,24.7359),
\]
which cover $[1,24.7]$. By \cref{lem:fmax}, $\mathcal F(W)<17.83<24.7$. Hence $\mathcal F(W)<1$, and since $1003/2000<318/625$, $W$ is a $(4,24,318/625)$ code; \cref{thm:bridge} gives $d(W)\le3/5$.
\end{proof}

\subsection{How \texorpdfstring{\cref{thm:bridge}}{Proposition 5.5} is proved}\label{sec:stability-ideas}

Let $W$ be a $(4,24,318/625)$ code. Call $\{i,i'\}$ a \emph{nearly antipodal pair} if $x_{ii'}<-87/100$. Two unit vectors at cosine below $-87/100$ to a third are at cosine above $2(87/100)^2-1=0.5138$ to each other, above the cap; so no point lies in two of them, and they form a matching. The proof that a far code has $\mathcal F\ge1$ is by cases on their number $m\le12$.

For $m\le11$ the bound holds for every $(4,24,318/625)$ code, far or not. An inequality $\mathcal H\ge c+\sum_kc_kZ_k$ on $[-1,318/625]$ with all $c_k\ge0$ gives $\mathcal F\ge276c-12\sum_kc_k$ (\cref{lem:onevar}). Adding to $\mathcal H$ a multiple of the indicator of the cosines below $-87/100$, whose sum over the pairs is $m$, gives the bound for $m\le8$. For $9\le m\le11$ the positivity behind \cref{lem:onevar} is used for the matched and the unmatched points separately, and the two cosines from a point to the points of a nearly antipodal pair are bounded together, since the three points have a positive semidefinite Gram matrix.

For $m=12$ a bound must use that $W$ is far, since the roots themselves have $12$ nearly antipodal pairs and $\mathcal F=0$. Let $\varepsilon_i=1+x_{ii'}$ be the \emph{defect} of the nearly antipodal pair $\{i,i'\}$, and $\Sigma$ the sum of the $12$ defects. A \emph{transversal} picks one point from each nearly antipodal pair; its \emph{line energy} $\Lambda$ is the sum, over its $66$ pairs, of the squared distance from $x_{ij}$ to $\{-\frac12,0,\frac12\}$. At the roots every transversal consists of $12$ roots, one from each opposite pair, and has $\Lambda=0$. A transversal near such $12$ roots, in a code of small $\Sigma$, puts the partners near the negatives of these roots, and so the whole code near the roots. Farness forbids this: by \cref{prop:capture} every labeling of a far code has squared error above $3/4$. So farness enters as a lower bound on the line energy of every transversal: on each range of $\Sigma$ the proof finds a number $e$, a gap, such that every transversal of a far code with $\Sigma$ in that range has $\Lambda>e$. Averaged over the $2^{12}$ transversals, this bounds from below a sum over the $264$ pairs of points in distinct nearly antipodal pairs, and it joins, with a multiplier, the positivity tests used for $m\le11$.

A gap is proved by rounding the Gram matrix of a transversal to entries $-\frac12$, $0$, $\frac12$. By \cref{lem:c26} a transversal with $\Lambda\le13/50$ has, up to permutations and sign changes, a rounding among only $28$, and every gap $e$ used is at most $13/50$. For each of the $28$ a certificate shows, through \cref{lem:halfframe} or through the distance from the positive semidefinite matrices of rank at most $4$, that no transversal of a far code with that rounding has $\Lambda\le e$ (\cref{sec:bridge-gaps}). On each range of $\Sigma$ the gap is then combined with the defects, through the terms of $\mathcal F$ on the nearly antipodal pairs and through \cref{lem:crosscap}, and above $\Sigma=3/10$ no gap is needed.

\subsection{Proof of \texorpdfstring{\cref{prop:near24}}{Theorem 5.1}}\label{sec:stability-near24}

Once \cref{thm:k5015} and \cref{prop:capture} have brought a $(4,24,\frac12+\varepsilon)$ code close to the roots, the contact estimate of \cref{lem:hexagon} bounds its labeling distance linearly in $\varepsilon$.

\begin{proof}[Proof of \cref{prop:near24}]
Let $W$ be a $(4,24,\frac12+\varepsilon)$ code and $d=d(W)$. As $\frac12+\varepsilon\le1003/2000$, \cref{thm:k5015} gives $d\le3/5$. A labeling attaining $d$ has squared error $d^2\le9/25<3/4$ and all cosines at most $\frac12+\varepsilon<318/625$, so \cref{prop:capture} gives $d^2<0.0598$, and $d<0.245$.

Each of the $96$ terms of $(x-\frac12)_+$ in~\eqref{eq:contact} is at most $\varepsilon$, so $\|(x-\frac12)_+\|\le\sqrt{96}\,\varepsilon$; since $\sqrt6\cdot\sqrt{96}=24$ and $\sqrt6\cdot\sqrt{15/14}=\sqrt{45/7}$, \cref{lem:hexagon} gives
\[
f(d)=d\sqrt{1-d^2/4}-\sqrt{45/7}\,d^2\le24\varepsilon\le\frac{9}{250}.
\]
The function $f$ is concave on $[0,1]$, and $f(0.0405)$ and $f(0.245)$ exceed $9/250$, as $\sqrt{45/7}<2.536$; so $f>9/250$ on $[0.0405,0.245]$, and $d<0.0405$. On $[0,0.0405]$, as $f(0)=0$, concavity gives $f(d)\ge\frac{d}{0.0405}f(0.0405)\ge\frac89d$, so $d\le\frac98\cdot24\varepsilon=27\varepsilon$. At $\varepsilon=0$ this gives $d=0$: a labeling and a rotation carry $W$ onto the roots.
\end{proof}

\subsection{The pole lemma}\label{sec:stability-pole}

\begin{lemma}\label{lem:stabpole}
Let $24$ points of $\R^4$ have norms $s_1,\dots,s_{24}\ge2$ and one more point have norm $s_{25}\in[2,2.64]$, all at mutual distances at least $2$. Then $\sum_{i\le24}(s_i-2)>S_*=\Sstar$.
\end{lemma}

For norms extremely close to $2$, compare~\cite[Corollary~7.30]{BBMB26}. Our proof uses \cref{prop:near24} and the following lemma, proved in \cref{sec:stability-lemmas}.

\begin{lemma}\label{lem:contraction}
Let $y_1,\dots,y_n$ be distinct points of the unit sphere $S^{q-1}$, $q\ge3$, write $\ell(x,y)=\arccos\langle x,y\rangle$, and let $\eta_1,\dots,\eta_n\ge0$ with $\eta=\sum_i\eta_i$. Then there are points $y_1',\dots,y_n'$ of $S^{q-1}$ with
\[
\ell(y_i',y_j')\ge\frac{\ell(y_i,y_j)+\eta_i+\eta_j}{1+\eta/\pi}\quad(i\ne j),\qquad\ell(y_i,y_i')\le\eta .
\]
\end{lemma}

The idea is to move the directions of the $24$ points apart, each by little, until \cref{prop:near24} places them close to a rotated copy of the roots; the pole would then make an angle of more than $45^\circ$ with each of these roots. We measure angles on $S^3$, with $\ell$ as in \cref{lem:contraction}.

\begin{proof}[Proof of \cref{lem:stabpole}]
Let $w_i$ be the direction of the $i$-th point, $z$ that of the last one, $x_{ij}=\langle w_i,w_j\rangle$ and $a_i=s_i-2$, and suppose $\sum_{i\le24}a_i\le S_*$. For $s,t\ge2$,
\[
\frac12+\frac{s+t-4}{4}-\kappa(s,t)=\frac{(s-2)(t-2)(s+t+2)}{4st}\ge0,
\]
so by~\eqref{eq:kappa}, for $i\ne j$, $x_{ij}\le\frac12+\frac{a_i+a_j}4\le\frac12+\frac{S_*}4=0.5045$. Each $s_i\le2+S_*=2.018$, and $\kappa$ increases in each variable on $[2,2.64]^2$, so $\langle w_i,z\rangle\le\kappa(s_i,s_{25})\le\kappa(2.018,2.64)<0.661$.

The derivative of $\arcsin$ is convex and increasing on $[\frac12,0.5045]$, below $1.1548$ at $\frac12$ and below $1.1582$ at $0.5045$, so $\arcsin x-\arcsin\frac12\le1.1565\,(x-\frac12)$ there. As $\frac\pi3-\arccos x=\arcsin x-\arcsin\frac12$, with $\eta_i=1.1565\,a_i/4$ this gives
\begin{equation}\label{eq:warpangle}
\ell(w_i,w_j)\ge\frac\pi3-\eta_i-\eta_j\qquad(i\ne j),
\end{equation}
trivially when $x_{ij}\le\frac12$; and $\eta=\sum_i\eta_i\le1.1565\,S_*/4=0.00520425$.

The points $w_i$ are distinct, since $x_{ij}<1$. By \cref{lem:contraction} on $S^3$ and by~\eqref{eq:warpangle}, there are unit vectors $w_i'$ with $\ell(w_i,w_i')\le\eta$ and all mutual angles at least
\[
\frac{\ell(w_i,w_j)+\eta_i+\eta_j}{1+\eta/\pi}\ge\frac{\pi/3}{1+\eta/\pi}=\frac\pi3-\vartheta,
\]
where, as $\pi<22/7$, $\vartheta=\eta/(3(1+\eta/\pi))\le0.00520425/(3(1+7\cdot0.00520425/22))<0.001732$. Since $\cos(\frac\pi3-\vartheta)=\frac12\cos\vartheta+\frac{\sqrt3}2\sin\vartheta\le\frac12+\frac{\sqrt3}2\vartheta$ and $\vartheta<\sqrt3/1000$, the vectors $w_i'$ have pairwise inner products below $\frac12+\frac3{2000}$. As a chord is shorter than its arc, $|w_i-w_i'|\le\eta<0.00521$.

By \cref{prop:near24} with $\varepsilon=3/2000$, there are a labeling $\sigma$ and a rotation $Q$ with $\sum_i|w_i'-Qu_{\sigma(i)}|^2\le(27\varepsilon)^2=0.0405^2$, so $v_i=Qu_{\sigma(i)}$ satisfies $|w_i'-v_i|\le0.0405$. Hence, for every $i$,
\[
\langle v_i,z\rangle\le\langle w_i,z\rangle+|w_i-w_i'|+|w_i'-v_i|<0.661+0.00521+0.0405=0.70671<\frac1{\sqrt2}.
\]
But with $z'=Q^tz$, the largest of the $\langle v_i,z\rangle=\langle u_{\sigma(i)},z'\rangle$ is $\max\{\|z'\|_\infty,\|z'\|_1/2\}$, from the roots with one coordinate $\pm1$ and from the others, and it is at least $1/\sqrt2$, as $1=|z'|^2\le\|z'\|_\infty\|z'\|_1$: every direction is within $45^\circ$ of a root. This is a contradiction.
\end{proof}

\section{The 51 cases}\label{sec:cases}

We state and prove \cref{thm:cases} at the end of this section (\cref{sec:cases-proof}): in each of the $51$ pairs of \cref{thm:table}, the weights add up to less than $24$. With \cref{thm:table} and \cref{prop:33}, this gives \cref{thm:count}. One argument closes $25$ of the $51$ pairs, those of the second row of \cref{tab:cases}: two classes, the caps of \cref{lem:chord}, and a certificate of \cref{thm:marked}; we give it in full for $(27,25)$ (\cref{sec:cases-ordinary}). The other pairs need a third class, the stability theorem of \cref{sec:stability}, or further devices; \cref{tab:cases} gives, for each pair, how it is closed and where. For $(29,20)$ and $(31,21)$ we found no certificate with marks; bounds without marks, which follow the norms of the points (\cref{sec:cases-radial}), close both.

In this section $Y$ is a set of $n$ points of $\R^4$ with norms $2\le s_1\le\dots\le s_n<\zeta$ and mutual distances at least $2$, $N$ of them inner, that is, of norm at most $\rho=\sqrt{2000/447}$. Since $2.115246<\rho<2.11525$ and $\zeta<2.572730$, inner points have norms in $[2,2.11525]$ and outer points norms in $[2.115246,2.572730]$. As $K_1\le G$, a bound $\sum G<24$ also gives $\sum K_1<24$. With fixed steps, the marks are formed from numbers chosen in advance, not from the chords of $K_1$ (\cref{lem:steps}). A pole is one point treated as a class of its own, with mark $0$ (\cref{lem:pole}). A slice is a short range of the outer norms with a certificate of its own. A ladder goes from $m-1$ to $m$ outer points: the bound for $m-1$ lets the certificate for $m$ assume that no outer norm is large (\cref{sec:cases-remaining}).

\begin{table}[ht]
\centering
\caption{How the $51$ pairs are closed, and where. M: \cref{thm:marked} with two classes, the inner and the outer points, unless the entry says otherwise; the further terms of some certificates are listed in \cref{app:further}.}\label{tab:cases}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.47\textwidth}>{\raggedright\arraybackslash}p{0.14\textwidth}}
\toprule
pairs&how closed&in\\
\midrule
$(25,23)$, $(25,24)$, $(25,25)$&\cref{prop:25}: fixed steps (\cref{lem:2302}) when $s_{24}\ge2.115$, otherwise a pole (\cref{lem:pole}); for $(25,24)$, slices of its norm and, beyond $2.493552$, the stability theorem (\cref{lem:onepole})&\cref{sec:cases-25}\\
$(26,25)$, $(27,25)$, $(27,26)$, $(28,24)$--$(31,24)$, $(28,25)$--$(31,25)$, $(28,26)$--$(31,26)$, $(28,27)$--$(31,27)$, $(32,22)$--$(32,27)$&M, as for $(27,25)$ (\cref{prop:2725}); $(28,24)$ in six pieces&\cref{sec:cases-ordinary}\\
$(27,24)$&M on windows of the least outer norm, with three classes in some (\cref{prop:2724})&\cref{sec:cases-2724}\\
$(26,21)$--$(30,21)$&M, a ladder (\cref{lem:ladders}(a))&\cref{sec:cases-other}\\
$(26,23)$--$(31,23)$&M through fixed steps, a ladder (\cref{lem:ladders}(c))&\cref{sec:cases-other}\\
$(26,24)$&M on slices of the two outer norms; slices of the pole (\cref{lem:onepole}(a)); beyond $2.493552$, the stability theorem (\cref{lem:onepole}(b))&\cref{sec:cases-remaining}, \cref{sec:cases-2624}\\
$(27,20)$, $(28,20)$&M for $G$ through fixed steps, with splits on the largest norms&\cref{sec:cases-G}\\
$(26,22)$--$(31,22)$&M through fixed steps up to five outer points, then a ladder (\cref{lem:ladders}(b))&\cref{sec:cases-22}\\
$(29,20)$, $(31,21)$&no marks: \cref{thm:radial} for $(31,21)$, \cref{prop:level} for $(29,20)$&\cref{sec:cases-radial}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{An ordinary case}\label{sec:cases-ordinary}

\begin{proposition}\label{prop:2725}
Let $25$ points of $\R^4$ have norms in $[2,2.11525]$ and two more have norms in $[2.115246,2.572730]$, all at mutual distances at least $2$. Then $\sum K_1<24$.
\end{proposition}

\begin{proof}
Suppose $\sum K_1\ge24$. Take class $0$ to be the $25$ inner points, with window $[2,2.11525]$, and class $1$ the two outer points, with window $[2.115246,2.572730]$, and $\sigma=0$. Then, in the notation of \cref{sec:engine-chord},
\[
T=1+2K_1(2.115246)=2.2559653\ldots,\quad A_0=0.164908\ldots,\quad A_1=0.278365\ldots,
\]
and $K_1(2.115246)-K_1(2.572730)<T$, so no window is shortened. By \cref{lem:chord} the directions and marks solve $(\mathcal{S})$ with the caps~\eqref{eq:caps}. The certificate uses the larger caps $(b_{00},b_{01},b_{11})=(0.5,0.528812,0.553)$ in place of $\kappa(a_r,a_s)$, $\bar u=(0.164909,0.278366)$ in place of $\bar u_r$, and
\[
w=\begin{pmatrix}0.174718&0.146679\\0.410867&0.354625\end{pmatrix}
\]
in place of $w_{rs}$, which only enlarges the domains. It has random two-point forms on the labels $0,0',1,1'$, and the three-point forms of \cref{lem:root}(a) for $\alpha=0$ and $\alpha=1$, with $D_\alpha[r,s]$ the entry $(r,s)$ of
\[
D_0=\begin{pmatrix}12&8\\8&4\end{pmatrix},\qquad D_1=\begin{pmatrix}7&7\\7&4\end{pmatrix}.
\]
Its rows are of the types $(0,0)$, $(0,1)$, $(1,1)$, $(0,0,0)$, $(0,0,1)$ and $(0,1,1)$; the sign tests of \cref{sec:certificates} give bounds $L_\tau$ on the domains of \cref{thm:marked}. The certificate has $k_{\max}=24$, with a $4\times4$ matrix $Q_k$ on the labels $0,0',1,1'$ for each $k$, and $38$ matrices $F_{\alpha,r,k}$, the largest of order $23$. Scaled so that $C=1$ (a certificate may be multiplied by any positive number), its bounds are
\[
\begin{gathered}
L_{(0,0)}\le1.2009128,\qquad L_{(0,1)}\le0.1061920,\qquad L_{(1,1)}\le0.0005407,\\
L_{(0,0,0)}\le-2.0016253,\qquad L_{(0,0,1)}\le-0.3014334,\qquad L_{(0,1,1)}\le-0.0046306,
\end{gathered}
\]
so $C+\sum_\tau L_\tau<-4\cdot10^{-5}$. By \cref{thm:marked} the system has no solution, a contradiction.
\end{proof}

The marks are what carry the hypothesis $\sum K_1\ge24$ into the system. Without them only the windows are known, and each cosine is capped by $\kappa(v_r,v_s)$, here $0.5530009\ldots$, $0.6517149\ldots$ and $0.6978367\ldots$ for the classes $(0,0)$, $(0,1)$ and $(1,1)$. That system has solutions: there is a set of $25$ inner and two outer points, with both outer norms equal to $2.5727297$ and $\sum K_1=19.4157456\ldots$, whose directions satisfy these caps (they are in the deposit~\cite{Record}), so no nonnegative form excludes it, at any degree.

For the other pairs of that row the system is the same: the $N$ inner points in $[2,2.11525]$, the $n-N$ outer points in $[2.115246,2.572730]$, and $\sigma=0$. The proof of each is that of \cref{prop:2725}, with the budget $T=N-24+(n-N)K_1(2.115246)$; only the certificates differ. The pair $(28,24)$ is split into six pieces by the least outer norm $f_1$, at $2.16$, $2.19$, $2.22$, $2.235$ and $2.25$. For $f_1$ in a piece $[a,b]$ with $b\le2.25$, class $0$ holds the $24$ inner points and the outer point of norm $f_1$, with window $[2,b]$, and class $1$ the other three outer points, with window $[a,2.572730]$; for $f_1\ge2.25$, class $0$ is the $24$ inner points and class $1$ the four outer points, with window $[2.25,2.572730]$.

\subsection{The case \texorpdfstring{$(27,24)$}{(27,24)}}\label{sec:cases-2724}

The chord of $K_1$ over the outer window $[2.115246,2.572730]$ lies far above $K_1$ in the middle of the window (at $2.3$ it is $0.374\ldots$ against $K_1(2.3)=0.231\ldots$), so the caps allow an outer point of norm near $2.3$ to stand much farther out than it does. Moving that point into the inner class makes all $25$ inner points pay the chord over the longer window. A third class gives the least outer point its own short window.

\needspace{3\baselineskip}
\begin{proposition}\label{prop:2724}
Let $24$ points of $\R^4$ have norms in $[2,2.11525]$ and three more have norms in $[2.115246,2.572730]$, all at mutual distances at least $2$. Then $\sum K_1<24$.
\end{proposition}

\begin{proof}
Let $f_1\le f_2\le f_3$ be the outer norms and suppose $\sum K_1\ge24$. The closed windows
\[
\begin{gathered}
{}[2.115246,2.14],\ [2.14,2.16],\ [2.16,2.18],\ [2.18,2.20],\ [2.20,2.22],\\
{}[2.22,2.24],\ [2.24,2.26],\ [2.26,2.28],\ [2.28,2.30],\ [2.30,2.572730]
\end{gathered}
\]
cover the range of $f_1$; let $[a,b]$ be one containing $f_1$. In each case \cref{lem:chord} gives a system $(\mathcal{S})$ with $\sigma=0$, and \cref{thm:marked}, with the certificate of the piece, shows that it has no solution.

\emph{The first five windows.} Put the point of norm $f_1$ into the inner class: class $0$ holds $25$ points with norms in $[2,b]$, and class $1$ the other two outer points, with norms in $[a,2.572730]$. Then $T=1+2K_1(a)$, and the certificates are of the kind of \cref{prop:2725}.

\emph{The four windows from $2.22$ to $2.30$.} Use three classes: the $24$ inner points, with window $[2,2.11525]$; the point of norm $f_1$, with window $[a,b]$; and the other two outer points, with window $[a,2.572730]$. Then $T=3K_1(a)$. For $a=2.28$, for instance, $(A_0,A_1,A_2)=(0.470091\ldots,0.040692\ldots,1/3)$: the point of norm $f_1$ carries a mark at most $0.040693$, and its caps against the inner points are $\kappa(2,2.28)+w_{01}u_i+w_{10}u_j$ with $\kappa(2,2.28)=0.57$. The certificates have random two-point forms with the labels $0,0',1,1',2,2'$, with three-point forms for the three classes; their rows are of the types of pairs and triples of three classes of sizes $24$, $1$ and $2$.

\emph{The last window.} If $f_1\ge2.30$, take the $24$ inner points as class $0$ and the three outer points, with norms in $[2.30,2.572730]$, as class $1$; then $T=3K_1(2.30)$, and the certificate is of the kind of \cref{prop:2725}.

All ten constants $C+\sum_\tau L_\tau$ are negative.
\end{proof}

\subsection{Marks from fixed steps}\label{sec:cases-steps}

Besides \cref{lem:chord}, two further devices are used: steps $d_r$ fixed in advance, rather than taken from the chords of $K_1$, to reach the system $(\mathcal{S})$ (\cref{lem:steps}), and a \emph{pole}, one further point treated as a class of its own with mark $0$ (\cref{lem:pole}).

\needspace{4\baselineskip}
\begin{lemma}\label{lem:steps}
Let the points of $Y$ be sorted into classes with windows $[a_r,v_r]$ as in \cref{sec:engine-chord}, let $d_r>0$, let $\bar u_r\in[\min\{1,(v_r-a_r)/d_r\},1]$, put $v_r'=\min\{v_r,a_r+d_r\}$, and form $w_{rs}$ as in \cref{sec:engine-chord} with these $d_r$ and with $v_r'$ in place of $v_r$. If $\sum_rn_r\bar u_r\ge1$ and
\[
L=\sum_i\frac{s_i-a_{r_i}}{d_{r_i}}\le1,
\]
then the conclusion of \cref{lem:chord} holds, with $\kappa(v_r',v_s')$ in place of $\kappa(v_r,v_s)$.
\end{lemma}

\begin{proof}
Each number $t_i=(s_i-a_{r_i})/d_{r_i}$ is at least $0$ and at most $(v_{r_i}-a_{r_i})/d_{r_i}$, and it is at most $1$ because these numbers are nonnegative and add up to $L\le1$; so $t_i\in[0,\bar u_{r_i}]$. In particular $s_i\le a_{r_i}+d_{r_i}$, so $s_i\le v'_{r_i}$; and $\min\{1,(v_r'-a_r)/d_r\}\le\bar u_r$. Raise the $t_i$, each to at most $\bar u_{r_i}$, until they add up to $1$, which is possible since $\sum_rn_r\bar u_r\ge1$. The resulting marks satisfy $u_i\ge t_i$, that is $s_i\le a_{r_i}+d_{r_i}u_i$, which is the first inequality of~\eqref{eq:caps}; the bounds on the cosines follow from it as in the proof of \cref{lem:chord}, with the windows $[a_r,v_r']$.
\end{proof}

If a certificate excludes the system for these caps, then $L>1$. A weight $\sum_iw(s_i)$, with $w$ convex and nonincreasing, is then bounded on the part of the box of norms where $L\ge1$ by the following lemma, with $t_i=(s_i-a_{r_i})/d_{r_i}$ and $\omega_i(t)=w(a_{r_i}+d_{r_i}t)$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:finite}
Let $0\le l_i<c_i$ for each $i$ in a finite set, with $\sum_il_i\le1$, and let $\omega_i$ be a nonincreasing function on $[l_i,c_i]$ that is convex on $(l_i,c_i)$ and at each end of $[l_i,c_i]$ at least its limit from inside. Then on the set of $t\in\prod_i[l_i,c_i]$ with $\sum_it_i\ge1$, the sum $\sum_i\omega_i(t_i)$ is at most its largest value at the finitely many points of $\prod_i[l_i,c_i]$ with $\sum_it_i=1$ at which at most one $t_i$ lies in $(l_i,c_i)$.
\end{lemma}

\begin{proof}
As the $\omega_i$ are nonincreasing and $\sum_il_i\le1$, lowering entries until they add up to $1$ does not lower the sum. If two entries $t_i,t_j$ lie inside their intervals, the function $\varepsilon\mapsto\omega_i(t_i+\varepsilon)+\omega_j(t_j-\varepsilon)$ is convex on the open interval of $\varepsilon$ on which both stay inside. So its value at $0$ is at most its limit at one end of that interval, hence at most its value there, where one more entry is at an end of its interval. Each such move leaves one entry fewer inside its interval, so after finitely many moves at most one is inside.
\end{proof}

In the next lemma an excluded system gives a lower bound on the total excess $\sum_i(s_i-2)$ of $N$ points in the presence of one more, the pole.

\needspace{2\baselineskip}
\begin{lemma}\label{lem:pole}
Let $N\ge1$, $2<I\le2.64$ and $2\le R\le2.64$, and let $d,\bar u,a,b>0$ satisfy
\begin{equation}\label{eq:polehyp}
\begin{gathered}
\bar u d\ge\min\{d,I-2\},\qquad N\bar u\ge1,\qquad a\ge\frac d4,\\
d\Bigl(1+\frac{4-R^2}{2z}\Bigr)\le2Rb,\quad\text{where }z=2+\min\{d,I-2\}.
\end{gathered}
\end{equation}
Suppose that there are no unit vectors $x_1,\dots,x_N,x_*$ of $\R^4$ and numbers $0\le u_i\le \bar u$ with $\sum_iu_i=1$ such that
\begin{equation}\label{eq:pole25}
x_{ij}\le\tfrac12+a(u_i+u_j)\quad(i\ne j),\qquad x_{i*}\le R/4+bu_i .
\end{equation}
If $N+1$ points $y_1,\dots,y_N,y_*$ of $\R^4$ at mutual distances at least $2$ have norms $s_i=|y_i|\in[2,I]$ and $|y_*|\in[2,R]$, then $\sum_{i\le N}(s_i-2)>d$.
\end{lemma}

\begin{proof}
Suppose that $\Delta=\sum_i(s_i-2)\le d$, and put $\delta_i=s_i-2$, so that $0\le\delta_i\le\min\{d,I-2\}$. Apply \cref{lem:steps} to $y_1,\dots,y_N$ as one class, with window $[2,I]$, step $d$ and $\min\{\bar u,1\}$ for its $\bar u_r$: the first two conditions of~\eqref{eq:polehyp} give $\min\{\bar u,1\}\ge\min\{1,(I-2)/d\}$ and, as $N\ge1$, $N\min\{\bar u,1\}\ge1$, and $L=\Delta/d\le1$. Since $\kappa(2,2)=\frac12$ and $w_{rs}=d/4$ for this class, it gives numbers $0\le u_i\le\bar u$ with $\sum_iu_i=1$ such that $\delta_i\le du_i$ and, with $x_i=y_i/s_i$, $x_{ij}\le\frac12+\frac d4(u_i+u_j)\le\frac12+a(u_i+u_j)$. Let $x_*=y_*/|y_*|$.
Since $\kappa$ increases in each variable on $[2,2.64]^2$, $x_{i*}\le\kappa(s_i,|y_*|)\le\kappa(s_i,R)$, and
\[
\kappa(s,R)=\frac R4+(s-2)\,\frac{1+(4-R^2)/(2s)}{2R}.
\]
As $R\ge2$, the last factor does not decrease in $s$, and $s_i\le2+\min\{d,I-2\}=z$; so the last condition of~\eqref{eq:polehyp} gives $x_{i*}\le R/4+\delta_i(1+(4-R^2)/(2z))/(2R)\le R/4+b\delta_i/d\le R/4+bu_i$. The vectors $x_i,x_*$ and the numbers $u_i$ solve~\eqref{eq:pole25}, a contradiction.
\end{proof}

In each use below, \cref{thm:marked}, with the $N$ points as one class and $x_*$ as a class of one point with mark $0$, and in some slices with counts from \cref{lem:counts,lem:countsslices}, shows that~\eqref{eq:pole25} has no solution. There $x_{i*}\le R/4+b\bar u<1$, as \cref{lem:counts} requires.

\subsection{Twenty-five points}\label{sec:cases-25}

\begin{lemma}\label{lem:2302}
Let $23$ points of $\R^4$ have norms in $[2,2.11525]$ and two more have norms in $[2.115,2.64]$, all at mutual distances at least $2$. Then
\[
\sum_{i\le23}\frac{s_i-2}{0.12162}+\sum_{i=24,25}\frac{s_i-2.115}{0.159}>1,
\]
and $\sum G<24$.
\end{lemma}

\begin{proof}
Otherwise \cref{lem:steps} applies with the two classes and the steps $0.12162$ and $0.159$, and \cref{thm:marked} with its certificate excludes the resulting system. The bound on $\sum G$ follows by \cref{lem:finite}.
\end{proof}

\Cref{lem:onepole,lem:241} treat $(25,24)$ with a pole at the outer point. For outer norm at least $2.4504$ we found no certificate with the two classes of \cref{sec:cases-ordinary}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:onepole}
Let $24$ points of $\R^4$ have norms $s_1,\dots,s_{24}\in[2,2.11525]$ and one more have norm $p\in[2.115246,2.64]$, all at mutual distances at least $2$. Put $\bar\delta=0.11525$ and $\mathcal L(\delta)=1-K_1(2+\delta)$.
\begin{enumerate}
\item If $p$ lies in the slice $[\underline R,R]$ of \cref{tab:241}, with the number $d$ listed there, then
\[
\sum_{i\le24}\mathcal L(s_i-2)\ge j\mathcal L(\bar\delta)+\mathcal L(d-j\bar\delta),\qquad j=\lfloor d/\bar\delta\rfloor.
\]
\item $\sum_{i\le24}\mathcal L(s_i-2)>\mathcal L(S_*)>0.065$, with $S_*$ as in \cref{lem:stabpole}.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{lem:K1}, $\mathcal L$ is concave and increasing on $[0,\bar\delta]$ with $\mathcal L(0)=0$, and each $s_i-2$ lies in $[0,\bar\delta]$. Put $\Delta=\sum_{i\le24}(s_i-2)$. If $\Delta>d$ for a number $d>0$, then \cref{lem:finite}, with $t_i=(s_i-2)/d$, $\omega_i(t)=K_1(2+dt)$, $l_i=0$ and $c_i=\bar\delta/d$, gives $\sum_{i\le24}\mathcal L(s_i-2)\ge j\mathcal L(\bar\delta)+\mathcal L(d-j\bar\delta)$ with $j=\lfloor d/\bar\delta\rfloor$.

(a) As after \cref{lem:pole}, the certificate of the slice excludes~\eqref{eq:pole25} with $N=24$ and the parameters $(R,d,\bar u,a,b)$ of the slice; they satisfy~\eqref{eq:polehyp} with $I=2.11525$, so \cref{lem:pole} gives $\Delta>d$. The certificates of the slices from $R=2.385$ on use counts of \cref{lem:counts}(b) and, for $R>2.420$, also of \cref{lem:countsslices}(b), with $\alpha_0=a$, the pole cosines being at most $R/4+b<1$.

(b) By \cref{lem:stabpole}, $\Delta>S_*$. Take $d$ with $S_*<d<\min\{\Delta,\bar\delta\}$; then $j=0$, and $\sum_{i\le24}\mathcal L(s_i-2)\ge\mathcal L(d)>\mathcal L(S_*)$, as $\mathcal L$ increases strictly on $[0,\bar\delta]$.
\end{proof}

\begin{remark}\label{rem:K1thresholds}
With $G$ in place of $K_1$, the bound used in the last step of the case $(26,24)$ (\cref{sec:cases-remaining}) does not suffice: the lower bound of \cref{lem:onepole}(b) for the losses of the $24$ inner points becomes $0.0554\ldots$, while two points of norm $2.493552$ weigh $0.1047\ldots$.
\end{remark}

\begin{lemma}\label{lem:241}
Let $24$ points of $\R^4$ have norms in $[2,2.11525]$ and one more have norm $p\in[2.115246,2.64]$, all at mutual distances at least $2$. Then $\sum_{i\le24}(1-K_1(s_i))>K_1(p)$.
\end{lemma}

\begin{proof}
If $p\le2.493552$, let $[\underline R,R]$ be a slice of \cref{tab:241} containing $p$. By \cref{lem:onepole}(a) the sum is at least $j\mathcal L(\bar\delta)+\mathcal L(d-j\bar\delta)$, and in each of the $39$ slices this exceeds $K_1(\underline R)$, which is at least $K_1(p)$. If $p>2.493552$, \cref{lem:onepole}(b) bounds the sum below by $0.065$, which exceeds $K_1(2.493552)=0.03248\ldots$, hence $K_1(p)$.
\end{proof}

\needspace{3\baselineskip}
\begin{proposition}\label{prop:25}
Let $|Y|=25$. Then $\sum K_1<24$.
\end{proposition}

\begin{proof}
Put $\theta=1-0.53\cdot0.115=18781/20000$. Since $P(\delta)\le G(1-0.53\delta)$ for the polynomial $P$ of \cref{lem:K1}, we have $K_1\le \theta G$ on $[2.115,2.64]$, and $\theta G(2.115)<0.632$. If $s_{23}\ge2.115$, then $\sum K_1\le22+3\cdot0.632<24$. If $s_{23}<2.115\le s_{24}$, then $\sum K_1\le\sum G<24$ by \cref{lem:2302}. If $s_{24}<2.115$ and $s_{25}\ge2.115246$, \cref{lem:241} gives $\sum K_1<24$.

It remains to treat $s_{25}\le2.11525$. Put $\mu=s_{25}-2$ and $\Delta=\sum_{i<25}(s_i-2)$. We use two exclusions. For each of the rows
\[
\begin{array}{lllllll}
&I&R&d&\bar u&a&b\\
\text{(i)}&2.060&2.060&384/1525&0.238282&0.062951&0.057504\\
\text{(ii)}&2.11525&2.135&0.236416&0.487494&0.059104&0.048061
\end{array}
\]
the certificate of the row excludes~\eqref{eq:pole25} with $N=24$ and the parameters of the row, as after \cref{lem:pole}. The rows satisfy~\eqref{eq:polehyp} with their own $I$, so by \cref{lem:pole}, if $s_{24}\le I$ and $s_{25}\le R$, then $\Delta>d$.

On $[0,0.11525]$, $P>0$, so the $\mathcal L$ of \cref{lem:onepole} is $\mathcal L(\delta)=1-P(\delta)$ there, and it is increasing and concave with $\mathcal L(0)=0$, by the signs of the Bernstein coefficients of $P'$ and $P''$. By~(ii), $\Delta>0.236416$.
\begin{itemize}
\item If $\mu\le0.042$, the half-norms are at most $1.021$, so $\sum K_1\le\sum G<24$ by \cref{prop:mixed}(a).
\item If $0.042\le \mu\le0.060$, (i) gives $\Delta>384/1525$, and by concavity $\mathcal L(\delta)\ge\delta \mathcal L(0.060)/0.060$ for $\delta\le0.060$, so $\sum \mathcal L(s_i-2)>\mathcal L(0.042)+\frac{384}{1525}\cdot\frac{\mathcal L(0.060)}{0.060}>1$.
\item If $0.060\le \mu\le0.11525$, (ii) and concavity give $\sum \mathcal L(s_i-2)>(\mu+0.236416)\mathcal L(\mu)/\mu$, which is at least its value at $\mu=0.060$, and that exceeds $1$.
\end{itemize}
The comparison in the third case holds because, in degree $8$ on $[0.060,0.11525]$, the polynomial
\[
(\mu+0.236416)\,\mathcal L(\mu)-\frac{0.296416}{0.060}\,\mu\,\mathcal L(0.060)
\]
has a vanishing first Bernstein coefficient and positive others. Since $\sum K_1=25-\sum \mathcal L(s_i-2)$, the bound follows.
\end{proof}

\subsection{Removing an outer point, and the case \texorpdfstring{$(26,24)$}{(26,24)}}\label{sec:cases-remaining}

The other pairs of \cref{tab:cases} are proved in \cref{app:remaining}. Several of them are closed by ladders (\cref{lem:ladders}), which pass from $m-1$ to $m$ outer points by the following lemma. For $(28,21)$ to $(30,21)$, $(28,22)$ to $(31,22)$ and $(28,23)$ to $(30,23)$ we found no certificate with the two classes of \cref{sec:cases-ordinary} over the whole outer window.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:removal}
Let $m\ge1$, $\eta_{m-1},\eta_m>0$ and $R\le2.572730$. Suppose that every set of $N$ inner and $m-1$ outer points has $\sum K_1<24-\eta_{m-1}$, that every set of $N$ inner and $m$ outer points with all outer norms at most $R$ has $\sum K_1<24-\eta_m$, and that $K_1(R)\le\eta_{m-1}-\eta_m$. Then every set of $N$ inner and $m$ outer points has $\sum K_1<24-\eta_m$.
\end{lemma}

\begin{proof}
If the largest outer norm exceeds $R$, omit that point, apply the first bound to the rest, and add back at most $K_1(R)$, since $K_1$ decreases.
\end{proof}

For fixed $N$, bounds $\sum K_1<24-\eta_m$ for $N$ inner and $m$ outer points, one for each $m$ in a range and each obtained from the one before by \cref{lem:removal} with $R=R_m$, form the \emph{ladder} of $N$ (\cref{tab:ladders}); the certificate of each step may then assume that all outer norms are at most $R_m$.

The case $(26,24)$ has the least room. Let its two outer points have norms $p\le q$. If $p>2.493552$, the stability theorem closes the case: $K_1(p)+K_1(q)\le2K_1(2.493552)=0.0649655\ldots<0.065$, while \cref{lem:onepole}(b), applied to the inner points and the outer point of norm $p$, gives $\sum_{i\le24}(1-K_1(s_i))>0.065$; so $\sum K_1<24$. If $p\le2.493552$, the two outer norms vary independently, and the case is cut into slices of $q$ and, where needed, of $p$ (\cref{fig:2624}), each closed by a certificate of \cref{thm:marked}; where $(p,q)$ lies in no slice, the slices of \cref{lem:onepole}(a) close it (\cref{sec:cases-2624}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=12cm,y=12cm,font=\footnotesize]
\begin{scope}[shift={(-2.1,-2.1)}]
\foreach \qa/\qb/\pa in {2.115246/2.25/2.115246,2.25/2.275/2.115246,2.275/2.30/2.115246,2.30/2.31/2.115246,2.31/2.318/2.115246,2.318/2.33/2.115246,2.33/2.355/2.115246,2.355/2.385/2.115246,2.385/2.400/2.115246,2.400/2.420/2.115246,2.420/2.430/2.250,2.430/2.440/2.350,2.440/2.445/2.370}
  \filldraw[fill=linkblue!15,draw=linkblue,line width=0.3pt] (\pa,\qa) -- (\qa,\qa) -- (\qb,\qb) -- (\pa,\qb) -- cycle;
\fill[black!20] (2.493552,2.493552) -- (2.493552,2.572730) -- (2.572730,2.572730) -- cycle;
\draw (2.115246,2.115246) -- (2.115246,2.572730) -- (2.572730,2.572730) -- cycle;
\draw[->] (2.115246,2.115246) -- (2.62,2.115246) node[right] {$p$};
\draw[->] (2.115246,2.115246) -- (2.115246,2.62) node[above] {$q$};
\foreach \t in {2.25,2.37,2.493552} \draw (\t,2.115246) -- (\t,2.107) node[below] {$\t$};
\draw (2.572730,2.115246) -- (2.572730,2.107) node[below] {$\zeta$};
\foreach \t in {2.25,2.42} \draw (2.115246,\t) -- (2.107,\t) node[left] {$\t$};
\draw (2.115246,2.572730) -- (2.107,2.572730) node[left] {$\zeta$};
\node[below left] at (2.115246,2.115246) {$2.115246$};
\end{scope}
\end{tikzpicture}
\caption{The case $(26,24)$ in the plane of the two outer norms $p\le q$. The shaded strips are the slices of \cref{tab:2624}. The rest of the triangle with $p\le2.493552$ is closed by the slices of \cref{lem:onepole}(a), and the grey corner $p>2.493552$ by \cref{lem:onepole}(b).}\label{fig:2624}
\end{figure}

\needspace{3\baselineskip}
\subsection{Proof of \texorpdfstring{\cref{thm:count}}{Theorem 1.4}}\label{sec:cases-proof}

\begin{theorem}\label{thm:cases}
Let $(n,N)$ be one of the $51$ pairs of \cref{thm:table}, and let $Y$ be a set of $n$ points of $\R^4$ with norms in $[2,\zeta)$ and mutual distances at least $2$, of which $N$ are inner. Then $\sum_{y\in Y}K_1(|y|)<24$.
\end{theorem}

\begin{proof}
\Cref{tab:cases} names, for each pair, where the bound is proved. The pairs with $25$ points are \cref{prop:25}; $(27,25)$ is \cref{prop:2725}, and the other pairs of the second row of \cref{tab:cases} are proved in the same way, in \cref{sec:cases-ordinary}; $(27,24)$ is \cref{prop:2724}; and the remaining pairs are proved in \cref{app:remaining}.
\end{proof}

\emph{Proof of \cref{thm:count}.} Let $Y$ be as in \cref{thm:count}, and $Y'$ the set of its points of norm less than $\zeta$; the others have weight $0$. If $|Y'|\le24$, then $\sum K_1\le|Y'|\le24$, with equality only if $|Y'|=24$ and every point of $Y'$ has $K_1=1$, that is norm $2$, by \cref{lem:K1}. Suppose $|Y'|\ge25$ and $\sum K_1\ge24$. If $|Y'|\ge33$, the bound of \cref{prop:33} contradicts this. Otherwise \cref{thm:table} puts $Y'$ in one of the $51$ pairs, and \cref{thm:cases} gives $\sum K_1<24$, a contradiction. The $24$ shortest nonzero vectors of $\sqrt2D_4$ have norm $2$ and the other nonzero vectors norm at least $2\sqrt2>\zeta$, so they attain the bound. \qed

This completes the proof of \cref{thm:main} begun in \cref{sec:density-proof}.

\section{Uniqueness}\label{sec:uniqueness}

Let $R_0$ be the set of the $24$ vectors of norm $2$ of $\sqrt2D_4$; since $R_0$ is preserved by a reflection, every orthogonal image of $R_0$ is a rotated copy of it. Any $24$ vectors of norm $2$ in $\R^4$ at mutual distances at least $2$ form a rotated copy of $R_0$: halved, they are $24$ unit vectors with pairwise inner products at most $\frac12$, so by the case $\varepsilon=0$ of \cref{prop:near24} they are a rotated copy of $u_1,\dots,u_{24}$, and $2u_1,\dots,2u_{24}$ is an orthogonal image of $R_0$.

\subsection{Proofs of \texorpdfstring{\cref{cor:contacts}}{Corollary 1.3} and \texorpdfstring{\cref{thm:unique}}{Theorem 1.2}}\label{sec:uniqueness-proofs}

\begin{proof}[Proof of \cref{cor:contacts}]
Let $X$ be the set of centers, and for $x\in X$ let $R_x=\{y-x:y\in X,\ |y-x|=2\}$. It has $24$ vectors of norm $2$ at mutual distances at least $2$, so it is a rotated copy of $R_0$. Let $\Lambda_x$ be the lattice it generates, a rotated copy of $\sqrt2D_4$, of covolume $8$, whose vectors of norm $2$ are exactly those of $R_x$.

Let $y=x+r$ with $r\in R_x$. Then $-r\in R_y$. If $r'\in R_x$ and $\langle r,r'\rangle=2$, then $x+r'\in X$ and $|(x+r')-y|^2=|r'-r|^2=4$, so $r'-r\in R_y$; and $r'\mapsto r'-r$ maps the $8$ vectors of $R_x$ at angle $\pi/3$ to $r$ onto the $8$ vectors of $R_x$ at angle $\pi/3$ to $-r$. So $R_y$ contains $-r$ and the $8$ vectors of $R_x$ at angle $\pi/3$ to it. In $D_4$ a root and its $8$ neighbors at angle $\pi/3$ generate the lattice: for the root $e_1+e_2$, the vectors $(e_1+e_3)-(e_2+e_3)$, $(e_1+e_2)-(e_1+e_3)$, $(e_1+e_3)-(e_1+e_4)$ and $(e_1+e_3)-(e_1-e_4)$ are the basis $e_1-e_2$, $e_2-e_3$, $e_3-e_4$, $e_3+e_4$. Hence $\Lambda_x\subseteq \Lambda_y$. Both have covolume $8$, so $\Lambda_y=\Lambda_x$, and $R_y=R_x$, both being the vectors of norm $2$ of this lattice.

Fix $C\in X$ and put $\Lambda=\Lambda_C$. By the last paragraph and induction on the length of a sum of vectors of $R_C$, every $C+\ell$ with $\ell\in \Lambda$ lies in $X$. Every point of $\R^4$ is within distance $1$ of $D_4$: round each coordinate to a nearest integer, and if the sum is odd, move a coordinate with the largest rounding error $a\le1/2$ to its other neighbor; the squared distance is at most $3a^2+(1-a)^2\le1$. So every point of $\R^4$ is within $\sqrt2<2$ of $C+\Lambda$, and a center $z\in X$ lies at distance less than $2$ from some center $C+\ell$, hence equals it. Thus $X=C+\Lambda$.
\end{proof}

\begin{proof}[Proof of \cref{thm:unique}]
Let $X$ be periodic, with $m$ centers in a fundamental domain of volume $V$ and density $\pi^2/16$; then $V=8m$. By~\eqref{eq:volume}, $\sum_x\bigl(24-W_X(x)\bigr)\le0$, and each term is nonnegative by \cref{thm:count}, so $W_X(x)=24$ at every center. By the equality case of \cref{thm:count}, applied to the vectors $y-x$, every ball touches exactly $24$ others, and \cref{cor:contacts} gives $X=C+S\sqrt2D_4$.
\end{proof}

\subsection{Near equality}\label{sec:uniqueness-near}

\begin{corollary}\label{cor:near}
There is a $t_0>0$ with the following property. Let $x$ be a center of a packing $X$ of unit balls in $\R^4$, and put $\delta_x=24-W_X(x)$. If $\delta_x<t_0$, then exactly $24$ centers $y_1,\dots,y_{24}$ of $X\setminus\{x\}$ lie at distance at most $\zeta$ from $x$, and, for a rotation $Q$ and a numbering of them,
\[
\Bigl(\sum_{i=1}^{24}|y_i-x-2Qu_i|^2\Bigr)^{1/2}\le4\delta_x,
\]
with $u_1,\dots,u_{24}$ as in \cref{sec:stability-codes}. If $X$ is periodic, with $m$ centers in a fundamental domain of volume $V$, then for $0<t<t_0$ all but at most $2400(V-8m)/(379t)$ of these $m$ centers have this property with error less than $4t$.
\end{corollary}

\begin{proof}
Translate $x$ to the origin, and let $Y$ be the set of the other centers $y$ with $|y|\le\zeta$; as $K_1$ vanishes on $[\zeta,\infty)$, $W_X(x)=\sum_{y\in Y}K_1(|y|)$. The open unit balls about the points of $Y$ are disjoint, miss the unit ball about the origin and lie in the ball of radius $\zeta+1$, so $|Y|\le161$. For each $n$, the lists of $n$ points with norms in $[2,\zeta]$ at mutual distances at least $2$ form a compact set, on which the sum of the weights is continuous. If there were centers with $|Y|\ne24$ and $\delta_x$ arbitrarily small, then for some $n\ne24$ a limit would give $n$ such points with weights adding up to $24$. As $K_1\le1$, $n>24$; by the case of equality in \cref{thm:count}, $24$ of the points have norm $2$ and the others norm $\zeta<2.64$, and \cref{lem:stabpole}, applied to the $24$ and one other, excludes this. So there is $t_1>0$ such that $|Y|=24$ whenever $\delta_x<t_1$.

Let $t_0=\min\{t_1,0.02175\}$ and $\delta_x<t_0$; write the points of $Y$ as $y_i=s_iw_i$ with $|w_i|=1$, and put $S=\sum_i(s_i-2)$. Then $\delta_x=\sum_i(1-K_1(s_i))$, with nonnegative terms, so each $1-K_1(s_i)\le\delta_x$. The loss $1-K_1$ is concave and nondecreasing (\cref{lem:K1}), vanishes at $2$, and is $0.05439\ldots>\frac{29}8\cdot0.015$ at $2.015$. Hence every $s_i<2.015$, the loss is at least $\frac{29}8(s_i-2)$ at each $s_i$, and $\delta_x\ge\frac{29}8S$, so that $S/4<3/2000$. By~\eqref{eq:kappa} and the identity in the proof of \cref{lem:stabpole}, $\langle w_i,w_j\rangle\le\frac12+S/4$ for $i\ne j$, and \cref{prop:near24} with $\varepsilon=S/4$ gives a rotation $Q$ and, after renumbering, $(\sum_i|w_i-Qu_i|^2)^{1/2}\le27S/4$. As $|y_i-2Qu_i|\le(s_i-2)+2|w_i-Qu_i|$ and $(\sum_i(s_i-2)^2)^{1/2}\le S$,
\[
\Bigl(\sum_i|y_i-2Qu_i|^2\Bigr)^{1/2}\le S+\frac{27}2S=\frac{29}2S\le4\delta_x.
\]
If $X$ is periodic, \eqref{eq:volume} gives $\sum_x\delta_x\le2400(V-8m)/379$ over the $m$ centers of a fundamental domain, and each $\delta_x\ge0$ by \cref{thm:count}; so at most $2400(V-8m)/(379t)$ of them have $\delta_x\ge t$.
\end{proof}

In dimensions $8$ and $24$, B\"or\"oczky, Radchenko and Ramos~\cite{BRR24} show that a periodic packing of density close to the optimum is close to a congruent copy of $E_8$ or of the Leech lattice in large windows about most points of space.

\subsection{Stationary random packings}\label{sec:uniqueness-stationary}

This subsection carries \cref{thm:unique} over to stationary random packings, and shows that in one whose density is close to $\pi^2/16$ a typical ball has weighted count close to $24$ on average. Write $c=379/2400$.

A stationary random packing is a stationary point process $\Phi$ on $\R^4$ that is almost surely a packing set. Its intensity is $\lambda=\mathbb{E}\,|\Phi\cap[0,1)^4|$, finite since at most $162/\pi^2<17$ centers lie in a unit cube, their unit balls being disjoint and lying in a cube of side $3$. If $\lambda>0$, the refined Campbell theorem~\cite[Theorem~9.1]{LP17} gives a probability measure $P^0$, the Palm distribution, with
\begin{equation}\label{eq:campbell}
\mathbb{E}\sum_{p\in\Phi\cap B}g(\Phi-p)=\lambda\,\vol(B)\,\mathbb{E}^0[g]
\end{equation}
for bounded Borel sets $B$ and measurable $g\ge0$ on locally finite sets. Taking for $g$ the indicator of the sets that are not packing sets containing $0$ makes the left side vanish, so $P^0$ is concentrated on packing sets containing $0$; write $W_0$ for the weighted count of $0$. By \cref{thm:count}, $0\le W_0\le24$ almost surely under $P^0$.

\needspace{3\baselineskip}
\begin{theorem}\label{thm:stationary}
Let $\Phi$ be a stationary random packing in $\R^4$ with intensity $\lambda>0$. Then:
\begin{enumerate}
\item $\lambda\bigl(8+\frac{379}{2400}\mathbb{E}^0[24-W_0]\bigr)\le P(\operatorname{dist}(0,\Phi)\le\sqrt2)\le P(\Phi\ne\emptyset)\le1$;
\item $\lambda\le1/8$, and $\mathbb{E}^0[24-W_0]\le\frac{2400}{379}(1/\lambda-8)$, where $24-W_0\ge0$ almost surely under $P^0$;
\item if $\lambda=1/8$, then almost surely $\Phi$ is a rotated translate of $\sqrt2D_4$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $Q=[0,L)^4$, $Y=\Phi\cap Q$ and $U_\Phi=\bigcup_{p\in\Phi}B(p,\sqrt2)$. By \cref{cor:union}, and as $W_Y\le W_\Phi$ on $Y$ since $K_1\ge0$,
\[
\vol\bigl(U_\Phi\cap[-\sqrt2,L+\sqrt2)^4\bigr)\ge\vol\bigcup_{p\in Y}B(p,\sqrt2)\ge\sum_{p\in\Phi\cap Q}\bigl(8+c\,(24-W_\Phi(p))\bigr),
\]
the last two terms being $0$ if $Y$ is empty. Taking expectations, with stationarity on the left and~\eqref{eq:campbell} on the right,
\[
(L+2\sqrt2)^4\,P(0\in U_\Phi)\ge\lambda L^4\bigl(8+c\,\mathbb{E}^0[24-W_0]\bigr),
\]
and letting $L\to\infty$ gives $\lambda\bigl(8+c\,\mathbb{E}^0[24-W_0]\bigr)\le P(0\in U_\Phi)\le P(\operatorname{dist}(0,\Phi)\le\sqrt2)\le {P(\Phi\ne\emptyset)}\le1$. This is (a), and it gives (b). If $\lambda=1/8$, then $P(\Phi\ne\emptyset)=1$ and $\mathbb{E}^0[24-W_0]=0$, so $P^0(W_0\ne24)=0$, and~\eqref{eq:campbell} with $B=[-n,n)^4$ and $g=\mathbf 1\{W_0\ne24\}$ shows that almost surely every center of $\Phi$ has weighted count $24$. By the equality case of \cref{thm:count}, every ball then touches exactly $24$ others. By \cref{cor:contacts}, the rotated translates of $\sqrt2D_4$ are exactly the nonempty packing sets in which every center has exactly $24$ others at distance $2$, a measurable set, and $\Phi$ lies in it almost surely. This gives (c).
\end{proof}

The bound $\lambda\le1/8$ is attained: $U+\sqrt2D_4$, with $U$ uniform on a fundamental domain, is a stationary random packing of intensity $1/8$, since the Voronoi cells of $\sqrt2D_4$ have volume~$8$.

\section{The certificates and how to check them}\label{sec:certificates}

The table below lists, in the order of the paper, each statement whose proof rests on a computation, with what is computed and where the check is described; evaluations of explicit functions at given points are not listed.
\begingroup\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.16\textwidth}}
\toprule
statement&computed&described in\\
\midrule
\endhead
\Cref{lem:K1}&signs of $P'$ and $P''$ by Bernstein coefficients, and of $P$ at two points&its proof\\
\Cref{thm:flags}, through \eqref{eq:s4}--\eqref{eq:s7}&signs of polynomials by Bernstein coefficients on subdivided boxes, with the bound of \cref{lem:Pw} on the weight&\cref{app:signs}\\
\Cref{lem:cap}&a tree of sign tests, and three facts on $g_M$ by Bernstein coefficients&\cref{app:reduction-proofs}\\
\Cref{lem:contract}&signs of a polynomial in two variables by Bernstein coefficients&\cref{app:reduction-proofs}\\
\Cref{prop:near}&five certificates of \cref{lem:radialcap}&its proof\\
\Cref{lem:K1floors}&signs by Bernstein coefficients of degree~$6$ on five intervals&its proof\\
\Cref{prop:mixed,prop:33}&certificates of \cref{lem:radialcap}, with three-point forms for \cref{prop:mixed}&\cref{app:reduction-proofs}\\
\Cref{prop:capture}&$51$ quadratic identities, and certificates at the second level of a moment relaxation&\cref{sec:stability-certificates}\\
\Cref{lem:hexagon}&the spectrum of an integer matrix of order~$96$&its proof\\
\Cref{thm:bridge}&six lower bounds on $\mathcal F$; the search of \cref{lem:c26}&\cref{sec:stability-bridge}\\
\Cref{lem:fmax}&the sign of a polynomial of degree~$9$ by Bernstein coefficients&its proof\\
\Cref{prop:slices}&three certificates of level two&\cref{sec:stability-certificates}\\
\Cref{prop:2725,prop:2724}, \cref{lem:2302,lem:onepole}, \cref{prop:25}, \cref{lem:ladders}, and the other pairs closed by M in \cref{tab:cases}&certificates of \cref{thm:marked}, some with the further terms of \cref{app:further}&\cref{sec:cases,app:remaining}\\
\Cref{lem:2302,lem:241}, and the pairs $(26,24)$, $(27,20)$ and $(n,22)$&maxima of sums of weights over the vertices of polytopes (\cref{lem:finite}), and comparisons over the slices of \cref{tab:241}&their proofs, \cref{app:remaining}\\
\Cref{prop:25}&the sign of a polynomial of degree~$8$ by Bernstein coefficients&its proof\\
\Cref{lem:ladders}(c)&an enumeration of the vertices of polytopes&its proof\\
the pairs $(31,21)$ and $(29,20)$&certificates of \cref{thm:radial,prop:level}, and the signs of $\Gamma$ by Bernstein coefficients&\cref{sec:cases-radial}\\
\bottomrule
\end{longtable}
\addtocounter{table}{-1}
\endgroup
\noindent Everything else is proved in the text, from standard facts and these results of others: the positivity of the three-point kernels of Bachoc and Vallentin~\cite[Theorem~3.2]{BV08} and of the zonal matrices of~\cite[\S2.4 and Proposition~2.3]{dLLdMK24}, two values of the Tammes problem~\cite{SvdW51}, and, for \cref{thm:stationary}, the refined Campbell theorem~\cite[Theorem~9.1]{LP17}.

A certificate of \cref{thm:marked} is checked by showing three things.
\begin{enumerate}
\item The hypotheses of the lemma that gives its system hold, with caps at least the lemma's. Larger caps only admit more solutions, so a configuration that the certificate has to exclude solves its system.
\item The hypotheses of the lemmas behind its further terms hold, and each matrix is symmetric and positive semidefinite, which is read off the signs of the coefficients of its characteristic polynomial. Then every term of $\Upsilon$ is nonnegative on every solution.
\item The identity~\eqref{eq:rows} holds, each row satisfies $R_\tau\le L_\tau$ on its domain $\mathcal D_\tau$, and ${C+\sum_\tau L_\tau<0}$. By \cref{thm:marked}(b) the system then has no solution.
\end{enumerate}
Most of the work is in the bounds on the rows. At fixed cosines the marks that the caps allow form a polytope, or finitely many where lower bounds on the marks cut the domain. By \cref{lem:vertices}, a row affine in the marks, or quadratic in them as in parts~(b) and~(c) of that lemma, is largest on each polytope on an explicit finite list of vertices and segments. So its bound on $\mathcal D_\tau$ follows from bounds on finitely many families of points, and each of these comes down to finitely many sign tests of polynomials on boxes and simplices, by their Bernstein coefficients (\cref{app:checking}). The certificates of \cref{thm:radial,prop:level} and of \cref{lem:radialcap} are checked in the same way: the matrices, each row on its domain, and the other hypotheses and bounds of the statement or its proof.

The certificates of \cref{thm:marked} were found with a primal--dual interior-point method of our own, in double precision. All the certificates are checked in exact arithmetic, the eigenvalues in the proof of \cref{lem:c26} by isolating, in intervals with rational ends, the roots of the characteristic polynomial of twice the rounded Gram matrix, an integer matrix. The deposit~\cite{Record} holds the certificates with the programs that check them.

\Cref{thm:main,thm:unique,thm:count} and \cref{cor:contacts,cor:union} are also proved in Lean~4 with Mathlib, assuming the statements that the programs verify from the certificates and the two values of the Tammes problem that \cref{sec:engine-counts} takes from~\cite{SvdW51}; the files are in the deposit~\cite{Record}.

\appendix

\section{Inequalities for \texorpdfstring{\cref{sec:density}}{Section 2}}\label{app:signs}

Here we prove~\eqref{eq:s4}--\eqref{eq:s7}. Throughout, $0\le a\le b\le c\le d\le1$ and $a<1$, and we write
\[
B=1-a,\qquad T_3=L_3(b),\qquad T_4=L_4(c),\qquad T_5=L_5(d),
\]
and $z=T_3(1-u^2)+T_4(u^2-v^2)+T_5v^2$, with $(u,v)$ distributed by $\mathbb{E}$. We put $\nu=42$.

\subsection{Series}\label{app:series}

Since $s_2=2-T_3$, $s_3=2-T_4$ and $s_4=2-T_5$, the lengths of a flag are $h^2=2-B$, $f_2^2=B-T_3$, $f_3^2=T_3-T_4$ and $f_4^2=T_4-T_5$, so that $t^2=B-z$. The maps $L_3$, $L_4$, $L_5$ are decreasing, and $L_4(\chi)<L_3(\chi)$, $L_5(\chi)<L_4(\chi)$ for $\chi<1$; hence $0\le T_5\le T_4\le T_3$, and $T_3\le L_3(a)=2B/(2+B)$. As $z$ is a convex combination of $T_3$, $T_4$ and $T_5$,
\begin{equation}\label{eq:zrange}
0\le z\le T_3\le\frac{2B}{2+B}<B,\qquad T_3\le\frac23 .
\end{equation}
In~\eqref{eq:F}, $h^2+\lambda^2t^2=2-B(1-\lambda^2)-\lambda^2z$, and $B(1-\lambda^2)+\lambda^2z\le B\le1$. Expanding the inverse square about $2$, and $t^{-3}=B^{-3/2}(1-z/B)^{-3/2}$ by the binomial series, gives the absolutely convergent expansion
\begin{equation}\label{eq:Fseries}
F=1-\sum_{i,j\ge0}\alpha_{ij}B^i\,\mathbb{E}z^j+\frac{w(h)}{h\,B^{3/2}}\sum_{j\ge0}Z_jB^{-j}\,\mathbb{E}z^j,
\end{equation}
where
\[
\alpha_{ij}=\frac{3A}{2\pi^2}\,(i+j+1)\binom{i+j}{i}2^{-i-j}\int_0^1\lambda^{2+2j}(1-\lambda^2)^i\,d\lambda,\qquad Z_j=\frac{A-8}{8\pi}\,\frac{(2j+1)\binom{2j}{j}}{4^j}.
\]
The integral is $1/(2j+3)$ for $i=0$, and the ratio of its values at $i$ and $i-1$ is $2i/(2i+2j+3)$, by parts. At $a=0$ we have $B=h=1$ and $w(1)=1$, so
\begin{equation}\label{eq:F0series}
F(0,b,c,d)=1+\sum_{j\ge0}q_j\,\mathbb{E}z^j,\qquad q_j=Z_j-\sum_{i\ge0}\alpha_{ij}.
\end{equation}

\begin{lemma}\label{lem:qj}
For $j\le\nu$ put $q_j^+=Z_j-\sum_{i\le\nu-j}\alpha_{ij}$ and $q_j^-=q_j^+-(\nu+3)2^{-\nu}$. Then $q_j^-\le q_j\le q_j^+$ for $j\le\nu$, and $0\le q_j\le Z_j\le(j+1)/6$ for $j>\nu$.
\end{lemma}

\begin{proof}
All $\alpha_{ij}$ are nonnegative, which gives $q_j\le q_j^+$. By the binomial formula under the integral, $\sum_{i+j=n}\alpha_{ij}=(A/2\pi^2)(n+1)2^{-n}$, so the terms omitted from $q_j^+$ sum to at most $(A/2\pi^2)\sum_{n>\nu}(n+1)2^{-n}=(A/2\pi^2)(\nu+3)2^{-\nu}$, and $A<2\pi^2$. Next, $Z_0=(A-8)/(8\pi)<1/6$ and $Z_{j+1}/Z_j=(2j+3)/(2j+2)\le(j+2)/(j+1)$, so $Z_j\le(j+1)/6$. Summing over $i$ with $\sum_i(i+j+1)\binom{i+j}{i}x^i=(j+1)(1-x)^{-j-2}$,
\[
\sum_i\alpha_{ij}=\frac{6A(j+1)}{\pi^2}\int_0^1\frac{\lambda^{2+2j}\,d\lambda}{(1+\lambda^2)^{j+2}}\le\frac{2A(j+1)}{\pi^2}\,2^{-j},
\]
using $\lambda^2/(1+\lambda^2)\le1/2$ for $j$ of the factors and $(1+\lambda^2)^{-2}\le1$. The right side is below $Z_0\le Z_j$ for $j=43$ and decreases in $j$.
\end{proof}

We also use the two constants
\[
\varepsilon_1=\frac{(\nu+1)(\nu+2)(2/3)^{\nu+1}}{6\bigl(1-\frac23\cdot\frac{\nu+3}{\nu+1}\bigr)},\qquad
\varepsilon_2=\frac{4(\nu+2)(2/3)^{\nu+1}}{6\bigl(1-\frac23\cdot\frac{\nu+3}{\nu+2}\bigr)},
\]
which bound $\sum_{j>\nu}j(j+1)(2/3)^j/6$ and $4\sum_{j>\nu}(j+1)(2/3)^j/6$, since the ratios of successive terms of these sums are at most $\frac23(\nu+3)/(\nu+1)$ and $\frac23(\nu+3)/(\nu+2)$.

\subsection{A polynomial bound for the weight}\label{app:weight}

Let $P_w=\mathcal{B}_{\mathbf m}$, as a function of $a$, be the polynomial of degree $15$ with the coefficient vector
\[
\begin{aligned}
\mathbf m=(&1000000,\,954024,\,911474,\,902793,\,584468,\,1520818,\,723031,\,-6547590,\\
&31214065,\,-77538076,\,144779104,\,-206270905,\,230724510,\\
&-205849328,\,128801311,\,-59777808).
\end{aligned}
\]
It stands in for $w$ in the series of \cref{app:s45}; its coefficients were fitted numerically, and only the bounds of \cref{lem:Pw} are used.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:Pw}
For $0\le a\le1$ we have $w\bigl(\sqrt{1+a}\bigr)\ge\sqrt{1+a}\,(1-a)^{7/2}P_w(a)$. Moreover $P_w(0)=1$, and $P_w(a)\ge1-a$ for $0\le a\le1/4$.
\end{lemma}

\begin{proof}
$P_w(0)=10^{-6}m_0=1$. The sign test of \cref{app:exact} shows $P_w\le0$ on $[1856/2500,1]$, where the inequality holds because $w\ge0$, and $P_w(a)\ge1-a$ on $[0,1/4]$. For $0\le a\le1856/2500$ write $h=\sqrt{1+a}=1+\xi$ with $0\le\xi\le8/25$, so that $a=2\xi+\xi^2$ and, by \cref{lem:K1}, $w(h)=\max\{0,P(2\xi)\}$. On each interval of a subdivision of $[0,8/25]$ the sign test shows either $P_w(a)\le0$, or both $P(2\xi)\ge0$ and $P(2\xi)^2\ge h^2(1-a)^7P_w(a)^2$; either gives the inequality.
\end{proof}

\subsection{The first two inequalities}\label{app:s45}

Under $\mathbb{E}$, the variables $y=1-u^2$ and $\omega=v/u$ are independent and uniform on $[0,1]$, by the change of variables from the density $2$ on the triangle. Then
\[
z=T_3\,y+rT_3\,(1-y),\qquad rT_3=T_4(1-\omega^2)+T_5\,\omega^2,
\]
and integrating along a segment gives $\mathbb{E}[z^j\mid\omega]=T_3^jS_j(r)/(j+1)$, where $S_j(r)=1+r+\dots+r^j$ (with $r=0$ if $T_3=0$).

\begin{lemma}\label{lem:domain}
$T_4\le2T_3/(2+T_3)$ and $T_5\le T_3/(1+T_3)$. Hence $r=2\eta/(2+T_3)$ with $0\le\eta\le1-\vartheta\omega^2$, where $\vartheta=T_3/(2(1+T_3))$.
\end{lemma}

\begin{proof}
Since $c,d\ge b$ and $L_4,L_5$ are decreasing, $T_4\le L_4(b)$ and $T_5\le L_5(b)$, and with $T_3=2(1-b)/(3-b)$ one checks $L_4(b)=2T_3/(2+T_3)$ and $L_5(b)=T_3/(1+T_3)$. So $rT_3\le\frac{2T_3}{2+T_3}(1-\omega^2)+\frac{T_3}{1+T_3}\,\omega^2$, which is the claim.
\end{proof}

Since $T_3\le2B/(2+B)$ we may write $T_3=2B\xi/(2+B)$ with $0\le\xi\le1$; then $\vartheta=B\xi/(2+B+2B\xi)$ and $r=\eta(2+B)/(2+B+B\xi)$. Let
\[
\mathcal{R}_*=-\varepsilon_2+\sum_{j=0}^{\nu}\frac{S_j(r)}{j+1}\Bigl(\frac{2\xi}{2+B}\Bigr)^j\Bigl[Z_j\,\frac{B^2P_w(1-B)-B^j}{1-B}+B^j\sum_{i=1}^{\nu-j}\alpha_{ij}(1+B+\dots+B^{i-1})\Bigr],
\]
\[
\mathcal{J}_*=-\varepsilon_1-\frac{2-T_3}{3}\sum_{k=0}^{\nu-1}S_k(r)\,T_3^k\sum_{j=k+1}^{\nu}\frac{q_j^+}{j+1}\Bigl(\frac23\Bigr)^{j-1-k}.
\]
The quotient in $\mathcal{R}_*$ is a polynomial in $B$, since $P_w(0)=1$.

\begin{lemma}\label{lem:Rstar}
For fixed $\omega$, the contributions of $\omega$ to $\mathcal{R}$ and to the quotient $\mathcal{J}$ of~\eqref{eq:s5} are at least $\mathcal{R}_*$ and $\mathcal{J}_*$. Hence $\mathcal{R}\ge\int_0^1\mathcal{R}_*\,d\omega$ and $\mathcal{J}\ge\int_0^1\mathcal{J}_*\,d\omega$.
\end{lemma}

\begin{proof}
The variable $z$ does not involve $a$. By~\eqref{eq:Fseries} and~\eqref{eq:F0series},
\[
a\mathcal{R}=\sum_{i,j}\alpha_{ij}(1-B^i)\,\mathbb{E}z^j+\sum_jZ_j\Bigl(\frac{w(h)}{h\,B^{3/2+j}}-1\Bigr)\mathbb{E}z^j.
\]
In the first sum drop the terms with $i+j>\nu$, which are nonnegative, and divide by $a=1-B$. In the second, $w(h)/(hB^{3/2})\ge B^2P_w(a)$ by \cref{lem:Pw}, and $\mathbb{E}[z^j\mid\omega]=B^j(2\xi/(2+B))^jS_j(r)/(j+1)$; this gives the terms of $\mathcal{R}_*$ with $j\le\nu$. For $j>\nu$: if $a\le1/4$, then $B^2P_w(a)\ge B^3\ge B^j$ and these terms are nonnegative; if $a>1/4$, drop the part with $w$, which is nonnegative, and use $\mathbb{E}z^j\le(2/3)^j$ from~\eqref{eq:zrange}, $1/a<4$ and \cref{lem:qj}, which bound the loss by $\varepsilon_2$.

For $\mathcal{J}$, replacing $b$ by $0$ replaces $T_3$ by $2/3=L_3(0)$ and keeps $rT_3$, that is $T_4$ and $T_5$, fixed. For a first endpoint $U$ in place of $T_3$ the conditional moment is $\sum_{s=0}^jU^{j-s}(rT_3)^s/(j+1)$. Take its difference at $U=T_3$ and $U=2/3$, factor $T_3-2/3=-b(2-T_3)/3$, collect equal powers of $T_3$, and use $q_j\le q_j^+$, the differences being nonpositive; this gives the terms with $j\le\nu$. For $j>\nu$ the two values $z$ and $z'$ differ by $(2/3-T_3)y\le b(2-T_3)/3\le2b/3$ and both lie in $[0,2/3]$, so $|z'^j-z^j|/b\le j(2/3)^j$; as $q_j\le(j+1)/6$, the loss is at most $\varepsilon_1$.
\end{proof}

With $b=(2-3T_3)/(2-T_3)$ we have $(2-T_3)\,p_3(b)(1+b-a)=(1+B)T_3-\frac12(3+B)T_3^2\ge0$. Hence~\eqref{eq:s4} and~\eqref{eq:s5} follow from
\[
\int_0^1\mathcal{R}_*\,d\omega\ge0,\qquad\int_0^1\Bigl[(2-T_3)\,p_3(b)(1+b-a)\mathcal{R}_*+(2-T_3)\bigl(\mathcal{J}_*-C(b)\bigr)\Bigr]d\omega\ge0,
\]
where $C(b)=\mathcal{B}_{\mathbf p}(3T_3/2)$. Multiply the first integrand by $(2+B)^{\nu}(2+B+B\xi)^{\nu}$ and the second by $(2+B)^{\nu+2}(2+B+B\xi)^{\nu}$. Both become polynomials in $(\eta,\xi,B)\in[0,1]^3$ of degree at most $(\nu,2\nu+2,3\nu+4)$, with positive clearing factors that do not depend on $\omega$, and $\eta$ ranges over a measurable function of $\omega$ with $0\le\eta\le1-\vartheta\omega^2$. The integral test of \cref{app:exact} proves both inequalities for every such function.

\subsection{The last two inequalities}\label{app:s67}

Here $b=0$, so $T_3=2/3$. Put
\[
\mu_{ijk}=\frac{\binom{j+k}{k}}{i+j+k+1}\int_0^1\omega^{2k}(1-\omega^2)^j\,d\omega .
\]
Expanding $z^n$ first in $y$ and $1-y$ and then in $\omega$ shows that the coefficient of $(2/3)^iT_4^jT_5^k$ in $\mathbb{E}z^{i+j+k}$ is $\mu_{ijk}$. The integral is $1/(2k+1)$ for $j=0$, with ratios $2j/(2j+2k+1)$.

For~\eqref{eq:s7}, $c=0$ gives $T_4=1/2$, and $F(0,0,0,1)=0$ by \cref{sec:density-orders}, $d=1$ being $T_5=0$. As $p_5(d)=3T_5/2$, for $T_5>0$ inequality~\eqref{eq:s7} is equivalent to
\[
\sum_{n\ge0}q_n\sum_{\substack{i+j+k=n\\k\ge1}}\mu_{ijk}\Bigl(\frac23\Bigr)^i2^{-j}T_5^{k-1}+\frac32\,d\,H(d)\ge0,\qquad d=\frac{2-5T_5}{2-3T_5}.
\]
The terms with $n>\nu$ are nonnegative by \cref{lem:qj}; drop them and replace $q_n$ by $q_n^-$. With $T_5=2\xi/5$, $0\le\xi\le1$, we have $H(d)=\mathcal{B}_{\mathbf r}(\xi)$; after clearing the positive factor $5-3\xi$ this is a polynomial of degree at most $\nu$ in $\xi$, nonnegative by the sign test.

For~\eqref{eq:s6}, factor $T_4^j-2^{-j}$ in the difference quotient and use $(T_4-\frac12)/c=-(1-T_4)/2$ and $p_4(c)=T_4$. Its left side minus its right side is at least
\[
-\varepsilon_1-\frac{1-T_4}{2}\sum_{n\le\nu}q_n^+\sum_{\substack{i+j+k=n\\j\ge1}}\mu_{ijk}\Bigl(\frac23\Bigr)^iT_5^k\sum_{l=0}^{j-1}T_4^l\,2^{-(j-1-l)}+T_4\,C(c)-\frac{H(d)}{1+d-c},
\]
the terms with $n>\nu$ costing at most $\varepsilon_1$ as in \cref{lem:Rstar}. Since $d\ge c$ gives $T_5\le L_5(c)=2T_4/(2+T_4)$, the substitution
\[
T_4=\xi/2,\qquad c=\frac{2(1-\xi)}{2-\xi},\qquad T_5=\frac{2\xi\eta}{4+\xi},\qquad(\xi,\eta)\in[0,1]^2,
\]
covers the domain. Then $C(c)=\mathcal{B}_{\mathbf p}(3\xi/(4-\xi))$ and $(2-\xi)(2-3T_5)(1+d-c)=4+(2\xi-10)T_5>0$. Multiplying by $(4-\xi)^7(2-\xi)(2-3T_5)(1+d-c)(4+\xi)^{\nu}$ gives a polynomial of degree at most $(93,\nu)$ in $(\xi,\eta)$, nonnegative on $[0,1]^2$ by the sign test.

\subsection{Sign tests}\label{app:exact}

All the polynomials above have rational coefficients once $\pi$ is replaced by rational bounds, and each coefficient is rounded in the direction that keeps a lower bound.

\emph{Bernstein form.} A polynomial of degree $n$ is written as $\sum_{j\le n}a_jt^j(1-t)^{n-j}$; if every $a_j\ge0$ it is nonnegative on $[0,1]$, and otherwise the interval is split by de Casteljau's algorithm. Several variables use a tensor-product basis. A test passes when every box of a finite subdivision has nonnegative coefficients.

\emph{Integral test.} For the polynomials of \cref{app:s45}, fix a box with lower corner $(\xi_0,B_0)$ in the variables $\xi$ and $B$, and let $\vartheta_0=B_0\xi_0/(2+B_0+2B_0\xi_0)$, so that $\eta\le1-\vartheta_0\omega^2$ on the box, $\vartheta$ being increasing in both variables. For each pair of Bernstein indices in $\xi$ and $B$, the coefficient is a polynomial $g(\eta)=\sum_{j\le\nu}a_j\eta^j(1-\eta)^{\nu-j}$, and the basis functions it multiplies are nonnegative and do not depend on $\omega$; so it suffices that $\int_0^1g(\eta(\omega))\,d\omega\ge0$ for each such pair. This is clear if all $a_j\ge0$. Otherwise put $b_j=\min_{i\le j}i!(\nu-i)!\,a_i$ and
\[
\nu!\,g(\eta)\ge g_*(\eta)=\sum_{j\le\nu}b_j\binom{\nu}{j}\eta^j(1-\eta)^{\nu-j}.
\]
The derivative of $g_*$ has Bernstein coefficients $\nu(b_{j+1}-b_j)\le0$, so $g_*$ is nonincreasing and $g_*(\eta(\omega))\ge g_*(1-\vartheta_0\omega^2)$ for every admissible $\eta$. With $\vartheta_0=p/q$ in lowest terms and $M=\operatorname{lcm}(1,3,\dots,2\nu+1)$,
\[
M q^{\nu}\int_0^1g_*(1-\vartheta_0\omega^2)\,d\omega=\sum_{j\le\nu}b_j\binom{\nu}{j}\sum_{i\le j}(-1)^i\binom ji\,p^{\nu-j+i}q^{j-i}\,\frac{M}{2(\nu-j+i)+1},
\]
with $0^0=1$ when $p=0$. A box passes if all these values are nonnegative; otherwise it is halved, alternately in $B$ and in $\xi$, with the same subdivision for all the coefficients in $\eta$.

\section{Proofs for \texorpdfstring{\cref{sec:reduction}}{Section 3}}\label{app:reduction-proofs}

Here we prove \cref{lem:cap,lem:contract}, and \cref{prop:mixed,prop:33} from their certificates.

\subsection{Proof of \texorpdfstring{\cref{lem:cap}}{Lemma 3.2}}

Write $t_i=\langle e,x_i\rangle$ and $r_0=607/1000$. We use three facts on $g_M$, each read off from Bernstein coefficients:
\begin{enumerate}
\item[(i)] $g_M\le0$ on $[0,r_0]$: on each of $[0,r_0/4]$, $[r_0/4,r_0/2]$ and $[r_0/2,r_0]$, the Bernstein coefficients of degree $9$ of $-g_M$ are nonnegative.
\item[(ii)] $g_M'\ge0$ on $[606/1000,1]$: its Bernstein coefficients of degree $8$ there are nonnegative.
\item[(iii)] $g_M''\le160$ on $[606/1000,1]$: its Bernstein coefficients of degree $7$ there are at most $160$.
\end{enumerate}

\emph{At most nine terms.} Let $I$ be the set of indices with $t_i\ge0$ and $g_M(t_i)>0$; the sum in the lemma is $\sum_{i\in I}g_M(t_i)$, and $t_i>r_0$ for $i\in I$ by (i). If $t_i=1$ for some $i$, then $x_i=e$, every other $t_j$ is at most $1/2<r_0$, and the sum is $g_M(1)=2853/500<6.1$. Otherwise, for $i\in I$ let $p_i$ be the unit vector along $x_i-t_ie$, a point of the unit sphere of $e^\perp$. Then
\[
\langle p_i,p_j\rangle=\frac{\langle x_i,x_j\rangle-t_it_j}{\sqrt{(1-t_i^2)(1-t_j^2)}}\le\varphi(t_i,t_j),\qquad\varphi(a,b)=\frac{\frac12-ab}{\sqrt{(1-a^2)(1-b^2)}} .
\]
The derivative $\partial\varphi/\partial a$ has the sign of $a/2-b$, which is negative for $a,b\ge r_0$, and likewise in $b$; so $\langle p_i,p_j\rangle\le\varphi(r_0,r_0)=131551/631551<1/4$. The spherical caps of angular radius $\frac12\arccos\frac14$ about the points $p_i$ are therefore disjoint, and each has area $2\pi(1-\sqrt{5/8})>2\pi/5$, since $5/8<16/25$. Hence $|I|\cdot2\pi/5<4\pi$, that is, $|I|\le9$.

\emph{A deficit of five vectors.} Put $d_{ij}=\frac12-\langle x_i,x_j\rangle\ge0$. We claim that $\sum_{i<j}d_{ij}\ge3/4$ over any five of the vectors. Five vectors of $\R^4$ satisfy $\sum_iu_ix_i=0$ for some real $u\ne0$, and expanding $|\sum_iu_ix_i|^2=0$ gives
\[
\sum_{i<j}d_{ij}u_iu_j=\tfrac14J,\qquad J=\sum_iu_i^2+\Bigl(\sum_iu_i\Bigr)^2>0 .
\]
For a pair $i,j$, let $\sigma$ be the sum of the other three entries; then their squares add up to at least $\sigma^2/3$, and $\sigma^2/3+(u_i+u_j+\sigma)^2\ge(u_i+u_j)^2/4$, so $J\ge u_i^2+u_j^2+(u_i+u_j)^2/4\ge3u_iu_j$. As $d_{ij}\ge0$, each term satisfies $d_{ij}u_iu_j\le d_{ij}J/3$, so $J/4\le(J/3)\sum_{i<j}d_{ij}$, which is the claim. Each pair of $n\ge5$ of the vectors lies in $\binom{n-2}3$ of their $\binom n5$ five-element subsets, so averaging gives $\sum_{i<j}d_{ij}\ge\frac34\binom n5/\binom{n-2}3=3n(n-1)/80$ over any $n\ge5$ of them.

\emph{Linear constraints.} For $n$ of the vectors and integers $v_1,\dots,v_n\ge0$ with least entry $v_{\min}$, put
\[
\Gamma(v)=10\Bigl(\Bigl(\sum_iv_i\Bigr)^2+\sum_iv_i^2\Bigr)-[n\ge5]\,\frac{3n(n-1)}2\,v_{\min}^2 .
\]
Then
\[
\Bigl|\sum_iv_ix_i\Bigr|^2=\frac12\Bigl(\sum_iv_i^2+\Bigl(\sum_iv_i\Bigr)^2\Bigr)-2\sum_{i<j}v_iv_jd_{ij}\le\frac{\Gamma(v)}{20},
\]
by $v_iv_j\ge v_{\min}^2$, $d_{ij}\ge0$ and the deficit bound. Since $\sum_iv_it_i=\langle e,\sum_iv_ix_i\rangle$,
\begin{equation}\label{eq:capcut}
\sum_iv_it_i\le\sqrt{\Gamma(v)/20}.
\end{equation}

\emph{The branch and bound.} Number the vectors so that $I=\{1,\dots,|I|\}$ and $t_1\ge\dots\ge t_{|I|}$, where $|I|\le9$ and $r_0<t_i<1$. We show $\sum_{i\le|I|}g_M(t_i)\le61/10$ for every real vector $t$ of this kind that satisfies~\eqref{eq:capcut} for the first $n$ indices, for every $n\le|I|$ and every $v\in\mathbb{Z}_{\ge0}^n$; this proves the lemma. Extend each such $v$ by zeros to length $|I|$, keeping $\Gamma(v)$ as computed from $v\in\mathbb{Z}_{\ge0}^n$. A \emph{box} is a pair of rational vectors $\underline t\le\overline t$; it stands for the set of $t$ with $\underline t\le t\le\overline t$ and $t_1\ge\dots\ge t_{|I|}$. It suffices to show $\sum_ig_M(t_i)\le61/10$ at the points of the box $\underline t=(t_0,\dots,t_0)$, $\overline t=(1,\dots,1)$, for a rational $t_0\in[606/1000,r_0]$, that satisfy~\eqref{eq:capcut} for all $v$. By (ii) and (iii), $g_M$ is nondecreasing and $g_M''\le160$ on $[t_0,1]$. A box is closed by any one of three tests:
\begin{enumerate}
\item[(V)] \emph{Values.} $\sum_ig_M(\overline t_i)\le61/10$. This suffices as $g_M$ is nondecreasing.
\item[(X)] \emph{Exclusion.} $v\cdot\underline t>\sqrt{\Gamma(v)/20}$ for some $v$. Then no point of the box satisfies~\eqref{eq:capcut}, since $v\ge0$.
\item[(D)] \emph{Derivatives.} For some $v$, some $c\ge0$ and some $\hat t$ with $\underline t\le\hat t\le\overline t$, with $\psi_i={\max\{\overline t_i-\hat t_i,\hat t_i-\underline t_i\}}$,
\[
\sum_i\bigl(g_M(\hat t_i)+80\psi_i^2\bigr)+c\Bigl(\sqrt{\Gamma(v)/20}-v\cdot\hat t\Bigr)+\sum_i\max_{y\in\{\underline t_i,\overline t_i\}}\bigl(g_M'(\hat t_i)-cv_i\bigr)(y-\hat t_i)\le\frac{61}{10}.
\]
Indeed $g_M(t_i)\le g_M(\hat t_i)+g_M'(\hat t_i)(t_i-\hat t_i)+80(t_i-\hat t_i)^2$ by (iii), $|t_i-\hat t_i|\le\psi_i$, and adding $c\bigl(\sqrt{\Gamma(v)/20}-v\cdot t\bigr)\ge0$ leaves terms linear in each $t_i$, which are largest at an end of $[\underline t_i,\overline t_i]$.
\end{enumerate}
A box that passes none of the tests is split: for a coordinate $k$ and a number $q\in[\underline t_k,\overline t_k]$, one child lowers $\overline t_j$ to $\min\{\overline t_j,q\}$ for $j\ge k$, and the other raises $\underline t_j$ to $\max\{\underline t_j,q\}$ for $j\le k$ (a child with $\underline t_j>\overline t_j$ for some $j$ holds no point and needs no test). Since $t$ is decreasing, every point of the box lies in a child. For each $|I|=1,\dots,9$ there is a finite tree of such splits, rooted at the initial box, whose leaves each pass one of the tests (\cref{sec:certificates}). \qed

\subsection{Proof of \texorpdfstring{\cref{lem:contract}}{Lemma 3.3}}

Keep the positive terms, write $\tau=h-1$ and $t_i=-\langle\omega,x_i\rangle$, and move each $x_i$ away from $-\omega$ along its meridian to the point with polar cosine $\gamma_i=t_i-D(\tau_i)\ge r_0$ about $-\omega$. We show that the moved vectors have pairwise inner products at most $1/2$; then \cref{lem:cap}, with $e=-\omega$, gives the claim. Separation gives $\langle x_i,x_j\rangle\le \kappa_{ij}=(h_i^2+h_j^2-1)/(2h_ih_j)\le(1+\tau_i+\tau_j)/2$, and with $q_i=\sqrt{(1-t_i^2)/(1-\gamma_i^2)}$ the moved vectors have inner product at most $1/2$ as soon as $t_it_j+q_iq_j(\frac12-\gamma_i\gamma_j)\ge \kappa_{ij}$.

For one point write $\gamma=\gamma_i$, $t=\gamma+D(\tau)$ and $q=q_i$. When $\gamma r_0<1/2$ the inequality needed is $(1-2\gamma r_0)q\ge1+\tau-2tr_0$; if its right side is positive then $\tau<0.206$, since $1+\tau-2r_0(r_0+D(\tau))$ decreases and is negative at $0.206$. On this range put $\gamma=r_0+\eta((1+\tau)/(2r_0)-D(\tau)-r_0)$ with $0\le\eta\le1$; squaring and clearing, the polynomial $(1-2\gamma r_0)^2(1-t^2)-(1+\tau-2tr_0)^2(1-\gamma^2)$, divided by $\tau$, has nonnegative Bernstein coefficients in $(\tau/0.206,\eta)$.

Let $i\ne j$, and suppose first that $\gamma_i\gamma_j<1/2$. As $r_0\le\gamma_j$, also $\gamma_ir_0<1/2$, so the inequality for one point holds for the point $i$. Replacing $r_0$ in it by $\gamma_j$ only increases the difference of its two sides, whose derivative in $r_0$ is $2(t_i-\gamma_iq_i)\ge0$, since $t_i\ge\gamma_i>0$ gives $q_i\le1$. Hence
\[
(1-2\gamma_i\gamma_j)q_i\ge1+\tau_i-2t_i\gamma_j,
\]
and likewise $(1-2\gamma_i\gamma_j)q_j\ge1+\tau_j-2t_j\gamma_i$. As $q_i,q_j\le1$, we have $q_iq_j\ge q_i+q_j-1$, and $1-2\gamma_i\gamma_j>0$; so the sum of the two inequalities gives
\[
2\bigl(t_it_j+q_iq_j(\tfrac12-\gamma_i\gamma_j)\bigr)\ge1+\tau_i+\tau_j+2(t_i-\gamma_i)(t_j-\gamma_j)\ge2\kappa_{ij},
\]
the last step as $t_i-\gamma_i=D(\tau_i)\ge0$ and $2\kappa_{ij}\le1+\tau_i+\tau_j$. If $\gamma_i\gamma_j\ge1/2$, then $q_iq_j\le1$ and $\gamma_jD(\tau_i)\ge\tau_i/2$, as $\gamma_j\ge r_0$, give
\[
t_it_j+q_iq_j(\tfrac12-\gamma_i\gamma_j)\ge\tfrac12+\gamma_jD(\tau_i)+\gamma_iD(\tau_j)\ge \kappa_{ij}.
\] A point with $t_i=1$ admits no other retained point, as then $\tau_i<0.21$ while $t_j\ge r_0+D(\tau_j)>(1+\tau_i+\tau_j)/2$. \qed

\subsection{Proof of \texorpdfstring{\cref{prop:mixed}}{Proposition 3.7}}

Each part rests on a certificate (\cref{sec:certificates}) that satisfies three inequalities, the one-point, pair and triple tests below; they bound term by term a sum that \cref{lem:positivity} shows to be nonnegative. Write $n=|\mathcal Z|$, $z_i=h_ix_i$ with unit vectors $x_i$, $a_i=h_i^2-1$ and $x_{ij}=\langle x_i,x_j\rangle$. A certificate holds the matrices $M_0$ and $A_1,\dots,A_p$, the polynomial $H$ and the numbers $\beta_0$ and $\beta_1$ of \cref{lem:radialcap}, equal in (a) and with $\beta_0>\beta_1$ in (b); positive semidefinite matrices $J_0,\dots,J_\nu$; the coefficients of a function $S$; and two quadratic polynomials $F$ and $Q$ without constant term. Let $V_j(t)=T_j((8t+1)/7)$, with $T_j$ the Chebyshev polynomials of the first kind, and write
\[
V^{(m)}(t)=\bigl(V_0(t),\dots,V_{\nu-m}(t)\bigr)^t\quad(0\le m\le \nu),\qquad J_0=\begin{pmatrix}J_*&J_{*0}\\J_{*0}^t&\bar J_0\end{pmatrix},
\]
except that the vector $V^{(0)}(t)$ has two more entries, $25(t-\frac12)_+$ and $25(t-R/2)_+$. For $m\ge1$, $J_m$ has the size of $V^{(m)}$; $\bar J_0$ has the size of $V^{(0)}$, and $J_*$ has order $2$. Put $\bar J_m=J_m$ for $m\ge1$,
\[
C(x,y,z)=\sum_{m=0}^{\nu}H_m(x,y,z)\,V^{(m)}(x)^t\bar J_mV^{(m)}(y)\quad\text{and}\quad S(t)=\sum_js_jV_j(t)+\sum_{t'}\sigma_{t'}(t-t')_+,
\]
with $t'$ running over $\frac12$, $0.553$, $0.60$, $0.66$, and $R/2$.

Each part fixes, as functions of the half-norm $h$, a weight $\mu_h\ge0$, a vector $\xi_h$ of the size of $J_*$ and a number $\delta_h$. Write $\mu_i=\mu_{h_i}$, $\xi_i=\xi_{h_i}$, $\delta_i=\delta_{h_i}$, $W=\sum_i\mu_i$ and $L=\sum_i\delta_i$. For each $i$ and $m$, \cref{lem:positivity}(b) at the index $i$, applied to $J_m$ with $q_j=\mu_jV^{(m)}(x_{ij})$, for $m=0$ preceded by zeros in the coordinates of $J_*$, and with $e=(\xi_i,0)$ for $m=0$ and $e=0$ for $m\ge1$, gives a nonnegative number. Multiply the sum of these over $m$ by $\mu_i$ and sum over $i$. The terms $e^tJ_0e$ give the first sum below; the terms $2e^tJ_0q_j$ and those with $j=l$, shared equally between the ordered pairs $(i,j)$ and $(j,i)$, give the second; and, as $C$ is symmetric in its first two arguments, those with $j\ne l$ give the third:
\begin{multline}\label{eq:mixedform}
0\le\sum_i\mu_i\,\xi_i^tJ_*\xi_i+\sum_{i\ne j}\mu_i\mu_j\Bigl[\tfrac12(\mu_i+\mu_j)\,C(x_{ij},x_{ij},1)+(\xi_i+\xi_j)^tJ_{*0}V^{(0)}(x_{ij})\Bigr]\\
+2\sum_{i<j<k}\mu_i\mu_j\mu_k\bigl[C(x_{ij},x_{ik},x_{jk})+C(x_{ij},x_{jk},x_{ik})+C(x_{ik},x_{jk},x_{ij})\bigr].
\end{multline}
Two identities hold whatever the signs of the coefficients of $S$, $F$ and $Q$:
\begin{gather}
\sum_{i\ne j}\mu_i\mu_j(W-\mu_i-\mu_j)\,S(x_{ij})=2\sum_{i<j<k}\mu_i\mu_j\mu_k\bigl(S(x_{ij})+S(x_{ik})+S(x_{jk})\bigr),\label{eq:mixedS}\\
\sum_{i\ne j}\tfrac12\bigl[F(\delta_i)+F(\delta_j)+\delta_iQ(\delta_j)+\delta_jQ(\delta_i)\bigr]=\sum_i\bigl[(n-1)F(\delta_i)+(L-\delta_i)Q(\delta_i)\bigr].\label{eq:mixedFQ}
\end{gather}
Both sides of the first are the sum of $\mu_i\mu_j\mu_kS(x_{ij})$ over the ordered triples of distinct indices, and both sides of the second are $\sum_{i\ne j}\bigl(F(\delta_i)+\delta_jQ(\delta_i)\bigr)$.

Add \eqref{eq:mixedform}, the inequality $0\le c+2b^t\sum_iv(a_i)+\sum_{i,j}\mathcal K(a_i,a_j,x_{ij})$ of the proof of \cref{lem:radialcap}, and the left side minus the right side of \eqref{eq:mixedS} and of \eqref{eq:mixedFQ}. In each part $W$ and $L$ are constants, and the sum is
\begin{equation}\label{eq:mixedsum}
0\le c+\sum_i\Omega_1(h_i)+\sum_{i\ne j}\Omega_2(h_i,h_j,x_{ij})+2\sum_{i<j<k}\mu_i\mu_j\mu_k\,\Omega_3(x_{ij},x_{ik},x_{jk}),
\end{equation}
where, for half-norms $h,k$ with $a=h^2-1$ and $d=k^2-1$ and for cosines $t,x,y,z$,
\begin{align*}
\Omega_1(h)&=2b^tv(a)+\mathcal K(a,a,1)+\mu_h\,\xi_h^tJ_*\xi_h-(n-1)F(\delta_h)-(L-\delta_h)Q(\delta_h),\\
\Omega_2(h,k,t)&=\mathcal K(a,d,t)+\mu_h\mu_k\Bigl[\tfrac12(\mu_h+\mu_k)\,C(t,t,1)+(\xi_h+\xi_k)^tJ_{*0}V^{(0)}(t)\Bigr]\\
&\qquad+\mu_h\mu_k(W-\mu_h-\mu_k)\,S(t)+\tfrac12\bigl[F(\delta_h)+F(\delta_k)+\delta_hQ(\delta_k)+\delta_kQ(\delta_h)\bigr],\\
\Omega_3(x,y,z)&=C(x,y,z)+C(x,z,y)+C(y,z,x)-S(x)-S(y)-S(z).
\end{align*}

The certificate satisfies the one-point, pair and triple tests
\begin{align*}
\Omega_1(h)+H(a)+g(h)&\le\beta,\\
\Omega_2(h,k,t)&\le\tfrac12\bigl(H(a)\mathcal G_c(k-1,t)+H(d)\mathcal G_c(h-1,t)\bigr)+\varepsilon,\\
\Omega_3(x,y,z)&\le0,
\end{align*}
the first for $1\le h\le R$, in (b) with $\beta_0$ for $h\in[1,1.057624]$ and with $\beta_1$ for $h\in[1.057623,R]$, which contain the inner and the outer half-norms; the second for $1\le h,k\le R$ and $-1\le t\le(1+a+d)/(2hk)$, with $\varepsilon=0$ in (a) and $\varepsilon=10^{-6}$ in (b); the third for $x,y,z\in[-1,1-1/(2R^2)]$ with nonnegative Gram determinant $1+2xyz-x^2-y^2-z^2$. The cosines of three points of $\mathcal Z$ satisfy these conditions, by the bound on cosines at the start of \cref{sec:reduction} and as their Gram matrix is positive semidefinite, so the last sum in \eqref{eq:mixedsum} is at most $0$. By the pair test and \cref{lem:contract} with $\omega=x_i$, as in the proof of \cref{lem:radialcap}, the terms $\Omega_2$ add up to at most $\sum_iH(a_i)+\varepsilon n(n-1)$. With the one-point test, \eqref{eq:mixedsum} gives
\begin{equation}\label{eq:mixedbound}
\sum_ig(h_i)\le c+N\beta_0+(n-N)\beta_1+\varepsilon n(n-1),
\end{equation}
where $N$ is the number of inner points and $\beta_0=\beta_1=\beta$ in (a).

\emph{Part (a).} As $ng(R)<24$, it suffices to exclude $\sum g=24$: if $\sum g>24$, increase the norms one at a time towards $R$, as in~\cite[Theorem~1]{HST10}; $\sum g$ decreases continuously, so equality occurs. Raising one norm of a pair keeps its distance at least $1$, so separation is kept: if $u,v$ are unit vectors, $1\le h\le h'\le1.32$, $1\le k\le1.32$ and $|hu-kv|\ge1$, then $2hk\langle u,v\rangle\le h^2+k^2-1$, and
\[
|h'u-kv|^2-|hu-kv|^2=(h'-h)\bigl(h'+h-2k\langle u,v\rangle\bigr)\ge\frac{(h'-h)(h'h+1-k^2)}h\ge0,
\]
as $h'h\ge1$ and $k^2\le1.7424<2$. At $\sum g=24$ take $\mu_h=1$, so that $W=n$; $\delta_h=(1-g(h))/(1-g(R))$, so that $L=(n-24)/(1-g(R))$; $\xi_h=(1,\delta_h)^t$; $F$ and $Q$ from the certificate; and $\varepsilon=0$. Then \eqref{eq:mixedbound} gives $24\le c+n\beta<24$.

\emph{Part (b).} As in (a), $ng(R)<24$ and it suffices to exclude $\sum g=24$; raising the norms makes no point inner, so at most $n_0$ points are inner at equality. At $\sum g=24$ take $\mu_h=g(h)\ge0$, so that $W=24$; $\delta_h$, $\xi_h$, $F$ and $Q$ as in (a); and $\varepsilon=10^{-6}$. As $N\le n_0$ and $\beta_0>\beta_1$, \eqref{eq:mixedbound} gives $24\le c+n_0\beta_0+(n-n_0)\beta_1+\varepsilon n(n-1)<24$. \qed

\subsection{Proof of \texorpdfstring{\cref{prop:33}}{Proposition 3.8}}

Write $|y_i|=2h_i$ and $\tau_i=h_i-1\in[0,0.286365]$. If at least $25$ points are inner, then $\sum_{\rm inner}\tau_i>0.021$: otherwise $25$ inner points have half-norms at most $1.021$ and, as $g(1+\tau)\ge1-25\tau/4$, $\sum g\ge25-\frac{25}{4}\cdot0.021>24$, against \cref{prop:mixed}(a). Let $M_0=\begin{pmatrix}c&b^t\\b&A_0\end{pmatrix}$ and $A_1,\dots,A_{10}$ be the positive definite matrices of the certificate, of orders $4$ and $3$, with $c<37.09697$, put $v(a)=(1,a,a^2)^t/(1+a)^2$ and let $\mathcal K$ be as in \cref{sec:reduction-radial} with $p=10$. For $\mu>0$, \cref{lem:positivity}(a) applied to $M_0$ with $e=\mu e_1$ gives
\[
0\le c\mu^2+2\mu\,b^t\sum_iv(a_i)+\sum_{i,j}\mathcal K(a_i,a_j,x_{ij}).
\]
Sign tests show $\mathcal K(a,d,t)\le0$ for $1\le h,k\le1.3$ and $-1\le t\le(1+a+d)/(2hk)$, so the terms with $i\ne j$ may be dropped, and with $B_\mu(\tau)=K_1(2h)+2\mu b^tv(a)+\mathcal K(a,a,1)$ we get $\sum_iK_1(2h_i)\le c\mu^2+\sum_iB_\mu(\tau_i)$. Since $K_1(s)=\max\{0,P(s-2)\}$ for the polynomial $P$ of \cref{lem:K1}, and $B_\mu$ contains $K_1(2h)$ with coefficient $1$, a bound on $B_\mu$ follows from the same bound with $K_1(2h)$ replaced by $0$ and by $P(2h-2)$. Sign tests give $B_\mu(\tau)\le\alpha-\lambda\tau$ for inner and $B_\mu(\tau)\le\beta$ for outer points, with $(\mu,\alpha,\lambda,\beta)=(1,-0.387246,0,-0.423031)$ and $(41/40,-0.456650,0.75,-0.443919)$. If at most $24$ points are inner, the first set gives $\sum K_1\le c+24\alpha+9\beta<24$, using $\beta<\alpha<0$ and $n\ge33$. Otherwise the second set and $\sum_{\rm inner}\tau_i>0.021$ give $\sum K_1<c(41/40)^2+25\alpha+8\beta-0.75\cdot0.021<24$, using $\alpha<\beta<0$. \qed

\section{Further terms for \texorpdfstring{\cref{sec:engine}}{Section 4}}\label{app:further}

This appendix proves the further terms of \cref{rem:further} that \cref{sec:engine} does not, and lists the pairs whose certificates use them:
\begin{itemize}
\item mean two-point forms (\cref{lem:global}), with mark moments (\cref{lem:moments,lem:outermoments}), for $(26,24)$, $(26,23)$ to $(31,23)$ and $(28,22)$ to $(30,22)$;
\item the discount form (\cref{lem:discount}), in one certificate for $(31,22)$, where~\eqref{eq:S3} holds on every solution of $(\mathcal{S})$;
\item the three-point forms of \cref{lem:root}(b), for $(28,20)$ and for $22$ inner and five outer points (\cref{sec:cases-22});
\item counts (\cref{lem:poleterms}), for $(25,24)$ and $(26,24)$; if the class of the pole has more than one point, the same terms are taken with each point of that class as pole and added.
\end{itemize}

\subsection{The discount form}

\begin{lemma}\label{lem:discount}
Put $\gamma_1=0.93$, $\gamma_2=(4\cdot0.93^2-1)/3$ and $\gamma_k=1/(0.3675(k+1))$ for $k\ge3$. Suppose that
\begin{equation}\label{eq:S3}
x_{ij}\le1-2/2.64^2\qquad(i\ne j),
\end{equation}
and that $0\le u_i\le \bar u_{r_i}$ and $\sum_iu_i=1$.
\begin{enumerate}
\item For every point $i$ and every $k\ge1$,
\[
\sum_ju_j\,|Z_k(x_{ij})|\le1-(1-\gamma_k)\bigl(1-\bar u_{r_i}-\max\nolimits_s\bar u_s\bigr)_+,
\]
the sum running over all $j$, $j=i$ included.
\item Let $k\ge1$, let $Q$ and $G_k^{\mathrm{rand}}$ be as in \cref{lem:global}, put
\begin{equation}\label{eq:Vk}
V_k(r,s)=Q[r',s']-Q[r',s]-Q[r,s']+Q[r,s]
\end{equation}
for classes $r,s$ with $\bar u_r,\bar u_s>0$, and let $0\le\delta_{r,k}\le(1-\bar u_r-\max_s\bar u_s)_+(1-\gamma_k)$ for each such class $r$. Then the \emph{discount} form
\[
G_k^{\mathrm{disc}}=G_k^{\mathrm{rand}}-\sum_iu_i\,\delta_{r_i,k}V_k(r_i,r_i)
\]
is nonnegative, the sum running over the points of classes with $\bar u_r>0$.
\end{enumerate}
\end{lemma}

Every solution of a system with the caps~\eqref{eq:caps} satisfies~\eqref{eq:S3}, since $1-2/2.64^2$ is one of the three caps.

\begin{proof}
Put $a=0.93$, $b=0.3675$ and $\bar x=1-2/2.64^2=0.71303\ldots$. Then $\bar x<2a^2-1=0.7298<a$ and $a^2+b^2=0.99995625\le1$.

(a) Fix $i$. By~\eqref{eq:S3}, $x_{ij}\le\bar x<a$ for $j\ne i$. At most one $j\ne i$ has $x_{ij}<-a$: if $j\ne l$ were two such points, write $x_j=x_{ij}x_i+y_j$ and $x_l=x_{il}x_i+y_l$ with $y_j,y_l$ orthogonal to $x_i$, so that $|y_j|^2=1-x_{ij}^2$ and $|y_l|^2=1-x_{il}^2$; then
\[
x_{jl}=x_{ij}x_{il}+\langle y_j,y_l\rangle\ge x_{ij}x_{il}-\sqrt{(1-x_{ij}^2)(1-x_{il}^2)}>a^2-(1-a^2)=2a^2-1>\bar x,
\]
against~\eqref{eq:S3}. Next, $|Z_k(x)|\le\gamma_k$ for $|x|\le a$ and $k\ge1$: $Z_1(x)=x$; $Z_2(x)=(4x^2-1)/3$ lies in $[-1/3,\gamma_2]$, and $\gamma_2=0.8198\ldots\ge1/3$; for $k\ge3$ write $x=\cos t$ with $0<t<\pi$, so that $\sin t\ge\sqrt{1-a^2}\ge b$, and $U_k(\cos t)=\sin((k+1)t)/\sin t$ gives $|Z_k(x)|\le1/((k+1)\sin t)\le\gamma_k$. Moreover $|Z_k|\le1$ on $[-1,1]$, and $\gamma_k\le1$ for every $k$. Let $j^*$ be the point with $x_{ij^*}<-a$, if there is one, and put $u_{j^*}=0$ if there is none. As $\sum_ju_j=1$,
\begin{multline*}
\sum_ju_j|Z_k(x_{ij})|\le u_i+u_{j^*}+\gamma_k(1-u_i-u_{j^*})=1-(1-\gamma_k)(1-u_i-u_{j^*})\\
\le1-(1-\gamma_k)\bigl(1-\bar u_{r_i}-\max\nolimits_s\bar u_s\bigr),
\end{multline*}
the last step because $u_i\le \bar u_{r_i}$, $u_{j^*}\le\max_s\bar u_s$ and $\gamma_k\le1$; and the left side is also at most $\sum_ju_j=1$. This is (a).

(b) Let $g_\ell$ be the columns of $Q^{1/2}$, so that $Q[\ell,\ell']=\langle g_\ell,g_{\ell'}\rangle$, and let $\phi_i$ be the vector of values at $x_i$ of an orthonormal basis of the harmonics of degree $k$ on $S^3$, scaled by the square root of the multiple in the proof of \cref{lem:positivity}(a), so that $\langle\phi_i,\phi_j\rangle=Z_k(x_{ij})$. Put $\tilde Y=\sum_ig_{r_i}\otimes\phi_i$, and $\Delta_i=(g_{r_i'}-g_{r_i})\otimes\phi_i$ for a point of a class with $\bar u_r>0$, $\Delta_i=0$ otherwise. The inner sum of $G_k^{\mathrm{rand}}$ for the outcome $M$ is $|\tilde Y+\Delta_M|^2$; so, as $\sum_Mu_M=1$,
\[
G_k^{\mathrm{rand}}=\sum_Mu_M|\tilde Y+\Delta_M|^2=\Bigl|\tilde Y+\sum_iu_i\Delta_i\Bigr|^2+\sum_iu_i|\Delta_i|^2-\Bigl|\sum_iu_i\Delta_i\Bigr|^2 .
\]
Here $|\Delta_i|^2=V_k(r_i,r_i)$ and $\langle\Delta_i,\Delta_j\rangle=V_k(r_i,r_j)Z_k(x_{ij})$, and $|V_k(r,s)|\le\varepsilon_r\varepsilon_s$ with $\varepsilon_r=V_k(r,r)^{1/2}$ (and $\varepsilon_r=0$ if $\bar u_r=0$), by the Cauchy--Schwarz inequality for $g_{r'}-g_r$ and $g_{s'}-g_s$. By $2\varepsilon_r\varepsilon_s\le\varepsilon_r^2+\varepsilon_s^2$ and the symmetry of $|Z_k(x_{ij})|$ in $i$ and $j$, then by (a) and the bound on $\delta_{r,k}$,
\[
\Bigl|\sum_iu_i\Delta_i\Bigr|^2\le\sum_{i,j}u_iu_j\varepsilon_{r_i}\varepsilon_{r_j}|Z_k(x_{ij})|\le\sum_iu_i\varepsilon_{r_i}^2\sum_ju_j|Z_k(x_{ij})|\le\sum_iu_i\,V_k(r_i,r_i)\bigl(1-\delta_{r_i,k}\bigr).
\]
Hence $G_k^{\mathrm{disc}}\ge|\tilde Y+\sum_iu_i\Delta_i|^2\ge0$.
\end{proof}

\subsection{Mark moments}

\begin{lemma}\label{lem:moments}
Let $0\le u_i\le \bar u_{r_i}$, and for a class $r$ put $U_r=\sum_{r_i=r}u_i$ and $S_r=\sum_{r_i=r}u_i^2$. For a real $\nu$, $c\ge0$, an integer $k\ge1$ and a positive semidefinite matrix $X$ indexed by the classes, the quantities
\[
\begin{gathered}
c\sum_{r_i=r}(u_i-\nu)^2,\qquad\sum_{r,s}X_{rs}U_rU_s,\qquad c\bigl(S_r-U_r^2/n_r\bigr),\\
c\bigl(\bar u_rU_r-S_r\bigr),\qquad c\bigl((U_r-k\bar u_r)^2+k\bar u_r^2-S_r\bigr)
\end{gathered}
\]
are nonnegative; so each is a mark moment.
\end{lemma}

\begin{proof}
The first two are clear, the third is the Cauchy--Schwarz inequality, and $\bar u_rU_r-S_r=\sum_{r_i=r}u_i(\bar u_r-u_i)\ge0$. For the last, if $\bar u_r=0$ then $U_r=S_r=0$; let $\bar u_r>0$ and write $U_r=m\bar u_r+\beta$ with $m\ge0$ an integer and $0\le\beta<\bar u_r$. As $S_r$ is convex in the marks of class $r$, its maximum on $\{0\le u_i\le \bar u_r,\ \sum_{r_i=r}u_i=U_r\}$ is at a vertex, where $m$ marks equal $\bar u_r$, at most one other mark is nonzero and it equals $\beta$, and the rest vanish; so $S_r\le m\bar u_r^2+\beta^2$, and
\[
(U_r-k\bar u_r)^2+k\bar u_r^2-S_r\ge(m-k)\bar u_r\bigl((m-k-1)\bar u_r+2\beta\bigr)\ge0,
\]
since for $m\ge k+1$ both factors $m-k$ and $(m-k-1)\bar u_r+2\beta$ are nonnegative, for $m=k$ the product vanishes, and for $m\le k-1$ both are negative, as $\beta<\bar u_r$.
\end{proof}

\subsection{Points near a fixed point}\label{sec:engine-counts}

The counts come from bounds on the points of one class near a fixed point.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:poleterms}
Let $*$ be a point, the \emph{pole}, and $s$ a class; let $\bar J$ be a number and $J$ a function such that $\sum_iJ(x_{i*},u_i)\le\bar J$ on every solution of $(\mathcal{S})$, the sum running over the points $i$ of class $s$; and let $c\ge0$, or let $c$ be an affine function of $u_*$ that is nonnegative on $\mathcal{U}$. Then the \emph{count} $c\bigl(\bar J-\sum_iJ(x_{i*},u_i)\bigr)$ is nonnegative on every solution of $(\mathcal{S})$.
\end{lemma}

\begin{proof}
On a solution both factors are nonnegative.
\end{proof}

Functions $J$ with this property are given by \cref{lem:counts,lem:countsslices}; the certificates use only these, which are piecewise affine in $(x_{i*},u_i)$.

The counts use two values of the Tammes problem on $S^2$~\cite[\S\S7--8, 11]{SvdW51}: among any $7$ points of $S^2$ two have cosine at least $\theta_6=0.210$, and among any $8$ points two have cosine at least $\theta_7=0.2612$; the optimal values are $0.21013\ldots$ and $(2\sqrt2-1)/7=0.261203\ldots$, so $\theta_6$ and $\theta_7$ are these values rounded down. Put $\tilde r_6=0.4335$ and $\tilde r_7=0.417$. Since $\sin x<x$ for $x>0$ and $\pi<22/7$,
\begin{equation}\label{eq:rm}
\cos(\tilde r_{m'}\pi)=\sin\bigl((\tfrac12-\tilde r_{m'})\pi\bigr)<\tfrac{22}{7}\bigl(\tfrac12-\tilde r_{m'}\bigr)<\theta_{m'}\qquad(m'=6,7),
\end{equation}
the middle terms being $0.209$ and $0.26085\ldots$. For $q',\alpha'>0$ and $m'\in\{6,7\}$ put
\[
\lambda=\frac{\frac12-q'^2}{1-q'^2},\qquad B=\frac{\alpha'}{1-q'^2},
\]
and say that $(q',m',\alpha')$ \emph{passes the count test} if
\begin{equation}\label{eq:counttest}
\tfrac12+\alpha'<q'<1,\quad 0<\lambda<\theta_{m'},\quad \lambda+B<1,\quad(\theta_{m'}-\lambda)^2\bigl(1-(\lambda+B)^2\bigr)>\tilde r_{m'}^2B^2(1-\lambda^2).
\end{equation}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:counts}
Let $x_*$ and $x_1,\dots,x_{24}$ be unit vectors of $\R^4$ and $u_i\ge0$ with $\sum u_i\le1$, such that $x_{ij}\le\frac12+\alpha_0(u_i+u_j)$ for $i\ne j$, with $\alpha_0>0$, and $x_{i*}<1$.
\begin{enumerate}
\item If $(q',m',\alpha')$ passes the count test, then no $m'+1$ of the points have $x_{i*}>q'$ and numbers $u'_i\ge0$ with $\sum u'_i\le1$ and $x_{ij}\le\frac12+\alpha'(u'_i+u'_j)$ for $i\ne j$.
\item If $(q',m',\alpha_0)$ passes the count test, then $\sum_i[x_{i*}>q']\le m'$.
\end{enumerate}
\end{lemma}

\begin{proof}
We project from the pole to the orthogonal $S^2$ and count with Tammes values, as in~\cite[\S4]{Mus03} and~\cite[\S5]{BM07} (the method goes back to~\cite[\S2]{SvdW51} and~\cite[\S2]{Ran55}). Let $S^2$ be the unit sphere of the orthogonal complement of $x_*$. For a point $x_i$ with $|x_{i*}|<1$ let $\hat x_i\in S^2$ be the unit vector in the direction of its projection, and write
\[
\Pi(\bar x;\eta,\eta')=\frac{\bar x-\eta\eta'}{\sqrt{(1-\eta^2)(1-\eta'^2)}},\qquad\text{so that}\qquad\langle \hat x_i,\hat x_j\rangle=\Pi(x_{ij};x_{i*},x_{j*}).
\]
The function $\Pi$ increases with $\bar x$, and $\partial \Pi/\partial\eta$ has the sign of $\bar x\eta-\eta'$.

(a) Suppose there are such points and numbers. For two of them put $\bar x=\frac12+\alpha'(u'_i+u'_j)$, so that $x_{ij}\le\bar x\le\frac12+\alpha'<q'$. For $\eta,\eta'\in[q',1)$ we have $\bar x\eta<q'\le\eta'$, so $\Pi$ decreases in $\eta$, and likewise in $\eta'$. Hence
\[
\langle \hat x_i,\hat x_j\rangle\le \Pi(\bar x;q',q')=\lambda+B(u'_i+u'_j)\le \lambda+B<1 .
\]
So the points $\hat x_i$ are distinct; and since $\lambda>0$ and the arccosine has slope at most $1/\sqrt{1-(\lambda+B)^2}$ in absolute value on $[\lambda,\lambda+B]$, their angular distances $l_{ij}$ satisfy
\begin{equation}\label{eq:lij}
l_{ij}\ge\arccos \lambda-z_i-z_j,\qquad z_i=Hu'_i,\qquad H=\frac{B}{\sqrt{1-(\lambda+B)^2}} .
\end{equation}
By \cref{lem:contraction} on $S^2$, applied to these $z_i$, whose sum is at most $H$, and by~\eqref{eq:lij}, there are points of $S^2$ at mutual distances at least $\arccos \lambda/(1+H/\pi)$. Now
\[
\arccos \lambda-\arccos\theta_{m'}=\int_\lambda^{\theta_{m'}}\frac{dx}{\sqrt{1-x^2}}\ge\frac{\theta_{m'}-\lambda}{\sqrt{1-\lambda^2}}>\tilde r_{m'}H>\frac H\pi\arccos\theta_{m'} ,
\]
by $0<\lambda<\theta_{m'}$, the last inequality of~\eqref{eq:counttest}, and~\eqref{eq:rm}. So $\arccos \lambda/(1+H/\pi)>\arccos\theta_{m'}$: we have $m'+1$ points of $S^2$ whose mutual cosines are all less than $\theta_{m'}$, against the Tammes values.

(b) is (a) with $\alpha'=\alpha_0$ and $u'=u$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:countsslices}
Let $x_*$, $x_1,\dots,x_{24}$, $u_i$ and $\alpha_0$ be as in \cref{lem:counts}, and the count test as in \eqref{eq:counttest}.
\begin{enumerate}
\item If $(q',7,\alpha_0)$ and $(q',6,\alpha_0v')$ pass the count test, where $v'>0$, then $\sum_i[x_{i*}>q'](1-u_i/v')_+\le6$.
\item Let $L_->0$, $L_-\ge L_+\ge0$, $v'>0$, $\underline q=q'-v'/L_-$ and $C_0=\frac12+\alpha_0$, and suppose $C_0<\underline q<q'$, $3\underline q^2>C_0(1+2\underline q^2)$, $2L_-\alpha_0(1-q'^2)\ge q'$ and $L_+\alpha_0(1-\underline q^2)^2\le \underline q(1-C_0)(1-q'^2)$, and that $(\underline q,7,\alpha_0)$ and $(q',6,\alpha_0v')$ pass the count test. Then $\sum_i(1-\epsilon_i/v')_+\le6$, where $\epsilon_i=\bigl(u_i-\min\{L_-(x_{i*}-q'),L_+(x_{i*}-q')\}\bigr)_+$.
\end{enumerate}
If moreover $\sum u_i\le S$ for some $0<S\le1$, then \cref{lem:counts}(b) holds as soon as $(q',m',\alpha_0S)$ passes the count test, and \textup{(a)} as soon as $(q',7,\alpha_0S)$ and $(q',6,\alpha_0v')$ pass it.
\end{lemma}

\begin{proof}
(a) By \cref{lem:counts}(b) at most seven points have $x_{i*}>q'$. If seven do and all their terms are positive, and $\sum u_i\le v'$ over them, then \cref{lem:counts}(a) for $(q',6,\alpha_0v')$ with $u'=u/v'$ excludes them. Hence either a term vanishes, or the sum is $7-\sum u_i/v'<6$.

(b) Let $\hat x_i$ and $\Pi$ be as in the proof of \cref{lem:counts}. A point with $x_{i*}\le \underline q$ has $\epsilon_i\ge L_-(q'-x_{i*})\ge v'$ and contributes nothing, and by \cref{lem:counts}(b) for $(\underline q,7,\alpha_0)$ at most seven points have $x_{i*}>\underline q$. Let $i\ne j$ be two of these, with $\eta_i=x_{i*}$ and $\eta_j=x_{j*}$ in $(\underline q,1)$, and put $\bar x=\frac12+\alpha_0(u_i+u_j)$. Then $\frac12\le\bar x\le C_0$, and $\langle \hat x_i,\hat x_j\rangle\le \Pi(\bar x;\eta_i,\eta_j)$ because $x_{ij}\le\bar x$. For $\eta,\eta'\in[\underline q,1)$ the slope
\[
\mu(\eta,\eta')=-\frac{\partial \Pi}{\partial\eta}(\bar x;\eta,\eta')=\frac{\eta'-\bar x\eta}{(1-\eta^2)^{3/2}(1-\eta'^2)^{1/2}}
\]
is positive. It increases in $\eta'$, its derivative having the sign of $1-\bar x\eta\eta'$, and in $\eta$, its derivative having the sign of $3\eta\eta'-\bar x(1+2\eta^2)\ge3\eta \underline q-C_0(1+2\eta^2)$, which is concave in $\eta$ and positive at $\eta=\underline q$ and at $\eta=1$, by $3\underline q^2>C_0(1+2\underline q^2)$ and $\underline q>C_0$. Therefore
\begin{align*}
\mu&\ge\mu(\underline q,\underline q)=\frac{\underline q(1-\bar x)}{(1-\underline q^2)^2}\ge\frac{\underline q(1-C_0)}{(1-\underline q^2)^2}\ge\frac{L_+\alpha_0}{1-q'^2}&&\text{on }[\underline q,1)^2,\\
\mu&\le\mu(q',q')=\frac{q'(1-\bar x)}{(1-q'^2)^2}\le\frac{q'}{2(1-q'^2)^2}\le\frac{L_-\alpha_0}{1-q'^2}&&\text{on }[\underline q,q']^2,
\end{align*}
the second line because $\bar x\ge\frac12$. Move first each of $\eta_i,\eta_j$ that exceeds $q'$ down to $q'$, and then each one that is below $q'$ up to $q'$; during the second move both lie in $[\underline q,q']$. By the symmetry of $\Pi$ in $\eta,\eta'$ this gives
\[
\Pi(\bar x;\eta_i,\eta_j)\le \Pi(\bar x;q',q')-\frac{\alpha_0}{1-q'^2}\sum_{k=i,j}\min\{L_-(\eta_k-q'),L_+(\eta_k-q')\}\le \lambda+\frac{\alpha_0}{1-q'^2}(\epsilon_i+\epsilon_j),
\]
as $\Pi(\bar x;q',q')=\lambda+\alpha_0(u_i+u_j)/(1-q'^2)$. Suppose now that seven points have $x_{i*}>\underline q$, that all their terms are positive, and that $\sum\epsilon_i\le v'$ over them. Then $u'_i=\epsilon_i/v'$ has $\sum u'_i\le1$ and $\langle \hat x_i,\hat x_j\rangle\le \lambda+B(u'_i+u'_j)$ with $B=\alpha_0v'/(1-q'^2)$, and the proof of \cref{lem:counts}(a) for $(q',6,\alpha_0v')$, from~\eqref{eq:lij} on, gives a contradiction. Hence either a term vanishes, or $\sum\epsilon_i>v'$ and the sum is $7-\sum\epsilon_i/v'<6$.

For the last assertion, the numbers $u_i/S$ and the constant $\alpha_0S$ satisfy the hypotheses of \cref{lem:counts}; apply \cref{lem:counts}(b), and (a) with $v'/S$ in place of $v'$.
\end{proof}

\section{Proofs for \texorpdfstring{\cref{sec:stability}}{Section 5}}\label{sec:stability-bridge}

This appendix proves \cref{thm:bridge}, and, in \cref{sec:stability-certificates,sec:stability-lemmas}, \cref{prop:capture,prop:slices,lem:contraction}. Throughout it, except in these two subsections, $a=318/625$, $c_*=87/100$, and $W$ is a $(4,24,a)$ code. Its nearly antipodal pairs, the pairs $\{i,i'\}$ with $x_{ii'}<-c_*$, form a matching (\cref{sec:stability-ideas}), and $m\le12$ is their number. Every inner product not in a nearly antipodal pair lies in $[-c_*,a]$.

\looseness=-1
We show that a far code has $\mathcal F\ge1$, with $\mathcal H$ and $\mathcal F$ as in \cref{sec:stability-codes}, by cases on $m$ and, for $m=12$, on the total defect. The roots of $D_4$ form twelve opposite pairs, each of defect $0$, and $\mathcal F$ vanishes on them; they lie in the last row of the table below, the only row whose bound uses farness, and the other rows hold for every $(4,24,a)$ code. Each bound below is a rational number, proved by certificates described in \cref{sec:stability-certificates}, and printed rounded down.

The cases are these, with $\Sigma$ the sum of the defects (\cref{sec:stability-ideas}).
\begin{center}
\small\setlength{\abovetopsep}{3pt}
\begin{tabular}{llll}
\toprule
case&bound on $\mathcal F$&uses farness&proved in\\
\midrule
$m\le8$&$2.41$&no&\cref{sec:bridge-kernels}\\
$m=9$&$1.59$&no&\cref{sec:bridge-triangles}\\
$m=10$&$1.40$&no&\cref{sec:bridge-triangles}\\
$m=11$&$1.07$&no&\cref{sec:bridge-triangles}\\
$m=12$, $\Sigma\ge3/10$&$1.38$&no&\cref{sec:bridge-bounds}, one interval\\
$m=12$, $\Sigma\le3/10$&$1.11$&yes&\cref{sec:bridge-bounds}, boxes, with \cref{sec:bridge-gaps}\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of \cref{thm:bridge}]
Let $W$ be a far $(4,24,318/625)$ code. The rows of the table cover every case, as $m\le12$, and for $m=12$ each defect is below $0.13$, so that $\Sigma<39/25$. Each row is proved in the subsection it names, and the least of the bounds is $1.07$, for $m=11$. So $\mathcal F>1$.
\end{proof}

\subsection{Positive kernels}\label{sec:bridge-kernels}
For $k\ge1$ the matrix $(Z_k(x_{ij}))_{i,j}$ is positive semidefinite with unit diagonal (\cref{lem:positivity}(a)), so there are unit vectors $f_1,\dots,f_{24}$, depending on $k$, with $\langle f_i,f_j\rangle=Z_k(x_{ij})$, and
\begin{equation}\label{eq:zonal12}
\sum_{i<j}Z_k(x_{ij})=\frac12\Bigl(\Bigl\|\sum_if_i\Bigr\|^2-24\Bigr)\ge-12 .
\end{equation}

\needspace{2\baselineskip}
\begin{lemma}\label{lem:onevar}
Let $a'\le1$, $c\in\R$ and $c_1,\dots,c_{k_{\max}}\ge0$, and let $q$ be a function on $[-1,a']$ with $q\ge c+\sum_kc_kZ_k$ there. Then every $(4,24,a')$ code has $\sum_{i<j}q(x_{ij})\ge276c-12\sum_kc_k$.
\end{lemma}

\begin{proof}
Sum the inequality over the $276$ pairs and use~\eqref{eq:zonal12}, which holds for any $24$ unit vectors.
\end{proof}

For $m\le8$, \cref{lem:onevar} with $q=\mathcal H+\lambda\tilde u$, where $\lambda\ge0$ and $\tilde u$ is the indicator of $t<-c_*$, so that $\sum_{i<j}\tilde u(x_{ij})=m\le8$, gives $\mathcal F\ge276c-12\sum_kc_k-8\lambda$, and a certificate makes this at least the bound of the table.

\subsection{Triangles at a nearly antipodal pair}\label{sec:bridge-triangles}
Let $n=24-2m$. Sort the unordered pairs into four sets: $\mathsf A$, the $m$ nearly antipodal pairs; $\mathsf B$, two points of distinct nearly antipodal pairs ($2m(m-1)$ pairs); $\mathsf C$, a point of a nearly antipodal pair and an unmatched point ($2mn$ pairs); $\mathsf D$, two unmatched points ($n(n-1)/2$ pairs). Let $S_{\mathsf X}$ be the sum of $Z_k$ over the set $\mathsf X$, and let $F_{\mathsf M}$ and $F_{\mathsf U}$ be the sums of the vectors $f_i$ over the matched and over the unmatched points. Then $\|F_{\mathsf M}\|^2=2m+2S_{\mathsf A}+2S_{\mathsf B}$, $\|F_{\mathsf U}\|^2=n+2S_{\mathsf D}$, $\langle F_{\mathsf M},F_{\mathsf U}\rangle=S_{\mathsf C}$, and three families of nonnegative quantities are
\begin{equation}\label{eq:tests}
\|F_{\mathsf M}+vF_{\mathsf U}\|^2\ (v\in\R),\qquad\|F_{\mathsf U}\|^2,\qquad m\sum_{\{i,i'\}\in\mathsf A}\|f_i+f_{i'}\|^2-\|F_{\mathsf M}\|^2 ,
\end{equation}
the last by the Cauchy--Schwarz inequality. Each is a constant plus a combination of $S_{\mathsf A},\dots,S_{\mathsf D}$. Subtract from $\mathcal F=\sum_{\mathsf X}\mathcal H$ a nonnegative combination of them over several degrees $k$; this leaves a constant $C_0$ and, on each set, a polynomial residual $r_{\mathsf X}$, with $\mathcal F\ge C_0+\sum_{\mathsf X}\sum_{\text{pairs in }\mathsf X}r_{\mathsf X}$.

For a nearly antipodal pair with inner product $p$ and a further point with inner products $x,y$ to its two points, the Gram matrix of the three points is positive semidefinite, so $(y-px)^2\le(1-p^2)(1-x^2)$. Let $\Theta_{\mathsf X}(p)$ be the least value of $r_{\mathsf X}(x)+r_{\mathsf X}(y)$ over $x,y\in[-c_*,a]$ satisfying this. A pair of $\mathsf B$ is seen from each of its two nearly antipodal pairs, and a pair of $\mathsf C$ from one, so
\begin{equation}\label{eq:triangle}
\mathcal F\ge C_0+m\min_{p\in[-1,-c_*]}\bigl[r_{\mathsf A}(p)+(m-1)\Theta_{\mathsf B}(p)+n\Theta_{\mathsf C}(p)\bigr]+\frac{n(n-1)}2\min_{[-c_*,a]}r_{\mathsf D} .
\end{equation}
With the multipliers of a certificate, \eqref{eq:triangle} gives the bounds of the table for $m=9$, $10$ and~$11$.

\subsection{A perfect matching: defects and transversals}\label{sec:bridge-matching}
Let $m=12$, and write the nearly antipodal pairs as $\{i,i'\}$, with their defects $\varepsilon_i\in[0,0.13)$ (\cref{sec:stability-ideas}) sorted, $\varepsilon_0\le\dots\le\varepsilon_{11}$; so $\Sigma<39/25$. Put
\[
\kappa_a(\varepsilon)=a(1-\varepsilon)+\sqrt{(1-a^2)\varepsilon(2-\varepsilon)}\qquad(0\le\varepsilon\le1-a),
\]
so that $\kappa_a(\varepsilon)=\cos(\arccos a-\arccos(1-\varepsilon))$; as $0\le\arccos(1-\varepsilon)\le\arccos a$ there, $\kappa_a$ increases on $[0,1-a]$.

\needspace{2\baselineskip}
\begin{lemma}\label{lem:crosscap}
Let $w_i$ and $w_j$ lie in distinct nearly antipodal pairs, of defects $\varepsilon,\varepsilon'$. Then $x_{ij}\ge-\kappa_a(\min\{\varepsilon,\varepsilon'\})$ and $x_{ij}\ge-c_*$. In particular every such inner product is at least $-\kappa_a(\min\{\Sigma/2,\,0.13\})$, and at least $-\kappa_a(\varepsilon_{10})$.
\end{lemma}

\begin{proof}
Say $\varepsilon\le\varepsilon'$ and let $w_{i'}$ be the partner of $w_i$. Then $\langle w_{i'},w_j\rangle\le a$, so the angle from $-w_{i'}$ to $w_j$ is at most $\pi-\arccos a$, and the angle from $w_i$ to $-w_{i'}$ is $\arccos(1-\varepsilon)\le\arccos a$, as $\varepsilon<0.13<1-a$. By the triangle inequality for angles, $x_{ij}\ge-{\cos(\arccos a-\arccos(1-\varepsilon))}=-\kappa_a(\varepsilon)$. The bound $-c_*$ holds since $\{i,j\}$ is not a nearly antipodal pair. Finally $\min\{\varepsilon,\varepsilon'\}\le\Sigma/2$, and at most one pair, the one of defect $\varepsilon_{11}$, has defect above $\varepsilon_{10}$.
\end{proof}

Let $\Lambda$ be the line energy of a transversal (\cref{sec:stability-ideas}). Each of the $264$ \emph{cross pairs}, the pairs of points in distinct nearly antipodal pairs, lies in a quarter of the $2^{12}$ transversals, so the mean line energy is
\[
E=\frac14\sum_{\text{cross pairs}}\operatorname{dist}\bigl(x_{ij},\{-\tfrac12,0,\tfrac12\}\bigr)^2 ,
\]
and some transversal has $\Lambda\le E$.

Let $\tilde V$ be the $12\times4$ matrix of a transversal and $W'$ the matrix of the negatives of the partners, in the same order. A \emph{half-frame} is a $12\times4$ matrix $U$ whose rows are $12$ roots of $D_4$, one from each opposite pair, so that $U^tU=3I$; the labeling that sends the rows of $\tilde V$ to the rows of $U$ and the partners to their negatives sends the nearly antipodal pairs to opposite roots. Since $\|W'-\tilde V\|_F^2=\sum_i|w_i+w_{i'}|^2=2\Sigma$, for every $O\in O(4)$
\begin{equation}\label{eq:fullerror}
\|\tilde V-UO\|_F^2+\|W'-UO\|_F^2\le \Psi^2+\bigl(\Psi+\sqrt{2\Sigma}\bigr)^2,\qquad \Psi=\|\tilde V-UO\|_F .
\end{equation}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:farerror}
If $W$ is far, then $\sum_i|w_i-Qu_{\sigma(i)}|^2>3/4$ for every labeling $\sigma$ and every $Q\in O(4)$.
\end{lemma}

\begin{proof}
The sum is at least $t_\sigma(W)$. If $t_\sigma(W)\le3/4$, \cref{prop:capture}, whose hypothesis holds as the cap $a$ holds on all pairs, gives $t_\sigma(W)<0.0598<9/25$, so $d(W)\le3/5$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:gramframe}
Let $W$ and $\hat U$ be $24\times4$ matrices, the rows of $W$ unit vectors and those of $\hat U$ the roots of $D_4$ in some order. If $\Gamma=\|WW^t-\hat U\hat U^t\|_F^2\le36$, then $\min_{Q\in O(4)}\|W-\hat UQ\|_F^2\le6-\sqrt{36-\Gamma}$.
\end{lemma}

The proof is in \cref{sec:stability-lemmas}. A lemma of the same kind, with a different bound, is~\cite[Lemma~5.76]{BBMB26}.

Let $0<R^2\le3/4$ and, for $0<\bar\Sigma\le R^2/2$, put $t_0=\frac12(\sqrt{2R^2-2\bar\Sigma}-\sqrt{2\bar\Sigma})$ and $L_{\lim}=3t_0^2-t_0^4/2$. If $\Sigma\le \bar\Sigma$ and $\Psi^2\le t_0^2$, the right side of~\eqref{eq:fullerror} is at most $R^2$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:halfframe}
Let the rows of $\tilde V$ be unit vectors and $U$ a half-frame, and put $E_{\mathrm{all}}=\sum_{i<j}(\langle v_i,v_j\rangle-\langle u_i,u_j\rangle)^2$. If $E_{\mathrm{all}}\le9/2$, then $\min_O\|\tilde V-UO\|_F^2\le3-\sqrt{9-2E_{\mathrm{all}}}$. In particular $E_{\mathrm{all}}\le L_{\lim}$ implies $\min_O\|\tilde V-UO\|_F^2\le t_0^2$.
\end{lemma}

\begin{proof}
Apply \cref{lem:gramframe} to the $24$ rows $\pm v_i$ and $\pm u_i$: the squared Gram error is $8E_{\mathrm{all}}$ and the squared distance is twice $\|\tilde V-UO\|_F^2$. The second statement is $3-\sqrt{9-2E_{\mathrm{all}}}\le t_0^2\iff E_{\mathrm{all}}\le3t_0^2-t_0^4/2$ for $t_0^2\le3$.
\end{proof}

\subsection{Lower bounds on the line energy}\label{sec:bridge-gaps}
Here we bound from below, for a far code, the line energy $\Lambda$ of every transversal, the amount by which its inner products miss the values $-\frac12$, $0$, $\frac12$ taken by twelve roots, one from each opposite pair. Such a bound gives one on $E$, the mean of $\Lambda$ over the transversals, and that is how farness enters the bounds on $\mathcal F$ in \cref{sec:bridge-bounds}. Call a code \emph{within $R^2$ of the roots} if some labeling $\sigma$ sending the nearly antipodal pairs to opposite roots has $\sum_i|w_i-Qu_{\sigma(i)}|^2\le R^2$ for some $Q\in O(4)$; by \cref{lem:farerror}, a far code is not. Let $0<\bar\Sigma\le R^2/2$ and $0\le e\le13/50$. We call $e$ a \emph{gap} at $(\bar\Sigma,R^2)$ if every $(4,24,a)$ code with $m=12$ and $\Sigma\le\bar\Sigma$ that is not within $R^2$ of the roots has $\Lambda>e$ for every transversal. Then also $E>e$; in particular, a far code with $\Sigma\le \bar\Sigma$ has $E>e$. Gaps are proved as follows.

Let $c$ be an upper bound for $|x_{ij}|$ over the cross pairs; by \cref{lem:crosscap}, $c=\min\{c_*,\kappa_a(\bar\Sigma/2)\}$ will do (for $\bar\Sigma<0.26$; $c=c_*$ for $\bar\Sigma\ge0.26$), and $c\le c_*<3564/4096$. The \emph{rounding} of a $12\times12$ Gram matrix replaces each off-diagonal entry in $[-c,-\frac14]$, $[-\frac14,\frac14]$, $[\frac14,c]$ by $-\frac12$, $0$, $\frac12$ respectively, and an entry $\pm\frac14$, which lies in two of them, by either of their values.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:c26}
There is a list of $28$ symmetric $12\times12$ matrices with unit diagonal and off-diagonal entries in $\{-\frac12,0,\frac12\}$, one of which is, after a permutation and sign changes, the Gram matrix of $12$ roots, one from each opposite pair, such that the following holds. Every $12$ unit vectors of $\R^4$ with $|\langle v_i,v_j\rangle|\le3564/4096$ for $i\ne j$ and $\sum_{i<j}\operatorname{dist}(|\langle v_i,v_j\rangle|,\{0,\frac12\})^2\le13/50$ have a rounding equal, after a permutation and sign changes, to one of the $28$; if the sum is at most $18/100$, to one of $4$ of them.
\end{lemma}

The proof, a search with exact certificates, is in \cref{sec:stability-certificates}. We call the $28$ matrices the \emph{patterns}. For the $12$ vectors of a transversal the sum in the lemma is $\Lambda$. So to prove a gap it suffices to show, for each pattern $L$, that no Gram matrix $G$ of a transversal with entries in the \emph{cells} of $L$, the intervals that round to its entries, has $\Lambda=\frac12\|G-L\|_F^2\le e$. Two methods do this.

\emph{(i) Line tables.} A Gram matrix close enough to that of a half-frame puts the transversal, and with it the code, within $R^2$ of the roots, by \cref{lem:halfframe} and~\eqref{eq:fullerror}; the line tables show that every Gram matrix in the cells of a pattern with small $\Lambda$ is that close, or that there is none. For each pattern $L$, cap $c$ and bound $b$ on a list, the \emph{line tables} (\cref{sec:stability-certificates}) give either a certificate that no such $G$ has $\Lambda\le b$, or a half-frame $U_L$ and a number $X$ with $E_{\mathrm{all}}\le X$ for every such $G$ with $\Lambda\le b$. If $X+10^{-6}\le L_{\lim}$ for every pattern that they do not exclude at $(c,e)$, then $e$ is a gap at $(\bar\Sigma,R^2)$: a transversal with $\Lambda\le e$ would put the code within $R^2$ of the roots.

\emph{(ii) Exclusion with cuts.} Here $\Lambda$ is bounded below directly, over the Gram matrices of rank at most $4$ in the cells of $L$, by adding multiples of inequalities valid on them and completing a square. Let $\mathcal D(A)=\frac12\min\|G'-A\|_F^2$ over positive semidefinite $G'$ of rank at most $4$; if $A$ has eigenvalues $\mu_1\ge\dots\ge\mu_{12}$, then $2\mathcal D(A)=\sum_{l\le4}\min\{\mu_l,0\}^2+\sum_{l>4}\mu_l^2$. Let $\langle \Xi_t,G\rangle\le r_t$ be linear inequalities valid for the Gram matrices considered, and $Y$ a symmetric matrix; let $B$ be the matrix whose off-diagonal entries are the ends of the cells of $L$ chosen so that $Y_{ij}(G_{ij}-B_{ij})\le0$ on the cells, with $B_{ii}=1$. For $w_t\ge0$ and $M=Y+2\sum_tw_t\Xi_t$,
\begin{equation}\label{eq:lagrange}
\Lambda\ge\mathcal D\Bigl(L-\frac M2\Bigr)+\frac12\langle M,L\rangle-\frac18\|M\|_F^2-\frac12\langle Y,B\rangle-\sum_tw_tr_t ,
\end{equation}
since $\Lambda\ge\frac12\|G-L\|^2+\frac12\langle Y,G-B\rangle+\sum_tw_t(\langle \Xi_t,G\rangle-r_t)$ and completing the square gives $\frac12\|G-L\|^2+\frac12\langle M,G\rangle=\frac12\|G-(L-\frac M2)\|^2+\frac12\langle M,L\rangle-\frac18\|M\|^2$.

A pattern is excluded at $e$ when the right side of~\eqref{eq:lagrange} exceeds $e$. The valid inequalities are the following, for a code as in the definition of a gap, with the transversal written in the sign convention of its pattern, $w_i=\eta_iv_i$, $\eta_i=\pm1$.
\begin{enumerate}
\item \emph{Defect cuts.} If $|G_{ij}|=t>a$ then $x_{ij}=-t$, the partner $w_{i'}$ has $\langle w_{i'},w_j\rangle\le a$, and the triangle inequality for angles gives $\varepsilon_i\ge1-at-\sqrt{(1-a^2)(1-t^2)}$. For $b>a$ and $\theta\ge\sqrt{(1-a^2)/(1-b^2)}$ this gives $\varepsilon_i\ge(\theta b-a)t+1-\theta$ for all $t\in[0,1]$ (for $t\le a$ the right side is at most $0$). Writing $t=\operatorname{sgn}(L_{ij})G_{ij}$ on a cell with $L_{ij}\ne0$, using $\varepsilon_i\ge0\ge1-\theta$ on one with $L_{ij}=0$, and summing over distinct $i$, each with one $j$, gives a linear inequality on $G$ with right side $\bar\Sigma+\sum(\theta-1)$.
\item \emph{Far cuts.} For every half-frame $U$ with $G^0=UU^t$ and $C=L-G^0$: $E_{\mathrm{all}}=\Lambda+{\langle C,G-L\rangle}+\frac12\|C\|_F^2$, so by \cref{lem:halfframe} and~\eqref{eq:fullerror} the hypothesis in the definition of a gap gives $\langle C,G\rangle>L_{\lim}-e+\langle C,L\rangle-\frac12\|C\|_F^2$ whenever $\Lambda\le e$.
\end{enumerate}
Here $\mathcal D(A)$, at $A=L-\frac M2$ of~\eqref{eq:lagrange} (and at the matrix in~\eqref{eq:linetable} for the line tables), is bounded below from approximate eigenvectors of $A$, by Ostrowski's theorem and Weyl's inequality. Gaps proved by~(ii) are listed in \cref{sec:stability-certificates}.

\subsection{Bounds on $\mathcal F$ for a perfect matching}\label{sec:bridge-bounds}
On an interval $\Sigma\in[\Sigma_0,\Sigma_1]$ on which a gap gives $E>e$, we use, besides~\eqref{eq:tests}, the three inequalities $E-e>0$, $\Sigma-\Sigma_0\ge0$ and $\Sigma_1-\Sigma\ge0$, in which $\Sigma=\sum(1+x_{ii'})$ is a sum over the nearly antipodal pairs and $E$ a sum over the cross pairs. With nonnegative multipliers $z_k$, $w_E$, $w_{\mathrm{lo}}$, $w_{\mathrm{hi}}$, put
\begin{gather*}
r_{\mathsf A}(p)=\mathcal H(p)-\sum_kz_kZ_k(p)+(w_{\mathrm{hi}}-w_{\mathrm{lo}})(1+p),\\
r_{\mathsf B}(x)=\mathcal H(x)-\sum_kz_kZ_k(x)-\frac{w_E}4\operatorname{dist}\bigl(x,\{-\tfrac12,0,\tfrac12\}\bigr)^2 ,
\end{gather*}
and $C_0=-12\sum z_k+w_Ee+w_{\mathrm{lo}}\Sigma_0-w_{\mathrm{hi}}\Sigma_1$, with $\Theta_{\mathsf B}$ as before over $x,y\in[-\bar\kappa,a]$, where $\min\{c_*,\kappa_a(\min\{\Sigma_1/2,0.13\})\}\le\bar\kappa\le c_*$, so that every cross inner product lies in $[-\bar\kappa,a]$ by \cref{lem:crosscap}, as $\Sigma\le \Sigma_1$; we take $\bar\kappa=c_*$ when $\Sigma_1\ge0.26$ and a rational $\bar\kappa\ge\kappa_a(\Sigma_1/2)$ when $\Sigma_1<0.26$. In item~(c) the bound stated there takes the place of $\bar\kappa$. Of the three bounds below, (a) bounds all the nearly antipodal pairs by one minimum and all the cross pairs by another, (b) uses the order of the defects, and (c) adds a range for $\varepsilon_{10}$ to that of $\Sigma$. Bound (a) gives the bound for $\Sigma\ge3/10$, and (c), which builds on (b), the bound for $\Sigma\le3/10$.
\begin{enumerate}
\item \emph{One interval.} $\mathcal F\ge C_0+12\min_{[-1,-c_*]}r_{\mathsf A}+264\min_{[-\bar\kappa,a]}r_{\mathsf B}$. With $e=0$ on $[3/10,39/25]$ this gives the bound of the table for $\Sigma\ge3/10$.
\item \emph{Ordered ranks.} Assign the four cross pairs between nearly antipodal pairs $i<j$ (in the order of the defects) to $i$; they form two triangles based at pair $i$. Adding multipliers $\mu_l\ge0$ on $\varepsilon_{l+1}-\varepsilon_l\ge0$, with $o_i=\mu_i-\mu_{i-1}$ and $\mu_{-1}=\mu_{11}=0$,
\[
\mathcal F\ge C_0+\sum_{i=0}^{11}\tilde\phi_i(\varepsilon_i)\ge C_0+\sum_{i=0}^{11}\min_{\varepsilon\in[\underline\varepsilon_i,\overline\varepsilon_i]}\tilde\phi_i(\varepsilon),\qquad
\tilde\phi_i(\varepsilon)=r_{\mathsf A}(\varepsilon-1)+o_i\varepsilon+2(11-i)\Theta_{\mathsf B}(\varepsilon-1),
\]
where $\underline\varepsilon_i=\max\{0,(\Sigma_0-0.13(11-i))/(i+1)\}\le\varepsilon_i\le\overline\varepsilon_i=\min\{0.13,\Sigma_1/(12-i)\}$.
\item \emph{Boxes.} A \emph{box} is the set of codes with $\Sigma\in[\Sigma_0,\Sigma_1]$ and $\varepsilon_{10}\in[l,u]$. On a box we bound $\mathcal F$ below by a minimum over the bins of the twelve defects, which keeps both their order and the range of their sum. Let $I_i\subseteq[\underline\varepsilon_i,\overline\varepsilon_i]$ be intervals that contain $\varepsilon_i$ for every code in the box, with $I_{10}\subseteq[l,u]$; if one is empty, no code lies in the box. Every cross inner product is at least $-\kappa_a(\max I_{10})$ (\cref{lem:crosscap}). Group the defects into bins of width $\delta=1/2000$, and let $g_i=\lfloor\varepsilon_i/\delta\rfloor$ be the bin of $\varepsilon_i$; the $g_i$ are nondecreasing and $\lfloor\Sigma_0/\delta\rfloor-12\le\sum g_i\le\lfloor\Sigma_1/\delta\rfloor$. Let $\gamma_i(g)$ be a lower bound for $\tilde\phi_i$ (item~(b), with $\bar\kappa=\kappa_a(\max I_{10})$) on $[g\delta,(g+1)\delta)\cap I_i$, or $+\infty$ if this is empty. Then $\tilde\phi_i(\varepsilon_i)\ge\gamma_i(g_i)$ for every $i$, so by the first inequality of item~(b), $\mathcal F\ge C_0+\min\sum_i\gamma_i(g_i)$, the minimum over nondecreasing integer sequences with that range of sums.
\end{enumerate}

For $\Sigma\le3/10$, the boxes of item~(c) on the thirty intervals $[j/100,(j+1)/100]$, $0\le j<30$, with gaps at $R^2=3/4$ proved by~(i) or~(ii) for the boxes with $e>0$, give the bound of the table for $\Sigma\le3/10$.

\subsection{Certificates for \texorpdfstring{\cref{sec:stability}}{Section 5}}\label{sec:stability-certificates}

\begin{proof}[Proof of \cref{prop:capture}]
Three certificates exclude $49/100\le t_\sigma(W)\le3/4$; then forty-eight identities exclude $9/25\le t_\sigma(W)\le49/100$, and three more, along $\rho=3/5,9/20,3/10$, bring $t_\sigma(W)$ below $0.0598$.

\emph{The range $t_\sigma(W)\le49/100$.} After a best rotation write $w_i=u_i+e_i$, $\alpha_i=|e_i|^2$, $t=\sum\alpha_i$, $\mathcal E_{ij}=\langle e_i,e_j\rangle$, and let $\tau_i$ be the part of $e_i$ orthogonal to $u_i$. Each bound on $t$ in this range comes from an identity, in the coordinates $\xi=(1,\tau,\alpha,\mathcal E)$, whose right side is nonnegative under the hypotheses except for its quadratic form $\xi^tN\xi$, which is nonnegative up to a small shift $\hat s$:
\begin{multline*}
\gamma-t=\xi^tN\xi+\sum M_{kl}F_kF_l+\sum_kF_k\langle\mathcal E,\tilde Z_k\rangle+\sum_oc_o\sum_{\{i,j\}\in o}(\alpha_i\alpha_j-\mathcal E_{ij}^2)\\
+(\text{multiples of the relations between }\tau,\alpha,\mathcal E),
\end{multline*}
where the $F_k$ are the following linear forms, nonnegative under the hypotheses:
\begin{itemize}
\item the $96$ forms $318/625-\langle w_i,w_j\rangle$ on adjacent labels;
\item for an index $i_0$ of largest $\alpha_{i_0}$, carried to a fixed label by an element of $W(F_4)$, which preserves adjacency and opposition, the forms $\alpha_{i_0}-\alpha_j$, $\overline\alpha-\alpha_{i_0}$, $\alpha_{i_0}-\underline\alpha$ and $24\alpha_{i_0}-t$ on a cell $\underline\alpha\le\alpha_{i_0}\le\overline\alpha$;
\item lower and upper bounds $t_{\mathrm{lo}}\le t\le\rho^2$ on $t$;
\item in the three identities below that lower a bound $t\le\rho^2$, the form $\rho^2-\sum(1+\langle w_i,w_{i'}\rangle)$ over the twelve opposite pairs, nonnegative as the sum is at most $t\le\rho^2$;
\item for opposite labels the partner forms $\min\{\rho^2,2\overline\alpha\}-\frac12(\alpha_i+\alpha_{i'})-\mathcal E_{ii'}$,\newline as $\frac12|e_i+e_{i'}|^2\le\alpha_i+\alpha_{i'}$;
\item the forms $\alpha_i+\alpha_j\pm2\mathcal E_{ij}=|e_i\pm e_j|^2$, and the constant $1$.
\end{itemize}
The index $o$ runs over the $23$ orbits of the unordered pairs $\{i,j\}$, $i\ne j$, under the $48$ elements of $W(F_4)$ that fix the label of $i_0$. The relations are $\alpha_i=|\tau_i|^2+\frac14\alpha_i^2$ and $\mathcal E_{ij}=\langle e_i,e_j\rangle$ for $i<j$, with $e_i=\tau_i-\frac12\alpha_iu_i$, as $|w_i|=1$; each is multiplied by a rational constant of either sign. Each $\tilde Z_k$ is a symmetric rational $24\times24$ matrix, and $\langle\mathcal E,\tilde Z_k\rangle=\sum_{i,j}(\tilde Z_k)_{ij}\mathcal E_{ij}$, with $\mathcal E_{ii}=\alpha_i$. In each identity $M\ge0$ and $c\ge0$ entrywise, $\tilde Z_k\succeq0$, and $N+\hat sI\succeq0$ for $\tau$ in the tangent displacements ($\langle\tau_i,u_i\rangle=0$) orthogonal to the rotations, the other coordinates free. So each identity proves $t\le\gamma+\hat s(1+\rho^2+\rho^4)$ for $t\le\rho^2$. Forty-eight identities, on cells that cover the range, exclude $9/25\le t\le49/100$; three more give $t\le\rho^2\Rightarrow t\le\rho'^2$ along $\rho=3/5,9/20,3/10$, the last with $t<0.0598$. The shift $\hat s$ is $1/2000$ in the forty-eight identities and $1/200$ in the three.

\emph{The range $49/100\le t_\sigma(W)\le3/4$.} These certificates work at the second level of the moment relaxation in $90$ coordinates, the $24$ normal and $66$ tangential components of the displacements $e_i$ in orthonormal rational frames at the roots that remain when the six stationarity equations of the rotation are solved. A certificate gives a sum $\mathcal Q$ of squares, of $t-t_{\mathrm{lo}}$ and $t_{\mathrm{hi}}-t$ times sums of squares, and of nonnegative multiples of products of two of $t-t_{\mathrm{lo}}$, $t_{\mathrm{hi}}-t$ and the $96$ forms $318/625-\langle w_i,w_j\rangle$ on adjacent labels, so that $\mathcal Q\ge0$ on every configuration that satisfies the hypotheses with $t_{\mathrm{lo}}\le t\le t_{\mathrm{hi}}$. It also gives a number $\nu$ and a symmetric matrix $R$ with $\nu-\mathcal Q=m^tRm$ on the variety of unit vectors at a stationary rotation. Here $m$ is the vector of monomials of degree at most $2$ in the $90$ coordinates other than the squares $n_i^2$ of the normal components $n_i=\langle e_i,u_i\rangle$, which $|w_i|=1$ reduces by $n_i^2=-2n_i-|\tau_i|^2$.

For positive numbers $\hat d_k$, $|m^tRm|\le\sum_k\bigl(\sum_l|R_{kl}|\hat d_l/\hat d_k\bigr)m_k^2$, since $2|m_km_l|\le(\hat d_l/\hat d_k)m_k^2+(\hat d_k/\hat d_l)m_l^2$; and the squares of the monomials of degree $j$ add up to at most $t^j$, each coordinate being an orthonormal frame coordinate of some $e_i$. So a certificate with $\nu+\sum_{j=0}^2t_{\mathrm{hi}}^j\max_{\deg m_k=j}\sum_l|R_{kl}|\hat d_l/\hat d_k<0$ for some positive vector $\hat d$ excludes $t_{\mathrm{lo}}\le t\le t_{\mathrm{hi}}$. Three certificates exclude $[49/100,1521/2500]$, $[1521/2500,289/400]$ and $[289/400,3/4]$.
\end{proof}

\begin{proof}[Proof of \cref{prop:slices}]
In this proof $a=1003/2000$. A certificate is an identity that writes $\phi\mathcal F-\mathcal F^2$, up to small residuals, as a constant at most $V$ minus a sum of terms that are nonnegative on every $(4,24,a)$ code: a kernel term, sums of squares, multiples of polynomials $e_q$ whose sums vanish, and a nonnegative multiple of a polynomial $\Omega$ whose sum is nonnegative. For a finite set $\mathcal C\subset S^3$ let $\mathbf 1$ be the vector indexed by the subsets of $\mathcal C$ of size at most $2$ with all entries $1$. A kernel $K$ on such subsets, invariant under $O(4)$ and given by positive semidefinite blocks as in~\cite[\S4]{dLLdMK24}, satisfies
\[
0\le\langle K,\mathbf 1\mathbf 1^t\rangle=K(\emptyset,\emptyset)+\sum_{S\subseteq \mathcal C,\,1\le|S|\le4}\mathcal A_2K(S),
\]
where $\mathcal A_2K(S)$ is a polynomial in the inner products of the points of $S$~\cite[Proposition~2.3]{dLLdMK24}.

Since the code has exactly $24$ points, the block of the trivial representation may carry a free rational vector $\mathbf b$: it is replaced by $0\oplus\hat D+v_N\mathbf b^t+\mathbf b\,v_N^t$, where the $0$ is the row and column of the index $(0,0,0)$ of the empty set, $\hat D\succeq0$ is indexed by the other tuples, and $v_N=-Ne_{(0,0,0)}+e_{(1,0,0)}$, $N=24$, with $(1,0,0)$ the index of the singletons. For $|J|\le2$ let $\psi(J)$ be the vector of the equivariant functions of~\cite[\S2.3]{dLLdMK24} for the trivial representation: its entry at $(0,0,0)$ is $1$ if $J=\emptyset$, at $(1,0,0)$ it is $1$ if $|J|=1$, at $(2,j,0)$ it is $\langle x,y\rangle^j$ if $J=\{x,y\}$, and its other entries vanish. Then $\bar\psi=\sum_{|J|\le2}\psi(J)$, over the subsets of $\mathcal C$, has $v_N^t\bar\psi=|\mathcal C|-N$, so the added terms contribute $2(|\mathcal C|-N)\,\mathbf b^t\bar\psi=0$.

The certificate gives the blocks, sums of squares on the cells $[-1,-\frac34]$, $[-\frac34,-\frac14]$, $[-\frac14,\frac14]$, $[\frac14,a]$ and on the triple and quadruple domains, and rational multipliers $y_q$ and $\lambda_\Omega\ge0$ of polynomials $e_q$ and $\Omega$ in the inner products of the points of a set $S$ of one to four points, which satisfy, over the subsets $S$ of every $24$-point code,
\[
\sum_Se_q(S)=0,\qquad\sum_S\Omega(S)=\Bigl\|\sum_iw_i\Bigr\|^2\sum_{i<j}\tilde p(\langle w_i,w_j\rangle)\ge0,
\]
where $\tilde p(t)=T_5\bigl(\frac{2t+1-\beta}{1+\beta}\bigr)^2$, $T_5$ is the Chebyshev polynomial of the first kind and $\beta=241/441$; and
\[
\Omega(S)=\begin{cases}(24+2x)\,\tilde p(x)&\text{on a pair},\\[2pt]
2\sum_{l\ne l'}x_l\,\tilde p(x_{l'})&\text{on a triple},\\[2pt]
2\sum_{\{l,l'\}}\bigl(x_l\,\tilde p(x_{l'})+x_{l'}\,\tilde p(x_l)\bigr)&\text{on a quadruple},\end{cases}
\]
where $x$ and the $x_l$ are the inner products of the points of $S$, and the last sum runs over the three pairs $\{l,l'\}$ of opposite edges. Each $e_q$ comes from a polynomial $g$ symmetric in the inner products of $k$ points, $k=2$ or $3$: $e_q(S)$ is the sum of $g$ over the $k$-point subsets of $S$ when $|S|=k+1$, it is $-(24-k)\,g(S)$ when $|S|=k$, and it is $0$ otherwise. So $\sum_Se_q(S)=0$, since each $k$-point subset of a $24$-point set lies in exactly $24-k$ of its $(k+1)$-point subsets. The polynomials $g$, Chebyshev polynomials of $\frac{2x+1-a}{1+a}$ on pairs and symmetrized products of them on triples, are listed in the deposit~\cite{Record}.

The residuals $r_k=\bar c_k-(\mathcal A_2K)_k-\mathrm{SOS}_k-\sum_qy_qe_{q,k}-\lambda_\Omega\Omega_k$, where $\bar c_2=-(\phi \mathcal H-\mathcal H^2)$ on pairs, $\bar c_3=2[\mathcal H(x_1)\mathcal H(x_2)+\mathcal H(x_1)\mathcal H(x_3)+\mathcal H(x_2)\mathcal H(x_3)]$ on triples, $\bar c_4=2[\mathcal H(x_1)\mathcal H(x_6)+\mathcal H(x_2)\mathcal H(x_5)+\mathcal H(x_3)\mathcal H(x_4)]$ on quadruples and $\sum_S\bar c(S)=-(\phi\mathcal F-\mathcal F^2)$, are bounded by the sums $\bar\varepsilon_k$ of the absolute values of their coefficients, the pair residual on each cell written in the affine coordinate that maps the cell onto $[-1,1]$ and the others in the inner products themselves, so that every monomial has absolute value at most $1$ on its domain; and then
\[
\phi\mathcal F-\mathcal F^2\le\phi\mathcal F-\mathcal F^2+\lambda_\Omega\sum_S\Omega(S)\le K(\emptyset,\emptyset)+24\bar\varepsilon_1+\tbinom{24}2\max_{\mathrm{cells}}\bar\varepsilon_2+\tbinom{24}3\bar\varepsilon_3+\tbinom{24}4\bar\varepsilon_4 .
\]
The identity yields a value at most $V$: in the three certificates the right side is $1.98197\ldots$, $12.25473\ldots$ and $148.70194\ldots$, against $V=2$, $25/2$ and $150$.

The kernel degrees are $(14,16)$: the blocks of the kernel are those of the representations $\lambda=(l_1,l_2)$ with $l_1+l_2\le14$, and the pair rows of a block are those with $l_1+l_2+2j\le16$; in each certificate the blocks of the kernel, with $\hat D$ for the trivial representation, and those of the sums of squares are positive definite. The kernel polynomials are assembled from the blocks and the zonal polynomials of~\cite[\S3.3]{dLLdMK24}. The $490$ zonal polynomials of the certificates come from the setup of~\cite{BBMB26}; a program in the deposit~\cite{Record} derives each of them again from the definition~\cite[(3.1)]{dLLdMK24}, for the Haar measure of total mass $1$ on $O(4)$, in exact rational arithmetic, and finds the same polynomial.
\end{proof}

\begin{proof}[Proof of \cref{lem:c26}]
The proof enumerates roundings of $k=1,\dots,12$ vectors. Removing from $k$ vectors one whose pairs carry the largest part of the line energy leaves line energy at most $\frac{k-2}k$ times the old one, so the first $k$ vectors of a suitable order have line energy at most $\frac{13}{50}\cdot\frac{k(k-1)}{132}$. A candidate rounding of $k$ vectors is discarded when every positive semidefinite matrix of rank at most $4$ is farther from it than this bound, or when a bound of the form~\eqref{eq:lagrange} with $M=Y$ exceeds it; the lower bounds for $\mathcal D$ come from the eigenvalues, enclosed as described in \cref{sec:certificates}. One representative is kept up to permutations and sign changes, and every discard is certified. With $18/100$ in place of $13/50$ the search ends with $4$ patterns. The $28$ patterns and the $4$ are listed in the deposit~\cite{Record}. Twelve roots, one from each opposite pair, have inner products $0$ and $\pm\frac12$, so the sum in the lemma is $0$ and their Gram matrix is its own rounding; it is therefore among the $4$.
\end{proof}

The proof of \cref{thm:bridge} uses three further kinds of certificate: the line tables of method~(i) and the gaps of method~(ii) in \cref{sec:bridge-gaps}, and the bounds on $\mathcal F$ of its cases.

\emph{Line tables.} For each of the ten pairs $(c,b)$ that the boxes use, namely $c=2458/4096$ with $b=26/100$, and $c=3564/4096$ with $b=7/100$ and with $b=10/100,11/100,\dots,17/100$, and each pattern $L$ (if $b\le0.18$, one of the $4$ patterns of \cref{lem:c26} at $18/100$; otherwise one of the $28$), the table gives either a Lagrangian bound~\eqref{eq:lagrange} above $b$, or a half-frame $U_L$, recorded with the pattern, and an upper bound $X$ on $E_{\mathrm{all}}$ against $U_L$ over the Gram matrices of rank at most $4$ in the cells of $L$ with $\Lambda\le b$. The bound $X$ comes from the inequality, for $\mu>1$ and symmetric $Y$,
\begin{equation}\label{eq:linetable}
E_{\mathrm{all}}\le-(\mu-1)\mathcal D\Bigl(\frac{\mu L-G^0-Y/2}{\mu-1}\Bigr)+\frac{\|\mu L-G^0-Y/2\|^2}{2(\mu-1)}+\frac12\|G^0\|^2-\frac\mu2\|L\|^2+\mu b+\frac12\langle Y,B\rangle .
\end{equation}
It holds on these matrices, with $G^0=U_LU_L^t$ and $B$ as in~(ii) of \cref{sec:bridge-gaps}: add $\mu(b-\Lambda)\ge0$ and $\frac12\langle Y,B-G\rangle\ge0$ to $E_{\mathrm{all}}=\frac12\|G-G^0\|_F^2$ and complete the square in $G$; the square term is at most the first term on the right, as $G$ has rank at most $4$. For the pattern equal to $U_LU_L^t$, $E_{\mathrm{all}}=\Lambda\le b$.

\emph{Gaps by exclusion.} Each gap $e$ at $(\bar\Sigma,R^2)$ that is used is proved by a certificate of the form~\eqref{eq:lagrange} with the cuts of~(ii) for each pattern except the one equal to the Gram matrix of a half-frame, which is excluded directly, since for it $E_{\mathrm{all}}=\Lambda\le e\le L_{\lim}$ (\cref{lem:halfframe} and~\eqref{eq:fullerror}). The gaps so proved are, at $R^2=3/4$, $e=0.26$, $0.23$, $0.21$, $0.19$, $0.18$ and $0.08$ at $\bar\Sigma=1/25$, $1/20$, $3/50$, $17/200$, $19/200$ and $23/100$.

\emph{Bounds on $\mathcal F$.} For each case of the proof of \cref{thm:bridge}, the certificate gives the multipliers and a lower bound for each minimum of one, two or three variables. Each bound comes from Bernstein coefficients on subintervals, or from the values on a grid and a bound on the second derivative.

\subsection{Proofs of \texorpdfstring{\cref{lem:gramframe,lem:contraction}}{Lemmas D.4 and 5.9}}\label{sec:stability-lemmas}

\begin{proof}[Proof of \cref{lem:gramframe}]
Replacing $\hat U$ by $\hat UQ_0$ for a suitable $Q_0\in O(4)$, which changes neither $\hat U\hat U^t$ nor the minimum, we may assume that $M=\hat U^tW$ is symmetric positive semidefinite, with eigenvalues $m_1,\dots,m_4\ge0$; then the minimum is $t=48-2\sum m_i$. Since $\hat U^t\hat U=6I$, $\Theta=\hat U\hat U^t/6$ is the orthogonal projection onto the column space of $\hat U$; with $R=(I-\Theta)W$ we have $W=\hat UM/6+R$ and $W^tW=M^2/6+S$, $S=R^tR\succeq0$. Then
\[
\Gamma=\|M^2/6+S\|_F^2-2\|M\|_F^2+144 .
\]
In an eigenbasis of $M$ let $S_{ii}\ge0$ be the diagonal entries of $S$, $r=\sum S_{ii}=\|R\|_F^2$ and $a_i=6-m_i^2/6$. Dropping the off-diagonal part of the first square gives $\Gamma\ge\sum_i[12S_{ii}+(a_i-S_{ii})^2]=12r+E^2$ with $E^2=\sum(a_i-S_{ii})^2$. As $\operatorname{tr}W^tW=24$, $\sum a_i=r$; and $2(6-m_i)=a_i+6a_i^2/(6+m_i)^2$, so that
\[
t=r+6\sum_i\frac{a_i^2}{(6+m_i)^2}.
\]
With $\varphi(a)=2(6-\sqrt{36-6a})$, the factor $6/(6+m)^2=(\varphi(a)-a)/a^2$ increases in $a$. Each $a_i\le r+E=:A$ and $\sum a_i^2\le A^2$; from $12r+E^2\le\Gamma\le36$ we get $E\le\sqrt\Gamma\le6$ and $A\le\sqrt\Gamma\le6$, so $\varphi(A)$ is real and $t\le\varphi(r+E)-E\le\sup_{0\le E\le\sqrt\Gamma}\bigl[\varphi\bigl((\Gamma-E^2)/12+E\bigr)-E\bigr]$. The bracket increases up to $E_*=6-\sqrt{36-\Gamma}$ and decreases after it, and its value at $E_*$ is $E_*$.
\end{proof}

\begin{proof}[Proof of \cref{lem:contraction}]
First fix a unit vector $\omega$ and $0<\tau\le1$, and move every point $y\ne\omega$ along the shortest great circle from $-\omega$ through $y$, multiplying its angle from $-\omega$ by $\tau$ (so $-\omega$ stays fixed). Then $\ell(\omega,y)$ becomes $\tau\ell(\omega,y)+(1-\tau)\pi$; for any two moved points the new angle is at least $\tau$ times the old one; and each point moves by an angle at most $(1-\tau)\pi$. For the second statement let the two points have angles $b,b'$ from $-\omega$ and let $\gamma$ be the cosine of the angle between their great circles at $-\omega$. Their cosine is $\frac{1+\gamma}2\cos(b-b')+\frac{1-\gamma}2\cos(b+b')$, and after the move it is the same expression with $\tau b,\tau b'$. The function $g(x)=\cos(\tau\arccos x)$ is concave on $[-1,1]$, since $g'(\cos\theta)=\tau\sin(\tau\theta)/\sin\theta$ increases in $\theta\in(0,\pi)$, because $\theta\cot\theta$ decreases there; and for $b+b'>\pi$, $\cos(\tau(b+b'))\le\cos(\tau(2\pi-b-b'))$, as their difference is $-2\sin(\tau\pi)\sin(\tau(b+b'-\pi))\le0$. So the new cosine is at most $\frac{1+\gamma}2g(\cos(b-b'))+\frac{1-\gamma}2g(\cos(b+b'))\le g(\text{old cosine})$, which is the claim. In particular distinct points stay distinct.

Now apply this successively with $\omega$ the current position of $y_1$, then of $y_2$, and so on, with factors $\tau_i=(1+\mu_{i-1}\eta_i/\pi)^{-1}$, where $\mu_0=1$ and $\mu_i=\mu_{i-1}\tau_i$. Then $1/\mu_i=1/\mu_{i-1}+\eta_i/\pi$, so $1/\mu_{i-1}=1+\eta'/\pi$ with $\eta'=\eta_1+\dots+\eta_{i-1}$, and $\tau_i=(1+\eta'/\pi)/(1+(\eta'+\eta_i)/\pi)$; also $(1-\tau_i)\pi=\mu_i\eta_i$. By induction on $i$, after the $i$-th step the angle between the points of indices $j\ne j'$ is at least $\mu_i\bigl(\ell(y_j,y_{j'})+\sum_{l\in\{j,j'\},\,l\le i}\eta_l\bigr)$: a pair not containing $i$ gains the factor $\tau_i$, and a pair containing $i$ becomes $\tau_i$ times its old angle plus $(1-\tau_i)\pi=\mu_i\eta_i$. At the end $\mu_n=1/(1+\eta/\pi)$, which gives the first claim. Each point moves at step $l$ by an angle at most $(1-\tau_l)\pi=\mu_l\eta_l\le \eta_l$, which gives the second.
\end{proof}

\section{The remaining pairs}\label{app:remaining}

This appendix proves the rows of \cref{tab:cases} that send the reader here, in the notation of \cref{sec:cases}. Besides certificates of \cref{thm:marked}, two devices recur. A ladder climbs one outer point at a time, omitting the outer point of largest norm when that norm is large (\cref{lem:removal}); ladders give the bounds of \cref{lem:ladders} for $21$, $22$ and $23$ inner points (\cref{sec:cases-other,sec:cases-22}). Slices cut the range of a norm into pieces with constants of their own: those of \cref{lem:onepole}(a), listed in \cref{tab:241} and used in \cref{sec:cases-25,sec:cases-2624}, and those of the case $(26,24)$, each closed by a certificate (\cref{sec:cases-2624}). The pairs of \cref{sec:cases-G} are closed with the larger weight $G$, which suffices as $K_1\le G$, and the radial bound of \cref{sec:cases-radial} uses polynomials in the norms in place of marks.

\begin{table}[ht]
\centering
\caption{The $39$ slices of \cref{lem:onepole}(a), which cover $[2.115246,2.493552]$. The pole has norm in $[\underline R,R]$, where $\underline R$ is the $R$ of the previous slice and $\underline R=2.115246$ for the first. The numbers $\bar u$, $a$, $b$ are exact; the rows satisfy~\eqref{eq:polehyp}.}\label{tab:241}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{ccccc@{\hspace{1.2em}}ccccc}
\toprule
$R$&$d$&$\bar u$&$a$&$b$&$R$&$d$&$\bar u$&$a$&$b$\\
\midrule
$2.135$&$0.236416$&$0.487494$&$0.059104$&$0.048061$&$2.370$&$0.064032$&$1$&$0.016008$&$0.008218$\\
$2.150$&$0.218954$&$0.526370$&$0.054739$&$0.043427$&$2.374$&$0.059748$&$1$&$0.014937$&$0.007587$\\
$2.170$&$0.206140$&$0.559090$&$0.051535$&$0.039539$&$2.379$&$0.057904$&$1$&$0.014476$&$0.007263$\\
$2.185$&$0.189656$&$0.607685$&$0.047414$&$0.035457$&$2.385$&$0.055644$&$1$&$0.013911$&$0.006876$\\
$2.200$&$0.177742$&$0.648412$&$0.044436$&$0.032375$&$2.398$&$0.053468$&$1$&$0.013367$&$0.006397$\\
$2.215$&$0.166216$&$0.693376$&$0.041554$&$0.029484$&$2.410$&$0.049332$&$1$&$0.012333$&$0.005720$\\
$2.230$&$0.152896$&$0.753788$&$0.038224$&$0.026398$&$2.420$&$0.045780$&$1$&$0.011445$&$0.005168$\\
$2.240$&$0.142570$&$0.808386$&$0.035643$&$0.024169$&$2.430$&$0.043004$&$1$&$0.010751$&$0.004724$\\
$2.250$&$0.137371$&$0.838984$&$0.034343$&$0.022860$&$2.440$&$0.040396$&$1$&$0.010099$&$0.004315$\\
$2.260$&$0.129920$&$0.887104$&$0.032480$&$0.021218$&$2.445$&$0.037944$&$1$&$0.009486$&$0.003994$\\
$2.270$&$0.123391$&$0.934042$&$0.030848$&$0.019772$&$2.450$&$0.036776$&$1$&$0.009194$&$0.003816$\\
$2.280$&$0.117536$&$0.980552$&$0.029384$&$0.018474$&$2.455$&$0.034516$&$1$&$0.008629$&$0.003528$\\
$2.292$&$0.110884$&$1$&$0.027721$&$0.017009$&$2.460$&$0.032340$&$1$&$0.008085$&$0.003256$\\
$2.303$&$0.102946$&$1$&$0.025737$&$0.015422$&$2.466$&$0.030236$&$1$&$0.007559$&$0.002989$\\
$2.313$&$0.095957$&$1$&$0.023990$&$0.014063$&$2.470$&$0.027844$&$1$&$0.006961$&$0.002717$\\
$2.322$&$0.089887$&$1$&$0.022472$&$0.012911$&$2.474$&$0.026620$&$1$&$0.006655$&$0.002566$\\
$2.332$&$0.084640$&$1$&$0.021160$&$0.011888$&$2.480$&$0.024748$&$1$&$0.006187$&$0.002340$\\
$2.342$&$0.079044$&$1$&$0.019761$&$0.010849$&$2.484$&$0.022596$&$1$&$0.005649$&$0.002109$\\
$2.35194$&$0.073628$&$1$&$0.018407$&$0.009872$&$2.493552$&$0.021168$&$1$&$0.005292$&$0.001916$\\
$2.361$&$0.068498$&$1$&$0.017125$&$0.008986$&&&&&\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Twenty-one and twenty-three inner points}\label{sec:cases-other}

We prove the following lemma, whose ladders are in \cref{tab:ladders}; its part~(b) is used in \cref{sec:cases-22}.

\needspace{6\baselineskip}
\begin{lemma}\label{lem:ladders}
Let $Y$ have $N$ inner and $m$ outer points, and let $R_m$ and $\eta_m$ be as in \cref{tab:ladders}.
\begin{enumerate}
\item If $N=21$ and $5\le m\le9$, then $\sum K_1<24-\eta_m$.
\item If $N=22$ and $6\le m\le9$ and all outer norms are at most $R_m$, then $\sum K_1<24-\eta_m$.
\item If $N=23$ and $3\le m\le8$, then $\sum K_1<24-\eta_m$.
\end{enumerate}
\end{lemma}

\begin{table}[ht]
\centering
\caption{The ladders of \cref{lem:ladders}. For $m$ outer points, all of norm at most $R_m$, a certificate gives $\sum K_1<24-\eta_m$. For $N=23$, $d_m$ is the step of \cref{lem:steps} for the inner points.}\label{tab:ladders}
\begin{tabular}{rrclll}
\toprule
$N$&$m$&pair&$R_m$&$\eta_m$&$d_m$\\
\midrule
$21$&$5$&$(26,21)$&&$0.22314$&\\
$21$&$6$&$(27,21)$&$2.425$&$0.1416$&\\
$21$&$7$&$(28,21)$&$2.45$&$0.08042$&\\
$21$&$8$&$(29,21)$&$2.470$&$0.03345$&\\
$21$&$9$&$(30,21)$&$2.492$&$0.00008$&\\
\midrule
$22$&$6$&$(28,22)$&$2.485$&$0.0622$&\\
$22$&$7$&$(29,22)$&$2.500$&$0.0332$&\\
$22$&$8$&$(30,22)$&$2.517$&$0.01265$&\\
$22$&$9$&$(31,22)$&$2.535$&$0.00008$&\\
\midrule
$23$&$2$&$(25,23)$&&$0.097398$&\\
$23$&$3$&$(26,23)$&$2.455$&$0.039$&$0.284066$\\
$23$&$4$&$(27,23)$&$2.520$&$0.0195$&$0.510426$\\
$23$&$5$&$(28,23)$&$2.545$&$0.0105$&$0.759886$\\
$23$&$6$&$(29,23)$&$2.556$&$0.0054$&$1.016693$\\
$23$&$7$&$(30,23)$&$2.563$&$0.0025$&$1.277182$\\
$23$&$8$&$(31,23)$&$2.566$&$0.00008$&$1.535100$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
For $N=21$ or $22$ and $m=6,\dots,9$, the system excluded when all outer norms are at most $R_m$ is that of \cref{lem:chord}, with class~$0$ the $N$ inner points in the window $[2,2.11525]$, class~$1$ the $m$ outer points in $[2.115246,R_m]$, and $\sigma=\eta_m$, so that $T=mK_1(2.115246)+N-24+\eta_m$. For each of these $m$, $T$ exceeds both $1-K_1(2.11525)=0.37202\ldots$ and $K_1(2.115246)-K_1(R_m)$, so no window is shortened, and $NA_0>1$. So, by \cref{lem:chord}, if $\sum K_1\ge24-\eta_m$ the directions and marks solve $(\mathcal S)$, and a certificate excludes this. The certificates for $N=21$ and $N=22$ use $b=(0.5,0.528812,0.553)$ in place of $\kappa(a_r,a_s)$, and numbers $\bar u_r\ge\min\{1,A_r\}$ and $w_{rs}$ at least those of \cref{sec:engine-chord}; those for $N=22$ also use the first cap of~\eqref{eq:caps}, with $\kappa(v_r,v_s)$ rounded up. This proves~(b), and for $N=21$ it gives the bound the ladder needs at $m=6,\dots,9$.

(a) The ladder for $N=21$ starts from $\eta_5=0.22314$, which a certificate for $21$ inner and five outer points with all outer norms in $[2.115246,2.64]$ gives directly, so the start needs no bound on the outer norms. In that certificate $T=0.36305\ldots$ is less than both $1-K_1(2.11525)$ and $K_1(2.115246)-K_1(2.64)=0.62798\ldots$, and each of the two windows is shortened, as after \cref{lem:chord}, to the least multiple of $10^{-6}$ at which the loss exceeds $T$, namely to $[2,2.112042]$ and $[2.115246,2.279325]$; then $A_0,A_1>1$ and $\bar u_0=\bar u_1=1$. With the bounds for $m=6,\dots,9$ above, the ladder gives~(a).

(c) The ladder starts at $m=2$ from $24-\sum K_1>0.097398$, which follows from \cref{lem:2302} with the chords of $K_1$ over $[2,2.11525]$ and $[2.115,2.274]$ (if an outer norm exceeds $2.274$, its loss $K_1(2.115)-K_1(s_i)$ alone suffices); the first pair it closes is $(26,23)$, at $m=3$. For $m=3,\dots,8$ the system is reached through \cref{lem:steps}, with the step $d_m$ of \cref{tab:ladders} for the inner and $d_m/0.56$ for the outer points, measured from $2$ and $2.115246$; as $23\cdot0.11525>d_m$, the least admissible mark bound $\min\{1,0.11525/d_m\}$ of the inner points alone gives $23\bar u_0\ge1$.

Suppose that $\sum K_1\ge24-\eta_m$ and that all outer norms are at most $R_m$. Put $\bar\delta=0.11525$, $X=\sum_{\mathrm{inner}}(s_i-2)\in[0,23\bar\delta]$ and $y_k=f_k-2.115246$, where $f_1\le\dots\le f_m$ are the outer norms. The losses $1-K_1(s_i)$ and $K_1(2.115246)-K_1(f_k)$ add up to at most $mK_1(2.115246)-1+\eta_m$. For $j\bar\delta\le X\le(j+1)\bar\delta$, $0\le j\le22$, the inner losses add up to at least $j\bigl(1-K_1(2.11525)\bigr)+1-K_1(2+X-j\bar\delta)$, as in the proof of \cref{lem:onepole}. This bound and the outer losses are concave, so for each $j$ their sum is least at a vertex of the polytope in $(X,y_1,\dots,y_m)$ cut out by $j\bar\delta\le X\le(j+1)\bar\delta$, by $0\le y_1\le\dots\le y_m\le R_m-2.115246$, by the inequality of \cref{lem:2302} for the inner points and the two least outer points,
\[
\frac{X}{0.12162}+\frac{y_1+y_2+0.000492}{0.159}\ge1,
\]
and by $X+0.56\sum_ky_k\ge d_m$. At every vertex, for each $m$ and $j$, this sum exceeds $mK_1(2.115246)-1+\eta_m$. Hence $X+0.56\sum_ky_k<d_m$, that is $L<1$; by \cref{lem:steps} the directions and marks then solve $(\mathcal S)$, and the certificate excludes this. So $\sum K_1<24-\eta_m$ when all outer norms are at most $R_m$, the bound the ladder needs.
\end{proof}

\subsection{The case \texorpdfstring{$(26,24)$}{(26,24)}}\label{sec:cases-2624}

Here we prove that $\sum K_1<24$ for $(26,24)$, with $24$ inner points and two outer points of norms $p\le q$, when $p\le2.493552$; \cref{sec:cases-remaining} closes the case $p>2.493552$. The outer norms are cut into the slices $q_0\le q\le q_1$, $p\ge p_0$ of \cref{tab:2624}. In each slice a certificate of \cref{thm:marked} leads to $\sum\Gamma<24-\eta$, for the weight $\Gamma$ and the $\eta$ of the table; as $K_1\le\Gamma$, this gives $\sum K_1<24$. As \cref{fig:2624} shows, the slices cover $q\le2.445$ with $p\ge p_0$, and \cref{lem:onepole}(a) closes the rest, all with $q>2.420$, at the end of this subsection.

\begin{table}[ht]
\centering
\caption{The slices of the pair $(26,24)$ with two outer points: weight $\Gamma$, the $\eta$ with $\sum\Gamma<24-\eta$, and the lower bounds $\ell$ and $\ell_0$ on the outer marks. For $q\le2.420$ the marks start from fixed steps, for $q\ge2.420$ from the losses of $\Gamma$; rules separate the slice without lower bounds on the marks, the other slices with fixed steps, and those with losses.}\label{tab:2624}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{llllll}
\toprule
$[q_0,q_1]$&$p_0$&$\Gamma$&$\eta$&$\ell$&$\ell_0$\\
\midrule
$[2.115246,2.25]$&$2.115246$&$G$&$0.0031624$&&\\
\midrule
$[2.25,2.275]$&$2.115246$&$G$&$0.0004817$&$0.224081$&\\
$[2.275,2.30]$&$2.115246$&$G$&$0.0014805$&$0.258321$&\\
$[2.30,2.31]$&$2.115246$&$G$&$0.0026975$&$0.290294$&\\
$[2.31,2.318]$&$2.115246$&$G$&$0.0039579$&$0.302448$&\\
$[2.318,2.33]$&$2.115246$&$G$&$0.0048293$&$0.311911$&\\
$[2.33,2.355]$&$2.115246$&$G$&$0.005383$&$0.325668$&\\
$[2.355,2.385]$&$2.115246$&$G$&$0.0009800$&$0.352653$&\\
$[2.385,2.400]$&$2.115246$&$G$&$0.0025635$&$0.382040$&\\
$[2.400,2.420]$&$2.115246$&$J$&$0.0013389$&$0.409642$&\\
\midrule
$[2.420,2.430]$&$2.250$&$K_0$&$0.00008$&$0.429720$&$0.247413$\\
$[2.430,2.440]$&$2.350$&$K_1$&$0.00008$&$0.438555$&$0.371647$\\
$[2.440,2.445]$&$2.370$&$K_1$&$0.00008$&$0.445124$&$0.390868$\\
\bottomrule
\end{tabular}
\end{table}

From slice to slice the weight and the lower bounds on the outer marks change. The weight is $G$ up to $q=2.400$ and, beyond, one of the smaller weights $J$, $K_0$ and $K_1$, where $J(s)=G(s)(1-0.45\,\delta)$ and $K_0(s)=G(s)(1-0.53\,\delta-0.157\,\delta^2)$ with $\delta=s-2$. The weights $G$, $J$ and $K_0$ are convex and decreasing on $[2,2.64]$, and $K_1\le K_0\le J\le G$ there. The lower bounds $\ell$ and $\ell_0$ on the outer marks cut down the sets $\mathcal D_\tau$ of \cref{thm:marked}, on which the rows of the certificate are bounded, and from $q=2.25$ on they also give mark moments. The rules of \cref{tab:2624} separate three kinds of slices, by the lower bounds available. The first slice, $q\le2.25$, has none. In the next nine, up to $q=2.420$, the marks start from fixed steps, and the mark of the point of norm $q$ is at least $\ell$. In the last three both outer norms are at least $p_0>2.115246$; there the marks start from the losses of $\Gamma$, which turn the bounds $p_0$ and $q_0$ on the norms into the bounds $\ell_0$ and $\ell$ on the marks.

The caps of this case are those of~\eqref{eq:bent} in the next lemma. With $t=w_{rs}u_i+w_{sr}u_j$, the right side is the smaller of $b_{rs}+t$ and $b_{rs}+(1-\gamma_{rs})t+\gamma_{rs}t_{rs}$, two affine functions of the two marks. With $\gamma_{rs}=0$, $b_{rs}=\kappa(a_r,a_s)$ and the $w_{rs}$ of \cref{sec:engine-chord} it is the second bound of~\eqref{eq:caps}. The lemma also puts lower bounds on the marks, which cut down the domains of the rows.

\begin{lemma}\label{lem:bent}
Let the points of $Y$ be sorted into classes with windows $[a_r,v_r]\subset[2,2.64]$, $a_r<v_r$, as in \cref{sec:engine-chord}. Let $d_r>0$ and $\bar u_r\in[0,1]$, and let $b_{rs}=b_{sr}$, $w_{rs}$ and $\gamma_{rs}=\gamma_{sr}$ be numbers such that, for all classes $r$ and $s$,
\begin{equation}\label{eq:benthyp}
b_{rs}\ge\kappa(a_r,a_s),\qquad
w_{rs}\ge\frac{d_r}{2a_s}\Bigl(1+\frac{4-a_s^2}{a_rv_r}\Bigr),\qquad
0\le\gamma_{rs}<1,\qquad
\gamma_{rs}w_{rs}w_{sr}\le t_{rs}c_{rs},
\end{equation}
where
\[
t_{rs}=\max\{w_{rs}\bar u_r,\;w_{sr}\bar u_s\},\qquad
c_{rs}=\frac{d_rd_s\,(a_rv_r+a_sv_s+4)}{2\,a_rv_r\,a_sv_s}.
\]
\begin{enumerate}
\item[(a)] Let $i\ne j$, $r=r_i$, $s=r_j$, and let $u_i$, $u_j$ be numbers with $(s_i-a_r)/d_r\le u_i\le \bar u_r$ and $(s_j-a_s)/d_s\le u_j\le \bar u_s$. Then, with $t=w_{rs}u_i+w_{sr}u_j$,
\begin{equation}\label{eq:bent}
x_{ij}\le b_{rs}+t-\gamma_{rs}\,(t-t_{rs})_+ .
\end{equation}
\item[(b)] Suppose $\sum_rn_r\bar u_r\ge1$, and let $u_i^0$ be numbers with
\[
\frac{s_i-a_{r_i}}{d_{r_i}}\le u_i^0\le \bar u_{r_i}\quad\text{for all }i,\qquad\sum_iu_i^0\le1 .
\]
Then there are numbers $u_i$ with $u_i^0\le u_i\le \bar u_{r_i}$ and $\sum_iu_i=1$, and every such choice satisfies $s_i\le a_{r_i}+d_{r_i}u_i$ for all $i$ and~\eqref{eq:bent} for all $i\ne j$.
\item[(c)] Numbers $u_i^0$ as in (b) exist in the following two cases.
\begin{enumerate}
\item[(i)] Let $\Gamma$ be a convex nonincreasing function on $[2,2.64]$ with $\Gamma(a_r)>\Gamma(v_r)$ for all $r$, let $\sigma\ge0$ and $T=\sum_rn_r\Gamma(a_r)-24+\sigma>0$, and suppose $d_r=(v_r-a_r)T/(\Gamma(a_r)-\Gamma(v_r))$ and $\bar u_r\ge\min\{1,(\Gamma(a_r)-\Gamma(v_r))/T\}$. If $\sum_i\Gamma(s_i)\ge24-\sigma$, take $u_i^0=(\Gamma(a_{r_i})-\Gamma(s_i))/T$. For a point of class $r$ with $s_i\ge p_0$ this gives $u_i^0\ge(\Gamma(a_r)-\Gamma(p_0))/T$.
\item[(ii)] Suppose $\bar u_r\ge\min\{1,(v_r-a_r)/d_r\}$ for all $r$, let $k$ be one of the points, $r=r_k$, and let $0\le\ell\le \bar u_r$. If
\[
L_\ell=\max\Bigl\{\ell,\frac{s_k-a_r}{d_r}\Bigr\}+\sum_{i\ne k}\frac{s_i-a_{r_i}}{d_{r_i}}\le1,
\]
take for the $u_i^0$ the summands of $L_\ell$. This gives $u_k^0\ge\ell$.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $w=w_{rs}$, $w'=w_{sr}$, $t_*=t_{rs}$, $\gamma=\gamma_{rs}$, $c=c_{rs}$ and $H_r=(v_r-a_r)/d_r$, and put $\underline u=(s_i-a_r)/d_r\in[0,H_r]$ and $\underline v=(s_j-a_s)/d_s\in[0,H_s]$. For fixed $z\ge2$ the function $y\mapsto\kappa(y,z)=y/(2z)+(z^2-4)/(2zy)$ is convex on $y>0$, and $\kappa$ is symmetric. Interpolating first in $y$ between $a_r$ and $v_r$, and then each of $\kappa(a_r,z)$ and $\kappa(v_r,z)$ in $z$ between $a_s$ and $v_s$, we see that on $[a_r,v_r]\times[a_s,v_s]$ the function $\kappa$ is at most the function that is affine in each variable and agrees with $\kappa$ at the four corners. In the coordinates $\underline u$, $\underline v$ that function is
\[
\kappa(a_r,a_s)+\omega\underline u+\omega'\underline v-c'\underline u\underline v,
\]
with $\omega=(\kappa(v_r,a_s)-\kappa(a_r,a_s))/H_r$, $\omega'=(\kappa(a_r,v_s)-\kappa(a_r,a_s))/H_s$ and $c'H_rH_s=\kappa(a_r,v_s)+\kappa(v_r,a_s)-\kappa(a_r,a_s)-\kappa(v_r,v_s)$. By the identity in the proof of \cref{lem:chord}, $\omega$ is the right side of the second condition of~\eqref{eq:benthyp}, and $\omega'$ is the same with $r$ and $s$ exchanged; both are positive, since $1+(4-2.64^2)/4>0$. Writing $\kappa(y,z)=y/(2z)+z/(2y)-2/(yz)$ and taking the second difference of each term,
\[
c'H_rH_s=(v_r-a_r)(v_s-a_s)\Bigl(\frac1{2a_sv_s}+\frac1{2a_rv_r}+\frac2{a_rv_ra_sv_s}\Bigr),
\]
so $c'=c$. As $\underline u,\underline v\ge0$, \eqref{eq:kappa} and~\eqref{eq:benthyp} give
\[
x_{ij}\le\kappa(s_i,s_j)\le b_{rs}+\bar t-c\,\underline u\underline v,\qquad\bar t=w\underline u+w'\underline v .
\]
Now $w\underline u\le wu_i\le w\bar u_r\le t_*$ and likewise $w'\underline v\le t_*$, so $(t_*-w\underline u)(t_*-w'\underline v)\ge0$, that is, $ww'\underline u\underline v\ge t_*(\bar t-t_*)$; also $ww'\underline u\underline v\ge0$. Therefore
\[
\gamma\,ww'(\bar t-t_*)_+\le ct_*(\bar t-t_*)_+\le c\,ww'\underline u\underline v ,
\]
and dividing by $ww'>0$ we get $x_{ij}\le b_{rs}+\bar t-\gamma(\bar t-t_*)_+$. The function $t\mapsto t-\gamma(t-t_*)_+$ has the slopes $1$ and $1-\gamma>0$, so it increases, and $t\ge\bar t$ because $u_i\ge\underline u$, $u_j\ge\underline v$ and $w,w'>0$. This is~\eqref{eq:bent}.

(b) Raise the numbers $u_i^0$, each within $[u_i^0,\bar u_{r_i}]$, until they add up to $1$, which is possible since $\sum_rn_r\bar u_r\ge1$. For any such $u_i$ we have $u_i\ge u_i^0\ge(s_i-a_{r_i})/d_{r_i}$, which is the first assertion, and (a) applies to every pair.

(c) In case (i) the losses $e_i=\Gamma(a_{r_i})-\Gamma(s_i)$ lie in $[0,\Gamma(a_{r_i})-\Gamma(v_{r_i})]$ and add up to at most $T$; so $u_i^0=e_i/T\le \bar u_{r_i}$ and $\sum_iu_i^0\le1$. As in the proof of \cref{lem:chord}, the loss is a concave function of $s_i$ that vanishes at $a_r$, so it lies above its chord over the window, which says $s_i-a_r\le d_ru_i^0$. If $s_i\ge p_0$ then $\Gamma(s_i)\le\Gamma(p_0)$. In case (ii) the numbers $t_i=(s_i-a_{r_i})/d_{r_i}$ are nonnegative and add up to at most $L_\ell\le1$, so $t_i\le\min\{1,(v_{r_i}-a_{r_i})/d_{r_i}\}\le \bar u_{r_i}$; and $t_k\le u_k^0=\max\{\ell,t_k\}\le \bar u_r$.
\end{proof}

Since $u_i\ge u_i^0$, a lower bound on a number $u_i^0$ is a lower bound on the mark $u_i$. So the set $\mathcal U$ of \cref{thm:marked} may be cut down by such lower bounds, provided they are imposed on all points of a class or on the largest mark of a class, so that $\mathcal U$ stays invariant under permutations within classes.

In each slice, class $0$ is the $24$ inner points, with window $[2,2.11525]$, and class $1$ the two outer points, with window $[2.115,q_1]$. The certificate of the slice gives $b_{rs}$, $w_{rs}$, $\bar u_r$, $\gamma_{rs}$, $\ell_0$ and $\ell$, and~\eqref{eq:benthyp} holds for them. With $\Gamma$ the weight of the slice, let $\sigma=0.00008$ in the slices with $q\ge2.420$ and $\sigma=0$ in the others, $T=2\Gamma(2.115)+\sigma$ and $d_r=(v_r-a_r)T/(\Gamma(a_r)-\Gamma(v_r))$. The system $(\mathcal S)$ of the slice has the caps~\eqref{eq:bent} and
\[
\mathcal U=\Bigl\{u:\ 0\le u_i\le \bar u_{r_i},\ \sum_iu_i=1,\ \min\{u_{25},u_{26}\}\ge\ell_0,\ \max\{u_{25},u_{26}\}\ge\ell\Bigr\},
\]
where $25$ and $26$ are the outer points and an empty entry of the table stands for $0$. Each outer mark in a pair or triple is at least $\ell_0$, and if both outer points are in it, the larger of their marks is at least $\ell$. If exactly one is, either its mark is at least $\ell$ and the marks of the pair or triple add up to at most $1-\ell_0$, or they add up to at most $1-\ell$; if neither is, they add up to at most $1-\ell_0-\ell$. In the slices with $q\ge2.25$ these lower bounds also give mark moments, as follows.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:outermoments}
Let the points form exactly two classes: class $0$, with $n_0$ points and mark bound $\bar u_0>0$, and class $1$, with two points with marks $u,v$ and mark bound $\bar u_1$, where $0<2\bar u_1\le1$, and let $0\le\ell_0\le\ell\le \bar u_1$. Put
\[
\mathcal U_{\ell_0,\ell}=\Bigl\{0\le u_i\le \bar u_{r_i},\ \sum_iu_i=1,\ \min\{u,v\}\ge\ell_0,\ \max\{u,v\}\ge\ell\Bigr\},
\]
$U=u+v$, $\Theta_0=\sum_{r_i=0}u_i(\bar u_0-u_i)$ and $\Theta_1=u(\bar u_1-u)+v(\bar u_1-v)$.
\begin{enumerate}
\item[(a)] On $\mathcal U_{\ell_0,\ell}$ the quantities
\[
\bar u_1U-uv-\bar u_1\ell,\qquad(U-\ell)(2\bar u_1-U),\qquad \Theta_1,\qquad U^2,\qquad(U-\nu)^2\quad(\nu\in\R)
\]
are nonnegative.
\item[(b)] Let $E_0,\dots,E_4$ be real numbers with $E_3\ge0$, $E_4\ge0$ and $E_2+E_3+E_4\ge0$. For $t\ge0$ let $\xi(t)=\bar t(\bar u_0-\bar t)$, where $\bar t=t-\bar u_0\lfloor t/\bar u_0\rfloor$; for $\ell+\ell_0\le U\le2\bar u_1$ let $y=\max\{\ell_0,U-\bar u_1\}$, $\phi(U)=y(\bar u_1-y)+(U-y)(\bar u_1-U+y)$ and
\[
g(U)=E_0+E_1U+E_2U(1-U)+E_3\,\xi(1-U)+E_4\,\phi(U).
\]
If $g\ge0$ at $\ell+\ell_0$, at $\bar u_1+\ell_0$, at $2\bar u_1$ and at every point $1-j\bar u_0$ of $[\ell+\ell_0,2\bar u_1]$ with $j\ge0$ an integer, then $E_0+E_1U+E_2U(1-U)+E_3\Theta_0+E_4\Theta_1\ge0$ on $\mathcal U_{\ell_0,\ell}$.
\end{enumerate}
So nonnegative multiples of these quantities are mark moments for $\mathcal U=\mathcal U_{\ell_0,\ell}$.
\end{lemma}

\begin{proof}
(a) Let $u\ge v$, so that $u\ge\ell$. Then $\bar u_1U-uv-\bar u_1\ell=\bar u_1(u-\ell)+v(\bar u_1-u)\ge0$, since $v\ge0$ and $u\le \bar u_1$; and $\ell\le u\le U\le2\bar u_1$ gives the second. $\Theta_1\ge0$ because $0\le u,v\le \bar u_1$, and the others are squares.

(b) Fix $U$. The marks of class $0$ range over the polytope $\{0\le u_i\le \bar u_0,\ \sum_{r_i=0}u_i=1-U\}$, on which $\Theta_0$ is concave; so $\Theta_0$ is at least its value at a vertex, where every mark but at most one is $0$ or $\bar u_0$, and that value is $\xi(1-U)$. On the segment $u+v=U$, $\ell_0\le u,v\le \bar u_1$, which contains the outer marks, $\Theta_1$ is concave and symmetric in $u$ and $v$, so it is at least its value at the two endpoints, $\{u,v\}=\{y,U-y\}$, which is $\phi(U)$. As $E_3,E_4\ge0$, the quantity is at least $g(U)$, and on $\mathcal U_{\ell_0,\ell}$ we have $\ell+\ell_0\le U\le2\bar u_1$. The function $g$ is continuous, and between consecutive points of the list each of $\xi(1-U)$ and $\phi(U)$ is a quadratic in $U$ with leading coefficient $-1$; so there $g$ is a quadratic with leading coefficient $-(E_2+E_3+E_4)\le0$, and its least value is at an end.
\end{proof}

In the slices with $q\ge2.25$ the certificate's $\bar u_r$ satisfy $\bar u_r\ge\min\{1,(v_r-a_r)/d_r\}$ for $r=0,1$ and $\ell\le \bar u_1$, the hypotheses on the mark bounds in \cref{lem:bent}(c); the mark moments of these certificates are those of \cref{lem:moments} and, with $\mathcal U=\mathcal U_{\ell_0,\ell}$ as above, of \cref{lem:outermoments}.

In the slices with $q\ge2.420$ the lower bounds of the certificate satisfy $\ell_0\le(\Gamma(2.115)-\Gamma(p_0))/T$ and $\ell\le(\Gamma(2.115)-\Gamma(q_0))/T$. If $\sum\Gamma\ge24-\sigma$, then by \cref{lem:bent}(c)(i) and (b) the directions and marks solve $(\mathcal S)$, both outer norms being at least $p_0$ and the larger at least $q_0$. The certificate excludes this, so $\sum K_1\le\sum\Gamma<24-0.00008$.

Of the ten slices with $q\le2.420$, the first, with $q\le2.25$, has no lower bounds on the marks: there \cref{lem:steps} and \cref{lem:finite} apply, with both outer entries at least $(2.115246-2.115)/d_1$. In the other nine, $k$ is the point of norm $q$: by \cref{lem:bent}(c)(ii) and (b), a configuration with $L_\ell\le1$ solves $(\mathcal S)$, so the certificate gives $L_\ell>1$, and \cref{lem:finite} is applied to the summands of $L_\ell$. The entry $y$ of the point $k$ ranges over $[\ell,(q_1-2.115)/d_1]$ and carries the weight $\Gamma(2.115+d_1y)$ for $y>\ell$ and $\Gamma(q_0)$ for $y=\ell$; this is an upper bound for $\Gamma(q)$, as $q\ge q_0$, and it does not decrease when $y$ is lowered, as $q_0\le2.115+d_1\ell$. The entry of the other outer point is at least $(2.115246-2.115)/d_1$. In all ten this gives $\sum K_1\le\sum\Gamma<24-\eta$ with the $\eta$ of the table.

The slices $2.430\le q\le2.440$ and $2.440\le q\le2.445$ of \cref{tab:2624} use, besides the counts of \cref{lem:counts}, those of \cref{lem:countsslices}(a) and its last assertion. In these slices the two outer marks are at least $\ell_0$ and $\ell$, so the $24$ inner marks have total at most $S=1-\ell_0-\ell$. In both, $b_{00}=\frac12$ and $\gamma_{00}=0.16$, so the caps~\eqref{eq:bent} between inner points are at most $\frac12+w_{00}(u_i+u_j)$. The pole cosines are below $1$, since the caps between inner and outer points are at most $b_{01}+w_{01}\bar u_0+w_{10}\bar u_1<1$. So the last assertion of \cref{lem:countsslices} applies, with $\alpha_0=w_{00}$. For each pair $(q',v')$ that the certificate of the slice lists, the counts are $\sum_i[x_{i*}>q']\le7$ and, if $v'>0$, $\sum_i[x_{i*}>q'](1-u_i/v')\le6$, where the terms of the second sum are not cut off at $0$, which only lowers it; the count test is passed by $(q',7,w_{00}S)$ and by $(q',6,w_{00}v')$ respectively.

Let $2.115246\le p\le q<\zeta$, with $p\le2.493552$ and $(p,q)$ in no slice of \cref{tab:2624}; then $q>2.420$, since the slices with $q\le2.420$ have $p_0=2.115246$.

Let $[\underline R,R]$ be a slice of \cref{tab:241} containing $p$. Put
\[
Q=\begin{cases}2.420&\text{if }R\le2.250,\\
2.430&\text{if }2.250<R\le2.35194,\\
2.440&\text{if }2.35194<R\le2.370,\\
2.445&\text{if }R>2.370.\end{cases}
\]
Then $q\ge Q$. Indeed $2.250$, $2.35194$ and $2.370$ are ends of slices of \cref{tab:241}, so each slice lies in one of the four ranges of $R$; for $Q=2.430$ we have $p\ge2.250$, so $q\notin[2.420,2.430]$; for $Q=2.440$, $p\ge2.35194$, so $q\notin[2.420,2.440]$; for $Q=2.445$, $p\ge2.370$, so $q\notin[2.420,2.445]$. By \cref{lem:onepole}(a), applied to the inner points and the outer point of norm $p$, $\sum_{i\le24}(1-K_1(s_i))\ge j\mathcal L(\bar\delta)+\mathcal L(d-j\bar\delta)$, in the notation there. Since $K_1$ is nonincreasing, $p\ge \underline R$ and $q\ge\max\{\underline R,Q\}$,
\begin{align*}
24-\sum K_1&=\sum_{i\le24}\bigl(1-K_1(s_i)\bigr)-K_1(p)-K_1(q)\\
&\ge j\mathcal L(\bar\delta)+\mathcal L(d-j\bar\delta)-K_1(\underline R)-K_1(\max\{\underline R,Q\}),
\end{align*}
and the right side exceeds $0.00008$ for each slice.

\subsection{The pairs closed with the weight \texorpdfstring{$G$}{G}}\label{sec:cases-G}

For $(27,20)$: if $s_{27}\le2.35$, a certificate gives $L>1$ through \cref{lem:steps}, with the steps $0.25017$ and $0.35753$ on the windows $[2,2.11525]$ and $[2.115,2.35]$; since $G(a)-G(s)=(s-a)(5.28-a-s)/0.64^2\ge T(s-a)/d_r$ on each window, with $T=20+7G(2.115)-23.999$, summing gives $20+7G(2.115)-\sum G>T$, that is $\sum G<23.999$. If $s_{27}\ge2.35$, omit the point of largest norm: for the other $26$ points a second certificate gives $L>1$, with the steps $0.0844$ and $0.128$ measured from $2$ and $2.115$; their $20$ inner norms lie in $[2,\rho]$, where $\rho=\sqrt{2000/447}$, and their six outer norms in $[\rho,2.64]$, and on this box \cref{lem:finite} bounds their $\sum G$ by $23.78998$. Adding $G(2.35)$ gives $\sum G<23.999$.

For $(28,20)$ the branches are $s_{28}\le2.42$; $s_{28}\ge2.42$ and $s_{27}\le2.34$, omitting the point of largest norm; and $s_{28}\ge2.42$ and $s_{27}\ge2.34$, omitting the two points of largest norm; in each, $\sum G<24$ (\cref{tab:2820}). Suppose $\sum G\ge24$. In each branch the $8-m$ deleted points are outer and have $\sum G\le D$, so the losses $G(a_r)-G(s_i)$ of the retained points, from $a_0=2$ for the $20$ inner and $a_1=2.115$ for the $m$ outer points, add up to at most $T=20+mG(2.115)+D-24$. With the steps $d_0$, $d_1$ and the windows $[2,2.11525]$, $[2.115,v_1]$ of \cref{tab:2820}, one has
\[
d_r(5.28-a_r-v_r)\ge0.64^2\,T\qquad(r=0,1)
\]
in all three branches. In the third branch the retained outer norms need not be below $2.34$, but they are at most $v_1=2.115+d_1=2.2912661$: a norm $s>v_1$ would by itself lose $G(2.115)-G(s)>G(2.115)-G(v_1)=d_1(5.28-2.115-v_1)/0.64^2\ge T$. On the windows $G(a_r)-G(s)=(s-a_r)(5.28-a_r-s)/0.64^2\ge T(s-a_r)/d_r$, and summing over the retained points gives $L\le1$; as $20\cdot0.11525>d_0$, \cref{lem:steps} applies, and the certificates exclude this. Hence $\sum G<24$.

\begin{table}[ht]
\centering
\caption{The three branches of $(28,20)$. In each, the $8-m$ outer points of largest norm are omitted and $D$ bounds their $\sum G$; the $20$ inner points have the window $[2,2.11525]$ and the step $d_0$ from $2$, the $m$ retained outer points the window $[2.115,v_1]$ and the step $d_1$ from $2.115$, and $T=20+mG(2.115)+D-24$. The numbers are exact.}\label{tab:2820}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lcccccc}
\toprule
branch&$m$&$D$&$T$&$d_0$&$d_1$&$v_1$\\
\midrule
$s_{28}\le2.42$&$8$&$0$&$2833/2048$&$0.4864564$&$0.760537$&$2.42$\\
$s_{28}\ge2.42$, $s_{27}\le2.34$&$7$&$G(2.42)=121/1024$&$13575/16384$&$0.2913716$&$0.4113637$&$2.34$\\
$s_{28}\ge2.42$, $s_{27}\ge2.34$&$6$&$G(2.42)+G(2.34)=173/512$&$3075/8192$&$0.1322255$&$0.1762661$&$2.2912661$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Twenty-two inner points}\label{sec:cases-22}

Let $26\le n\le31$ and $N=22$, let $f_1\le\dots\le f_m$ be the outer norms, $m=n-22$, and for $j\le m$ let $K^{(j)}$ be the sum of $K_1$ over the inner points and the $j$ outer points of least norm. The ladder for $22$ inner points needs $24-K^{(5)}>0.0997$, to allow a sixth outer norm above $2.485$; with certificates through \cref{lem:chord} we obtained only $24-K^{(5)}>0.00008$. We first bound $K^{(5)}$, with the windows $[2,2.11525]$ and $[2.115,2.64]$, by three certificates with fixed steps for the inner and the outer points; the last column holds whatever the outer norms:
\begin{center}\footnotesize\setlength{\abovetopsep}{4pt}
\begin{tabular}{ccccc}
\toprule
outer points $j$&steps&outer norms&$24-K^{(j)}$&$24-K^{(j)}$, any norms\\
\midrule
$3$&$0.04577$, $0.05688$&any&$\ge0.26078311$&$\ge0.26078311$\\
$4$&$0.24358$, $0.38082$&at most $2.42$&$\ge0.19730336$&$>0.174821$\\
$5$&$0.3850791$, $0.7129518$&less than $2.43249$&$>0.0997$&$>0.0997$\\
\bottomrule
\end{tabular}
\end{center}
\vspace{3pt}
The first two give their bounds through \cref{lem:steps} and \cref{lem:finite}. The second needs $f_4\le2.42$; if $f_4>2.42$, the first gives $24-K^{(4)}\ge0.26078311-K_1(2.42)>0.174821$. For the third, suppose that $K^{(5)}\ge23.9003$. Then $K_1(f_5)>0.075121>K_1(2.43249)$, so all five outer norms are less than $2.43249$; the losses from $K_1(2)$ and $K_1(2.115)$ add up to at most $22+5K_1(2.115)-23.9003$, and the chords of $K_1$ over $[2,2.11525]$ and $[2.115,2.43249]$ give $L<1$ for its steps, so through \cref{lem:steps} its certificate excludes this. For $n=26$ and $n=27$, $\sum K_1$ is $K^{(4)}$ or $K^{(5)}$, so the last column closes $(26,22)$ and $(27,22)$. All three reach their systems through \cref{lem:steps} and have random two-point forms, as for $(28,20)$; the third, like those of $(28,20)$, also has the three-point forms of \cref{lem:root}(b).

Now let $m=6$. If $f_6>2.485$, then $24-K^{(6)}>0.0997-K_1(2.485)>0.0622$. If $f_6\le2.485$, a certificate with the windows $[2,2.11525]$ and $[2.115246,2.485]$ gives $24-K^{(6)}>0.0622$. So every set of $22$ inner and six outer points has $\sum K_1<24-0.0622$. For $m=7,8,9$, three certificates with all outer norms at most $R_m$, and no other condition, give $\sum K_1<24-\eta_m$, with $(R_m,\eta_m)$ in \cref{tab:ladders}; these and the certificate for $m=6$ are those of \cref{lem:ladders}(b). Finally, $K_1(R_m)<\eta_{m-1}-\eta_m$ for $m=7,8,9$, so \cref{lem:removal} gives $\sum K_1<24-\eta_m$ for every set of $22$ inner and $m$ outer points.

\subsection{The radial bound}\label{sec:cases-radial}

Let there be two classes, of $n_0\ge1$ and $n_1\ge1$ points, with half-norms $h=s/2$ in intervals $[\underline h_r,\overline h_r]\subset[1,1.32]$ with $\underline h_r<\overline h_r$, and write $\xi=(h-\underline h_r)/(\overline h_r-\underline h_r)\in[0,1]$ for a point of class $r$. Fix integers $k_{\max},m\ge0$. For a point $y$ of class $r$ let $\beta_y\in\R^{1+2m}$ have the entries $(\xi_y-r)^k$, $k=1,\dots,m$, in block $r$ and zero elsewhere, coordinate $0$ being reserved, with $e$ its unit vector; and let $\tilde\alpha_y\in\R^{2m+2}$ have the entries $(\xi_y-r)^k$, $k=0,\dots,m$, in block $r$. A \emph{radial certificate} consists of positive semidefinite matrices $M_0$ of size $1+2m$ and $M_k$ of size $2m+2$ for $1\le k\le k_{\max}$; polynomials $f_{rl}(\xi)$; and numbers $\beta_i^*$ and $\epsilon_\tau$. Its one-point and pair rows are
\begin{align*}
R_r(\xi)&=K_1(2h)+2e^tM_0\beta+\beta^tM_0\beta+\sum_k\tilde\alpha^tM_k\tilde\alpha\\
&\qquad+2\sum_l(n_l-[l=r])f_{rl}(\xi)-\beta^*_{i},\\
R_{rl}(\xi,\xi',x)&=\beta^tM_0\beta'+\sum_kZ_k(x)\,\tilde\alpha^tM_k\tilde\alpha'-f_{rl}(\xi)-f_{lr}(\xi')-\epsilon_{rl},
\end{align*}
where, in $R_r$, $i$ is the rank of the point among the outer points ($i=0$ in class $0$).

\begin{proposition}\label{thm:radial}
Suppose $R_r\le0$ on $[0,1]$ (for the outer point of rank $i$, on the half-norms at least a given lower bound $\phi_i$), and $R_{rl}\le0$ for $\xi,\xi'\in[0,1]$ and $-1\le x\le(h^2+h'^2-1)/(2hh')$. Then any $n_0+n_1$ points of $\R^4$ at mutual distances at least $2$, with half-norms in the class intervals (and the $i$-th smallest outer half-norm at least $\phi_i$), satisfy
\[
\sum_yK_1(s_y)\le e^tM_0e+\sum_y\beta^*_{i(y)}+2\sum_\tau n_\tau\epsilon_\tau,
\]
where $n_\tau$ is the number of pairs of type $\tau$.
\end{proposition}

\begin{proof}
Sum $R_r$ over the points and $2R_{rl}$ over the unordered pairs. The terms $f_{rl}$ cancel, since a point $a$ receives $2f_{rl}(\xi_a)$ once for each other point $b$ in $R_r$ and loses it in the pair $\{a,b\}$. The terms with $M_k$ add up to $S_1-e^tM_0e$, where $S_1=(e+\sum\beta_y)^tM_0(e+\sum\beta_y)+\sum_k\sum_{a,b}\tilde\alpha_a^tM_k\tilde\alpha_bZ_k(x_{ab})\ge0$ by \cref{lem:positivity}(a). Hence
\[
\sum R_r+2\sum R_{rl}=\sum K_1+S_1-e^tM_0e-\sum_y\beta^*_{i(y)}-2\sum_\tau n_\tau\epsilon_\tau,
\]
and the left side is nonpositive because separation gives $x_{ab}\le\kappa$ at the two norms.
\end{proof}

For the pair $(31,21)$, $\sum K_1<24$ by one certificate of \cref{thm:radial}, with ordered one-point rows. Suppose $\sum K_1\ge24$. The classes are the $21$ inner and the ten outer points, with half-norms in $[1,1.057624]$ and $[1.057623,1.286365]$; by \cref{lem:K1floors} the four largest half-norms exceed $1.110$, $1.160$, $1.200$ and $1.235$, and these are the bounds $\phi_i$ of the four last ranks, the others being $1.057623$. The certificate has $k_{\max}=12$ and $m=2$; its one-point rows contain $K_1(2h)$, which enters as in the proof of \cref{prop:33}. The right side of \cref{thm:radial} is less than $23.9999$, a contradiction.

\phantomsection\label{sec:engine-level}For the pair $(29,20)$ the rows of \cref{thm:radial} are completed by terms that cancel only on configurations whose weights add up to $24$. Off that level the further terms add up to $2(\sum_y\Gamma(s_y)-24)\sum_a\Omega_{r_a}(\xi_a)$, which has no sign, so the resulting inequality says nothing there; but it excludes the level, and a continuity argument then bounds $\sum K_1$ by $24$.

Keep the classes, intervals, bounds $\phi_i$ and certificate of \cref{thm:radial}, and call a configuration \emph{admissible} if it consists of $n_0+n_1$ points of $\R^4$ at mutual distances at least $2$, with half-norms in the class intervals and the $i$-th smallest outer half-norm at least $\phi_i$. Let $\Gamma$ be a continuous function on the norms of the class intervals with $\Gamma\ge K_1$ there, let $\Omega_0,\Omega_1$ be polynomials, and put
\[
T_\Gamma=\sum_rn_r\Gamma(2\underline h_r)-24,\qquad L_y=\Gamma(2\underline h_r)-\Gamma(s_y)\quad\text{for a point $y$ of class $r$.}
\]
Let $R^\circ_r$ be the row $R_r$ with $\Gamma(2h)$ in place of $K_1(2h)$ and with the further term ${2(T_\Gamma-L)\Omega_r(\xi)}$, where $L=\Gamma(2\underline h_r)-\Gamma(2h)$; and let $R^\circ_{rl}$ be the row $R_{rl}$ with the further terms $-L'\Omega_r(\xi)-L\Omega_l(\xi')$, where $L$ and $L'$ belong to the first and the second point of the pair.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:level}
Suppose that $R^\circ_r\le0$ and $R^\circ_{rl}\le0$ on the domains of \cref{thm:radial}; that $\sum_rn_r\Gamma(2\overline h_r)<24$; and that
\begin{equation}\label{eq:levelvalue}
e^tM_0e+n_0\beta^*_0+\sum_{i=1}^{n_1}\beta^*_i+2\sum_\tau n_\tau\epsilon_\tau<24 .
\end{equation}
Then every admissible configuration has $\sum_yK_1(s_y)<24$.
\end{proposition}

\begin{proof}
First let an admissible configuration have $\sum_y\Gamma(s_y)=24$, so that $\sum_yL_y=T_\Gamma$. Sum $R^\circ_r$ over the points and $2R^\circ_{rl}$ over the unordered pairs. The further terms add up to
\[
2\sum_a\Omega_{r_a}(\xi_a)\,(T_\Gamma-L_a)-2\sum_a\Omega_{r_a}(\xi_a)\sum_{b\ne a}L_b=2\Bigl(T_\Gamma-\sum_bL_b\Bigr)\sum_a\Omega_{r_a}(\xi_a)=0,
\]
and everything else is as in the proof of \cref{thm:radial}, with $\Gamma$ in place of $K_1$. Hence
\[
24\le e^tM_0e+n_0\beta^*_0+\sum_{i=1}^{n_1}\beta^*_i+2\sum_\tau n_\tau\epsilon_\tau ,
\]
which contradicts~\eqref{eq:levelvalue}. So no admissible configuration has $\sum_y\Gamma(s_y)=24$.

Now let an admissible configuration have $\sum_yK_1(s_y)\ge24$; then $\sum_y\Gamma(s_y)\ge24$. Keep the directions, and for $0\le t\le1$ replace each half-norm $h_y$ by $(1-t)h_y+t\overline h_{r_y}$. The half-norms stay in their class intervals, and the $i$-th smallest outer half-norm does not decrease, so the bounds $\phi_i$ persist. Separation persists as well: each configuration of the path arises from the first by raising half-norms within $[1,1.32]$, and raising the two half-norms of a pair one after the other keeps their distance at least $1$, by the fact proved with \cref{prop:mixed}(a) in \cref{app:reduction-proofs}. So every configuration of the path is admissible. Along it $\sum_y\Gamma$ is continuous, at least $24$ at $t=0$, and equal to $\sum_rn_r\Gamma(2\overline h_r)<24$ at $t=1$; hence it equals $24$ for some $t$, against the first part.
\end{proof}

For the pair $(29,20)$, $\sum K_1<24$ by \cref{prop:level}. Suppose $\sum K_1\ge24$. The classes are the $20$ inner and the nine outer points, with half-norms in $[1,1.057624]$ and $[1.057623,1.286365]$; by \cref{lem:K1floors} the two largest half-norms exceed $1.110$ and $1.160$, and these are the bounds $\phi_i$ of the two last ranks, the others being $1.057623$. The weight is the polynomial $\Gamma(s)=P(s-2)+10^{-6}$, with $P$ as in \cref{lem:K1}: its Bernstein coefficients of degree $7$ on $[2,2.572730]$ decrease strictly and the last one lies between $0$ and $10^{-6}$, so $\Gamma$ is positive and decreasing there and $\Gamma\ge\max\{0,P\}=K_1$. The certificate has ordered one-point rows and polynomials $\Omega_0,\Omega_1$ of degree $3$; at the upper ends $\sum_rn_r\Gamma(2\overline h_r)<12.56$, and the left side of~\eqref{eq:levelvalue} is less than $23.956$.

\section{Reduction to sign tests}\label{app:checking}

This appendix shows how the bound of a row on its domain, in the checks of \cref{sec:certificates}, comes down to finitely many sign tests of polynomials; the deposit~\cite{Record} describes how these tests are carried out.

The rows $R_\tau$ are those of a certificate after its moves (the end of \cref{sec:engine}), with its count terms, if it has counts, in the pair row of the inner class and the pole's class.

For the caps~\eqref{eq:caps}, the set $\mathcal D_\tau$ of \cref{thm:marked}(b) is the set of marks in $[0,\bar u_{r_i}]$ of sum at most $1$ with each cosine in $[-1,\beta_{rs}(u,v)]$, and for triples the Gram determinant $1+2xyz-x^2-y^2-z^2$ is nonnegative. The \emph{mark domain} of a type $\tau$ is the set of marks of a pair or triple of type $\tau$ in $[0,\bar u_{r_i}]$ of sum at most $1$; where lower bounds on the marks cut $\mathcal D_\tau$ (\cref{sec:cases-2624}), it is a union of finitely many polytopes, each taken in turn. Each cap is the smaller of constants and of one function of the two marks that is affine with nonnegative coefficients, as in~\eqref{eq:caps}, or of two, as for the caps~\eqref{eq:bent} of \cref{lem:bent}; we call these functions \emph{affine caps}, and an affine cap is \emph{tight} where the cosine equals it. At fixed cosines, the marks allowed by $\mathcal D_\tau$ form a polytope $\mathcal P$, possibly empty, cut from the mark domain by one linear inequality for each affine cap.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:vertices}
Fix the cosines of a pair or triple of type $\tau$, and let $\mathcal P$ be the polytope of marks that the caps allow there.
\begin{enumerate}
\item Each vertex of $\mathcal P$ lies in the relative interior of a face $\Phi$ of the mark domain on which some $\dim\Phi$ affine caps, independent on $\Phi$, are tight; a cap~\eqref{eq:bent} counts as two affine caps.
\item If $R_\tau$ is affine in the marks, it is largest on $\mathcal P$ at a vertex of $\mathcal P$. The same holds if $R_\tau$ is a quadratic polynomial in the marks whose quadratic part is not negative definite on the null space of any set of constraints of $\mathcal P$ that are tight together on a face of $\mathcal P$ of positive dimension.
\item Let $\tau$ be a type of pairs, with marks $u,v$, and $R_\tau=f_0+f_1u+f_2v+Wuv$, where $f_0,f_1,f_2,W$ depend on the cosine. Then $R_\tau$ is largest on $\mathcal P$ at a vertex of $\mathcal P$ or at a point of a side of $\mathcal P$ along which neither mark is constant, and at a vertex if $W\le0$. Without lower bounds on the marks such a side lies on the line where the cosine is at its cap, or on the line $u+v=1$, which meets the mark domain at most at a corner if $\bar u_r+\bar u_s\le1$.
\item Let $\Sigma_\tau$ be the set of points of $\mathcal D_\tau$ whose marks lie in a face $\Phi$ of the mark domain on which some $\dim\Phi$ affine caps, independent on $\Phi$, are tight (each cosine bounded by one of these caps equal to it, and every other cosine at most its cap); for a pair, the marks are at a vertex of the mark domain, or on a side of it, $u+v=1$ included, with the cosine at its cap. If $R_\tau$ is as in~(b), or as in~(c) with $W\le0$ for every cosine, then $R_\tau\le L_\tau$ on $\Sigma_\tau$ implies $R_\tau\le L_\tau$ on $\mathcal D_\tau$. For any pair row as in~(c), $R_\tau\le L_\tau$ on $\mathcal D_\tau$ follows from $R_\tau\le L_\tau$ on $\Sigma_\tau$, at the points of $\mathcal D_\tau$ with the cosine at its cap, and at those with the marks on a side of the mark domain along which neither mark is constant.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $p$ be a vertex of $\mathcal P$ and $\Phi$ the face of the mark domain that contains $p$ in its relative interior. Near $p$, $\mathcal P\cap\Phi$ is cut from the affine hull of $\Phi$ by the inequalities of the affine caps alone, and $p$ is a vertex of it; so the affine caps tight at $p$ have rank $\dim\Phi$ on $\Phi$.

(b) The affine case is that of linear programming. In the other, let $R_\tau$ be largest on $\mathcal P$ at a point $p$ in the relative interior of a face $\Xi$ of $\mathcal P$ of positive dimension. The null space $V$ of the constraints tight on $\Xi$ is the space of directions of $\Xi$, the derivative of $R_\tau$ at $p$ vanishes on $V$, and by hypothesis the quadratic part $\varrho$ of $R_\tau$ is nonnegative at some $v\in V$, $v\ne0$; so $R_\tau(p+tv)=R_\tau(p)+t^2\varrho(v)\ge R_\tau(p)$. Thus $R_\tau$ is largest also where the line $p+tv$ leaves $\Xi$, on a face of smaller dimension; repeating, we reach a vertex.

(c) On a line on which $u$ or $v$ is constant $R_\tau$ is affine, so it is largest on $\mathcal P$ at a point of the boundary of $\mathcal P$. Each side of $\mathcal P$ lies on a line on which $\alpha u+\alpha'v$ is constant, with $\alpha,\alpha'\ge0$ as the affine caps have nonnegative coefficients; along it, with $u=u_0+\alpha't$ and $v=v_0-\alpha t$, $R_\tau$ is a quadratic in $t$ with leading coefficient $-\alpha\alpha'W$. So it is affine if one mark is constant, convex if $W\le0$, and in both cases largest at an end of the side, a vertex of $\mathcal P$. Without lower bounds on the marks the only side of the mark domain on which neither mark is constant lies on $u+v=1$, and if $\bar u_r+\bar u_s\le1$ then $u+v\le1$ on $[0,\bar u_r]\times[0,\bar u_s]$, with equality at most at the corner $(\bar u_r,\bar u_s)$.

(d) At fixed cosines, by (b) or (c), $R_\tau$ is largest on $\mathcal P$ at a vertex of $\mathcal P$, whose point lies in $\Sigma_\tau$ by (a), or, for a row as in~(c), at a point of a side of $\mathcal P$ along which neither mark is constant, which lies on such a side of the mark domain or has the cosine at its cap. For a pair no two affine caps are independent, as the two of a cap~\eqref{eq:bent} are both functions of $w_{rs}u+w_{sr}v$; so $\Phi$ is a vertex of the mark domain, or a side with the cosine at its cap.
\end{proof}

The bound $R_\tau\le L_\tau$ is proved on all of $\mathcal D_\tau$, or on the sets of \cref{lem:vertices}(d) where its hypotheses hold. The domain is first cut into pieces on which each cap is one affine function, and a row with counts is taken between the breakpoints of its counts, so that \cref{lem:vertices} applies to each piece, with its polytope of marks as the mark domain. Each piece gives finitely many polynomials, nonnegative on boxes or simplices by their Bernstein coefficients after subdivision, the Gram determinant entering with a nonnegative multiplier. The rows of the other certificates are treated in the same way, on the domains their statements give. In the pair tests of \cref{lem:radialcap}, $\mathcal G_c(x,t)$, which is not a polynomial, enters through its lower bounds $0$ and, where $t+D(x)\le0$, $f_M(t+D(x))/6.1$, by (i) in the proof of \cref{lem:cap}, and the bound $t\le(1+a+d)/(2hk)$ enters like the Gram determinant.

\FloatBarrier

\addtocontents{toc}{\protect\setcounter{tocdepth}{0}}
\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
The AI models Claude Fable~5.2 (Anthropic) and GPT-6.3 Astra (OpenAI) were used throughout the research, checking and writing of this work. The author takes full responsibility for its content.

\subsection*{Data availability}
The programs and data used in this paper, with instructions for rerunning them, and the Lean files of \cref{sec:certificates} are deposited at Zenodo~\cite{Record}.

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\bibliographystyle{amsalpha}
\bibliography{refs}

\end{document}